\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=bf,margin=1em]{caption}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!60!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={Breaking the Factor 2 for Orienteering via an LMP Approximation for Prize-Collecting TSP},pdfauthor={Hong Li}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\fr}{fr}
\DeclareMathOperator{\mst}{mst}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\cd}{c_{\mathrm d}}
\newcommand{\cs}{c_{\mathrm s}}
\newcommand{\ct}{c_{\mathrm t}}
\newcommand{\cm}{c_{\mathrm m}}
\newcommand{\cb}{c_{\mathrm b}}
\newcommand{\cl}{c_{\mathrm l}}

\numberwithin{equation}{section}

\title{Breaking the Factor 2 for Orienteering via an LMP Approximation\\
for Prize-Collecting TSP}
\author{%
  Hong Li\\[2pt]
  \small School of Mathematics and Statistics, Yunnan University\\
  \small \texttt{honglimath@126.com}%
}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In orienteering, we are given a complete undirected graph with metric edge lengths, two endpoints $s$ and $t$, nonnegative prizes,
and a length budget, and we seek an $s$--$t$ walk within the budget that collects the
maximum total prize. In $k$-TSP, $k$-stroll, and the minimum-excess path problem, the
walk must visit at least $k$ vertices, and we minimize the length of a closed walk
through a root, the length of an $s$--$t$ walk, and the length of an $s$--$t$ walk minus
the distance from $s$ to $t$, respectively. For general metrics, the factor $2$ has long been a barrier for these four problems. It is also the factor of the
classical Lagrangian-multiplier-preserving (LMP) algorithm for prize-collecting TSP, in which a
closed walk may skip vertices by paying penalties. Here LMP means that the factor is lost only in
the length and not in the penalties.

We show that all these guarantees are tied to each other by reductions that lose only an
arbitrarily small $\varepsilon>0$ in the factor. An LMP $\alpha$-approximation for
prize-collecting TSP yields a $(\max\{\alpha,1+\ln2\}+\varepsilon)$-approximation for $k$-TSP, and for every $\rho\ge1$, a
$\rho$-approximation for $k$-TSP yields $(\rho+\varepsilon)$-approximations for
$k$-stroll, the minimum-excess path problem, and orienteering. Conversely, a
$\rho$-approximation for orienteering yields an LMP $(\rho+\varepsilon)$-approximation
for prize-collecting TSP. Hence the five problems are equivalent for all factors at least $1+\ln2\approx1.6931$.

We also give an LMP $(2\sqrt2-1+\varepsilon)$-approximation for prize-collecting TSP,
which matches the factor recently obtained for prize-collecting Steiner tree by Gholami,
Hajiaghayi, Jabbarzade, Mahdavi, and Yun. Together with the reductions, it gives ratio
$2\sqrt2-1+\varepsilon<1.8285$ for orienteering, $k$-TSP, $k$-stroll, and the
minimum-excess path problem.
\end{abstract}

\section{Introduction}\label{sec:intro}

Many routing problems ask for a cheap walk that visits many vertices. Given a complete undirected graph with metric edge
lengths and a root, the \emph{$k$-TSP} asks for a shortest closed walk through the root
that visits at least $k$ distinct vertices, and the \emph{$k$-stroll} asks for a
shortest walk between two given endpoints that visits at least $k$ distinct vertices.
The \emph{minimum-excess path} problem has the same constraint as $k$-stroll but
measures a walk by its \emph{excess}, which is its length minus the distance between its
endpoints. We call these \emph{quota} problems. In \emph{orienteering}, a \emph{budget}
problem, the roles are reversed: given endpoints $s,t$, a budget $B$, and nonnegative
prizes, we seek an $s$--$t$ walk of length at most $B$ that maximizes the total prize of
the distinct vertices it visits.

A $\rho$-approximation for a quota problem returns a solution of cost at most $\rho$ times the optimum, and a
$\rho$-approximation for orienteering returns a walk that collects at least $1/\rho$ times the optimum prize. Quotas and
budgets may not be violated. For all of these problems, factor $2$ has long been a barrier for general metrics. Garg
gave a $2$-approximation for $k$-TSP~\cite{Garg2005}. For $k$-stroll and the
minimum-excess path problem the best ratio has been
$2+\varepsilon$~\cite{BCKLMM2007,CGRT2003}, and for orienteering Chekuri, Korula, and
Pál obtained $2+\varepsilon$~\cite{CKP2012} and asked whether factor $2$ can be achieved.

The factor $2$ in this line of work traces back to a problem without a quota or a budget. In
\emph{prize-collecting TSP} (PCTSP), we are given a root and a penalty for every vertex. A closed
walk through the root may skip vertices, but it has to pay their penalties, and we minimize its
length plus the penalties that it pays. \emph{Prize-collecting Steiner tree} (PCST) is the same
problem with trees. PCTSP arises from $k$-TSP by Lagrangian relaxation, just as PCST arises
from \emph{$k$-MST}, the problem of finding a cheapest tree on at least $k$
vertices~\cite{CRW2004}: on a graph with $n$ vertices, we drop the requirement that at most
$n-k$ vertices are missed and instead charge the same penalty $\lambda$, the Lagrangian multiplier,
for every missed vertex.

An approximation algorithm for PCTSP is useful for $k$-TSP if it loses its factor only in the
length and not in the penalties. Such an algorithm is called
\emph{Lagrangian-multiplier-preserving} (LMP). Precisely, an LMP $\alpha$-approximation for PCTSP
returns a closed walk $H$ through the root such that
\begin{equation}\label{eq:lmp-intro}
  \text{length of } H+\alpha\cdot(\text{penalties paid by }H)\ \le\
  \alpha\cdot\bigl(\text{length of } O+\text{penalties paid by }O\bigr)
\end{equation}
for every closed walk $O$ through the root. The penalties have the factor $\alpha$ on both sides.
So if all penalties are $\lambda$ and $H$ visits exactly $k$ vertices, then every closed walk $O$
that visits at least $k$ vertices pays at most as much as $H$, the penalties cancel, and $H$ is at
most $\alpha$ times as long as $O$. An ordinary $\alpha$-approximation, without the factor
$\alpha$ on the left-hand side, does not give such a bound. For both PCTSP and PCST, the
primal--dual method of Goemans and Williamson~\cite{GW1995} gives an LMP $2$-approximation. In
general, however, there may be no $\lambda$ for which $H$ visits exactly $k$ vertices, and this is
the main difficulty in passing from PCTSP to $k$-TSP.

Gholami, Hajiaghayi, Jabbarzade, Mahdavi, and Yun~\cite{GHJMY2026} recently broke the
barrier for trees. They gave an LMP algorithm for PCST with factor arbitrarily close to
$2\sqrt2-1\approx1.8284$. They also gave a reduction for $k$-MST: an LMP $\alpha$-approximation for PCST with
$1<\alpha<2$, used as a black box, yields a $(2-(2-\alpha)/3+\varepsilon)$-approximation for
$k$-MST, and hence the ratio $1.94281$. Both the black box and the resulting algorithm concern
trees, and one third of the improvement over the factor $2$ is preserved.

This raises two questions for closed walks. The first is whether PCTSP also admits an LMP
algorithm with factor below $2$. The second is whether an LMP $\alpha$-approximation for PCTSP,
used as a black box, yields approximations for $k$-TSP and the other quota and budget problems
with the same factor $\alpha$, so that the whole improvement over the factor $2$ is preserved.

\subsection{Our Results}

All algorithms in the following statements run in polynomial time, and $\varepsilon>0$ is fixed.

The first theorem derives approximations for the other two quota problems and for orienteering from an approximation for $k$-TSP.

\begin{theorem}\label{thm:main-chain}
Let $\rho\ge1$. If $k$-TSP admits a $\rho$-approximation, then $k$-stroll, the
minimum-excess path problem, and orienteering admit $(\rho+\varepsilon)$-approximations.
\end{theorem}

Conversely, $k$-TSP is the special case of $k$-stroll in which the two endpoints coincide,
and an approximation for the excess of a walk is also an approximation for its length. So
the three quota problems are equivalent for all factors, up to $\varepsilon$.

The second theorem derives an approximation for $k$-TSP from an LMP approximation for PCTSP.

\begin{theorem}\label{thm:main-lmp}
Let $\alpha\ge1$. If PCTSP admits an LMP $\alpha$-approximation, then $k$-TSP admits a
$(\max\{\alpha,1+\ln2\}+\varepsilon)$-approximation.
\end{theorem}

Together, the two theorems lead from an LMP approximation for PCTSP to all four quota and budget problems.
All LMP factors for PCTSP that are known so far, including the one that we prove below, are larger than
$1+\ln2\approx1.6931$, so the term $1+\ln2$ in \Cref{thm:main-lmp} does not affect the ratios that we obtain.

The third theorem gives the converse. It is not apparent how to obtain an algorithm for $k$-TSP directly from
one for orienteering, since a budget algorithm loses a part of the prize while a quota algorithm must meet the full quota. An orienteering algorithm nevertheless gives an LMP guarantee for PCTSP.

\begin{theorem}\label{thm:main-back}
Let $\rho\ge1$. If orienteering admits a $\rho$-approximation, then PCTSP admits an LMP
$(\rho+\varepsilon)$-approximation.
\end{theorem}

Together, the three theorems show that the five problems are equivalent for all factors at least $1+\ln2$; see \Cref{fig:map}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 box/.style={draw,rounded corners=2pt,minimum height=8mm,inner xsep=6pt,align=center},
 edge/.style={-{Stealth[length=2.1mm]},semithick}]
\node[box] (pc) at (0,0) {LMP for PCTSP};
\node[box] (q) at (4.4,0) {$k$-TSP};
\node[box] (s) at (6.85,0) {$k$-stroll};
\node[box] (m) at (9.75,0) {min-excess path};
\node[box] (op) at (13,0) {orienteering};
\draw[edge] (pc)--node[above,font=\footnotesize]{$\alpha\ge1+\ln2$} (q);
\draw[edge] (q)--(s);
\draw[edge] (s)--(m);
\draw[edge] (m)--(op);
\draw[edge] (op.south)--++(0,-.62)-|(pc.south);
\end{tikzpicture}
\caption{The reductions between the five problems. An arrow from one problem to another means that an
approximation algorithm for the first problem yields one for the second problem with the same factor, up to
$\varepsilon$. For the arrow from PCTSP to $k$-TSP, the factor has to be at least $1+\ln2$.}
\label{fig:map}
\end{figure}

\begin{corollary}\label{cor:equivalence}
Let $\rho\ge1+\ln2$. If one of the following five problems admits a $\rho$-approximation,
then each of them admits a $(\rho+\varepsilon)$-approximation: $k$-TSP, $k$-stroll, the
minimum-excess path problem, orienteering, and PCTSP, where an approximation for PCTSP
means an LMP approximation.
\end{corollary}

If an LMP $\alpha$-approximation for PCTSP also yields an $(\alpha+\varepsilon)$-approximation for $k$-TSP
for $1\le\alpha<1+\ln2$, then the five
problems are equivalent for all factors. It would then suffice to study one of them, and PCTSP with an LMP
guarantee, which has neither a quota nor a budget, seems to be the most accessible one. This is the main question
that we leave open.

The last theorem supplies an LMP algorithm with factor below $2$, and with the reductions it breaks the factor $2$ for all four problems. We prove it in the appendix.

\begin{theorem}\label{thm:main-pctsp}
PCTSP admits an LMP $(2\sqrt2-1+\varepsilon)$-approximation.
\end{theorem}

\begin{corollary}\label{cor:main}
Orienteering, $k$-TSP, $k$-stroll, and the minimum-excess path problem admit
$(2\sqrt2-1+\varepsilon)$-approximations. In particular, the ratio $1.8285$ is achieved for
each of them.
\end{corollary}
\begin{proof}
Take the LMP $(2\sqrt2-1+\varepsilon/3)$-approximation of \Cref{thm:main-pctsp}. Since
$2\sqrt2-1>1+\ln2$, \Cref{thm:main-lmp} turns it into a
$(2\sqrt2-1+2\varepsilon/3)$-approximation for $k$-TSP, and \Cref{thm:main-chain} gives
the other three problems.
\end{proof}

\subsection{Overview of the Techniques}\label{sec:overview}

\paragraph{From $k$-TSP to several walks with given endpoints.}
The reductions behind \Cref{thm:main-chain} solve one joint problem: given a constant
number of pairs of vertices, find a walk between the two vertices of each pair such that the walks
together collect a required prize and their total excess is close to the best possible. The difficulty is
that the walks may collect the same vertices, so the quota cannot be divided among them
in advance. We divide the vertex set instead. A dynamic program partitions the vertices
recursively by distances from a constant number of vertices. A state of its table consists of
one part of the vertex set and the endpoints of each segment of a walk inside this part. Edges between
different parts are paid at their original length, and the $k$-TSP algorithm is called only for the
final parts, which are not divided further, where a single closed walk is used for all segments inside the part. For the analysis we show that there is
a partition in which the segments inside the final parts have total length at most $1+\varepsilon$ times the total excess
and the diameters of the final parts are small compared with this length
(\Cref{sec:boxes}). Hence the factor of the $k$-TSP algorithm applies to the excess only.

\paragraph{From excess to a strict budget.}
Cut an optimal walk for orienteering into $m$ segments of equal prize, where $m$ is a
large constant. Given a $\rho$-approximation of the excess, keep the roughly $m/\rho$
segments of smallest excess and replace the others by direct edges. The kept segments use at most a
$1/\rho$ fraction of the total excess, so a solution with $\rho$ times their excess still fits into the budget.
We solve the kept segments as one joint problem, as described above, which prevents two of them from
collecting the same vertices (\Cref{sec:budget}). The earlier reductions~\cite{BBCM2004,BCKLMM2007} keep only
one part of an optimal walk, which leads to integer factors. Cutting an optimal walk into many segments is also used in the approximation
schemes for Euclidean spaces~\cite{CH2008,GKR2022}. Here the rounding of $m/\rho$ to an integer is negligible for large $m$.

\paragraph{From an LMP guarantee to $k$-TSP.}
This is the most technical part. If we call an LMP algorithm with the same penalty for all vertices, then the
closed walk that it returns can visit too few vertices for one penalty and too many for a slightly larger one.
Combining two such walks loses a constant factor in general, because it is unclear which parts of one walk can be replaced by parts of the other. We therefore first construct small parts that can be exchanged, and only then search for the penalty.

We think of an optimal closed walk as traveling between certain vertices, the positions, and
collecting other vertices on short excursions from the positions. The excursions are the parts that we exchange. Let $L$ be the length of the travel and
$C$ the total length of the excursions. A linear program selects travel and excursions fractionally.
An excursion is a closed walk, and finding a good one for given dual variables of the linear program is a
prize-collecting problem, which the LMP algorithm solves with a loss of the factor $\alpha$ in the length only.
So the excursions cost about $\alpha C$. The fractional travel consists of many short walks, each of which is used to a small extent. We choose each walk with probability $\phi$ times this extent. Then the chosen walks have expected length $\phi L$. If all walks together reach a position to the extent one, then the chosen ones miss it with probability about $e^{-\phi}$. We connect the missed positions by the primal--dual method, which loses a factor of two, at cost about
$2e^{-\phi}L$. The sum $\phi+2e^{-\phi}$ is smallest at $\phi=\ln2$, where it equals $\kappa:=1+\ln2$. In total, we
obtain length about $\kappa L+\alpha C\le\max\{\kappa,\alpha\}(L+C)$, so the factor of the LMP algorithm is preserved if
it is at least $\kappa$.

Two further steps are needed. To come close to the quota, we transform a solution with too few vertices into one with
too many vertices for the same penalty by changing one small excursion at a time (\Cref{sec:interpolate}). Then we turn a closed walk
with $(1-\delta)k$ vertices into one with $k$ vertices at a small additional cost, by calling the same algorithm again
(\Cref{sec:near}). \Cref{sec:transfer} gives a more detailed plan of the proof.

\paragraph{From orienteering to an LMP guarantee.}
An orienteering algorithm loses a factor in the prize, whereas~\eqref{eq:lmp-intro}
allows a factor on the length only. We turn one loss into the other by a nested instance.
At every vertex $v$ of the given graph we attach a smaller copy of the graph, scaled in proportion to the
penalty of $v$, and we repeat this for a constant number of levels. The result is an instance of
orienteering in which only the vertices at the last level have prizes. If a walk follows the same good
closed walk in every copy that it reaches, then the total scale of the reached copies grows by a constant factor
from level to level. So the prize at the last level is large, and the orienteering algorithm loses the factor $\rho$ only once,
at this level. Summing over all copies, we show that this loss turns into a factor
$\rho$ on the total length of the walk that the algorithm finds, up to $\varepsilon$. So in at least one copy, this walk contains a closed walk with the desired guarantee (\Cref{sec:product}).

\paragraph{An LMP algorithm for PCTSP.}
We adapt the algorithm of Gholami et al.~\cite{GHJMY2026} from trees to closed walks. Its basis is the primal--dual
method of Goemans and Williamson~\cite{GW1995}. There, disjoint groups of vertices grow at the same speed, each
group pays for its growth from the penalties of its vertices, and two groups merge when their growth covers the
edge between them. In addition, Gholami et al.\ buy, at certain times, a cheap tree that connects several groups.
If these groups had been connected from the beginning, then less growth would have been necessary. A part of this saving pays for the tree, and the rest is given to the merged group as an additional budget. To decide which trees to buy,
they give every vertex a label, which measures its share of the past growth, and they use a test that either finds a tree that is
cheap compared with the sum of its labels, or certifies that no tree through the root is.

For closed walks we need a new test. Since a closed walk crosses every cut that separates two of its vertices at least twice, the test has to certify a lower bound on the length of closed walks that is twice as large as the one for trees, and this cannot be derived from the test for trees. We show that if this bound is violated, then there is a closed walk that is cheap compared with the sum of its labels and, in addition, \emph{sparse}, meaning that its
length inside every ball is at most a constant times the radius. Such a closed walk can be found by a dynamic program
that partitions the vertices by balls (\Cref{sec:histories,sec:sparse}).

\subsection{Related Work}

\paragraph{Orienteering.}
Orienteering was introduced by Golden, Levy, and Vohra~\cite{GLV1987}. In the rooted version, only the start vertex of
the walk is given; it reduces to the version with two given endpoints by guessing the last vertex. For rooted orienteering, Arkin, Mitchell,
and Narasimhan~\cite{AMN1998} gave the first approximation algorithms, for points in
the Euclidean plane, and Chen and Har-Peled~\cite{CH2008} gave a PTAS in Euclidean
spaces of fixed dimension, whose running time was improved by Gottlieb, Krauthgamer, and Rika~\cite{GKR2022}. For general metrics, Blum et al.~\cite{BCKLMM2007}
gave the first constant factor, $4$, for rooted orienteering through the minimum-excess path problem, and
Bansal, Blum, Chawla, and Meyerson~\cite{BBCM2004} gave a $3$-approximation for
orienteering with two given endpoints. Chekuri, Korula, and Pál~\cite{CKP2012} improved
the ratio to $2+\varepsilon$. Friggstad and Swamy~\cite{FS2017} gave an LP-based
$3$-approximation for rooted orienteering and extended it to two given endpoints with a larger constant factor; Dezfuli, Friggstad, Post,
and Swamy~\cite{DFPS2022} gave combinatorial implementations of these LP-based algorithms.
Under a budget, Paul et al.~\cite{PFFSW2020} gave $2$-approximations for maximizing the
number of vertices of an unrooted tour or tree; their erratum~\cite{PFFSW2023} shows that
the analysis does not extend to the rooted versions. For the directed versions of these problems, Zhao and
Xiao~\cite{ZX2026} recently gave constant-factor approximations. They also reduce the minimum-excess path problem to $k$-stroll without loss, but the resulting distances can be asymmetric even if the given ones are symmetric.

\paragraph{$k$-MST and $k$-TSP.}
Blum, Ravi, and Vempala~\cite{BRV1999} gave the first constant factor for $k$-MST.
It was improved to $3$ by Garg~\cite{Garg1996}, to $2.5$ by Arya and
Ramesh~\cite{AR1998}, to $2+\varepsilon$ by Arora and Karakostas~\cite{AK2006}, and to
$2$ by Garg~\cite{Garg2005}, whose algorithm was revisited by Breen et
al.~\cite{BMWW2023}. Before these constant factors,
Awerbuch, Azar, Blum, and Vempala~\cite{AABV1998} gave polylogarithmic approximations for $k$-MST and
for finding a shortest tour that collects a given quota. The use of LMP algorithms for quota problems
goes back to Jain and Vazirani~\cite{JV2001}, who approximated $k$-median through facility location by
Lagrangian relaxation. Chudak, Roughgarden, and Williamson~\cite{CRW2004} explained algorithms of Garg for
$k$-MST in this way and extended them to $k$-Steiner tree, where at least $k$ of the given terminals have to be connected. For general partial covering problems, where only a given part of the elements has to be covered, Könemann, Parekh, and Segev~\cite{KPS2011} turned an LMP $\alpha$-approximation
into a $(4\alpha/3+\varepsilon)$-approximation, and Mestre~\cite{Mestre2008} showed that
this is best possible for Lagrangian relaxation with an LMP algorithm as a black box.
\Cref{thm:main-lmp} avoids this loss by using the additional structure of closed walks. Gholami et
al.~\cite{GHJMY2026} broke the factor $2$ for $k$-MST by their LMP algorithm for PCST and the
reduction from $k$-MST to PCST described above. They also sketch a refinement that gives ratio $1.93135$. Our reduction from $k$-TSP to PCTSP in
\Cref{thm:main-lmp} is different and is based on a linear program.

\paragraph{Prize-collecting TSP and Steiner tree.}
Prize-collecting TSP was introduced by Balas~\cite{Balas1989}. Bienstock, Goemans,
Simchi-Levi, and Williamson~\cite{BGSW1993} gave the first constant factor, and the
primal--dual algorithm of Goemans and Williamson~\cite{GW1995} gives LMP factor $2$
for both PCTSP and PCST; Johnson, Minkoff, and Phillips~\cite{JMP2000} gave a
variant for PCST. Archer, Bateni, Hajiaghayi, and Karloff~\cite{ABHK2011} were the first
to go below $2$ for both problems. For PCTSP, Goemans~\cite{Goemans2009} obtained
$1.91457$, Blauth and Nägele~\cite{BN2023} $1.774$, and Blauth, Klein, and
Nägele~\cite{BKN2026} $1.599$, which was later improved below
$1.556$~\cite{LiPCTSP2026} and recently below $3/2$ by Alimi~\cite{Alimi2026}. The last four results also hold relative to the
value of a linear programming relaxation. For PCST,
Ahmadi et al.~\cite{AGHJM2024} obtained $1.79$. The guarantees below $2$ in this paragraph are not LMP guarantees, which \Cref{thm:main-lmp} requires.

\paragraph{Reductions by dynamic programming.}
Traub, Vygen, and Zenklusen~\cite{TVZ2022} reduced Path TSP to TSP with an arbitrarily
small loss by a recursive dynamic program, and Traub and Vygen~\cite{TV2024} present a related
reduction through Multi-Path TSP, where several walks with given endpoints together have to visit all vertices.
Prize-collecting stroll, the version of PCTSP with two given endpoints, was reduced to PCTSP in~\cite{LiPCS2026}, and asymmetric Path TSP
to asymmetric TSP in~\cite{LiPathATSP2026}. \Cref{sec:boxes} also uses a dynamic program, for several walks that together have to meet a quota, and it bounds
the loss relative to the excess instead of the length.

\paragraph{Techniques that we use.}
Three parts of this paper build on Gholami et al.~\cite{GHJMY2026}: the growth of the primal--dual method and the removal of
superfluous parts from the solution (\Cref{sec:growth}), the transition between
two solutions for the same penalty (\Cref{sec:records}), and the LMP algorithm (\Cref{sec:histories,sec:reassign}). In each of these
parts we state what we take from~\cite{GHJMY2026} and what is different for closed walks.

The linear program in \Cref{sec:fractional} is solved by the ellipsoid method with an approximation algorithm in
place of an exact separation algorithm, as Jain, Mahdian, and Salavatipour~\cite{JMS2003} do for packing
Steiner trees, combined with the round-or-cut method~\cite{ASS2017,CFLP2000}, in which every trial vector leads either to a solution or to an inequality that it violates. Two further ideas are known from the approximation scheme of Bartal, Gottlieb, and
Krauthgamer~\cite{BGK2016} for TSP in doubling metrics: closed walks that are short inside every ball (\Cref{sec:sparse}),
and splitting an instance at a ball whose vertices are expensive to connect (\Cref{sec:partition-spec} and \Cref{sec:regions}).

\subsection{Organization}

\Cref{sec:prelim} fixes notation. \Cref{sec:boxes,sec:budget,sec:growth,sec:transfer,sec:interpolate,sec:fractional,sec:sampling,sec:collapse} contain the
reductions that lead from an LMP approximation for PCTSP to orienteering.

\Cref{sec:boxes,sec:budget} prove \Cref{thm:main-chain}: a $\rho$-approximation for $k$-TSP yields
$(\rho+\varepsilon)$-approximations for $k$-stroll, the minimum-excess path problem, and orienteering. \Cref{sec:boxes} solves
the joint problem for several walks with given endpoints, which contains $k$-stroll and the minimum-excess path problem, and
\Cref{sec:budget} derives the result for orienteering. \Cref{sec:growth} describes the growth of the primal--dual method and shows how it can be used to
extend a given closed walk to further vertices. The proofs of \Cref{thm:main-lmp,thm:main-back,thm:main-pctsp} use this tool.

\Cref{sec:transfer,sec:interpolate,sec:fractional,sec:sampling,sec:collapse} prove \Cref{thm:main-lmp}: an LMP
$\alpha$-approximation for PCTSP yields a $(\max\{\alpha,1+\ln2\}+\varepsilon)$-approximation for $k$-TSP. \Cref{sec:transfer} derives the
theorem from three lemmas. The first one completes a closed walk that visits almost $k$ vertices, and we prove it in the same section. The second one
constructs the positions together with their excursions, and the third one combines them to a closed walk that visits almost $k$ vertices. \Cref{sec:interpolate} proves
the third lemma, which motivates the construction. The second lemma is proved in the other three sections: \Cref{sec:fractional} sets up and solves the
linear program, \Cref{sec:sampling} samples from its solution such that no vertex is counted twice, and
\Cref{sec:collapse} combines the sampled excursions such that every position offers only a few alternatives. Two longer proofs are in the appendix:
\Cref{sec:records} contains the transition between two solutions for the same penalty, which is needed in
\Cref{sec:interpolate}, and \Cref{sec:regions} constructs the partition of the instance on which the linear program in \Cref{sec:fractional} is based.

\Cref{sec:product} proves \Cref{thm:main-back}: a $\rho$-approximation for orienteering yields
an LMP $(\rho+\varepsilon)$-approximation for PCTSP. It can be read right after \Cref{sec:growth}. \Cref{sec:conclusion}
concludes with the question that remains for factors below $1+\ln2$.

\Cref{sec:histories,sec:sparse,sec:reassign} prove \Cref{thm:main-pctsp}: PCTSP admits an LMP $(2\sqrt2-1+\varepsilon)$-approximation. They
are independent of the reductions and can also be read right after \Cref{sec:growth}. \Cref{sec:histories} describes the algorithm and its analysis, \Cref{sec:sparse} the test
that finds a cheap closed walk, and \Cref{sec:reassign} the update of the labels after a closed walk has been bought.

\section{Preliminaries}\label{sec:prelim}

An instance of our problems contains a complete undirected graph on a vertex set $V$ with \emph{metric}
edge lengths: the edge between $v$ and $w$ has length $d(v,w)=d(w,v)\ge0$, and the triangle inequality
$d(u,w)\le d(u,v)+d(v,w)$ holds for all $u,v,w\in V$. We also call $d$ a metric and $d(v,w)$ a distance,
with $d(v,v)=0$. Different vertices may have distance zero. The \emph{diameter} of an instance is the largest
distance between two vertices. A walk is a finite sequence of vertices; its length
$\ell$ is the sum of the distances between consecutive vertices, and $V(P)$ denotes the
set of vertices that a walk $P$ visits. The \emph{endpoints} of a walk are its first and its
last vertex, and an $s$--$t$ walk has endpoints $s$ and $t$, which may coincide. A \emph{tour}
is a closed walk, possibly consisting of a single vertex. In problems with a root $r$, all
tours contain $r$ unless we say otherwise. We often view a tour as a connected multigraph
in which all degrees are even. By the triangle inequality, we can \emph{shortcut} a walk
to any subset of its vertices without increasing its length. For a vertex weight function
$p$, a set $S$ of vertices, and a walk $P$, we write $p(S)=\sum_{v\in S}p_v$ and
$p(P)=p(V(P))$, so every vertex counts once even if the walk visits it several times. We
write $B(v,R)$ for the closed ball of radius $R$ around $v$, $\diam(U)$ for the largest distance between two vertices of a set $U$, and
$\ind[\,\cdot\,]$ for the number that is one if the condition in the brackets holds and zero otherwise.

All numerical input data are rational and encoded in binary, and polynomial time means
polynomial in the binary input length. Reductions call the given algorithm polynomially
often, on instances of polynomial size.

\paragraph{Quota problems.}
The vertices that count toward a quota are called \emph{customers}. We do not count the
root and the given endpoints as customers. If they count in the original problem, we
decrease the quota by their number. In a \emph{unit quota} problem, the quota is a number
$q$ of customers. More generally, customers may have nonnegative \emph{prizes} $p$, and
the walk must collect prize at least a given quota. Our reductions call algorithms for unit
quotas only, and they also solve the problems with prizes. We often compare our solution with an unknown walk, for example an optimal one, which we call a comparison walk, or a comparison tour if it is closed. We may assume that it is shortcut to the customers that it needs and its endpoints.

\paragraph{LMP guarantees.}
Let $r$ be a root and $\pi\ge0$ penalties with $\pi_r=0$. An algorithm for PCTSP is an
\emph{LMP $\alpha$-approximation} if its output $H$ satisfies
\begin{equation}\label{eq:LMP}
  \ell(H)+\alpha\,\pi(V\setminus V(H))\le
  \alpha\bigl(\ell(O)+\pi(V\setminus V(O))\bigr)
  \qquad\text{for every tour }O.
\end{equation}
Subtracting $\alpha\pi(V)$ gives the equivalent form
\begin{equation}\label{eq:LMP-prize}
  \pi(H)-\ell(H)/\alpha\ \ge\ \pi(O)-\ell(O)\qquad\text{for every tour }O,
\end{equation}
in which $\pi$ plays the role of a prize and only the length is scaled.

\paragraph{Identical copies.}
Several proofs replace a vertex by a number of \emph{copies} at distance zero, so that a
unit quota can express prizes. If an algorithm requires positive distances, we first
add the same tiny amount to the distance between any two different vertices. After shortcutting, a tour on $N$ vertices has at most $N$ edges, so this changes its length by at most $N$ times this amount.

\section{Several Walks with Given Endpoints}\label{sec:boxes}

In this section we reduce a joint problem for a constant number of walks to $k$-TSP. Let
$(a_1,b_1),\ldots,(a_m,b_m)$ be ordered pairs of vertices, where $m$ is a constant and
$a_j=b_j$ is allowed. A \emph{family} $P=(P_1,\ldots,P_m)$ consists of an $a_j$--$b_j$ walk
$P_j$ for each $j$. We write
\[
  \ell(P)=\sum_j\ell(P_j),\qquad p(P)=p\Bigl(\bigcup_jV(P_j)\Bigr),\qquad
  E(P)=\ell(P)-\sum_jd(a_j,b_j)
\]
for its total length, its total prize, where every vertex counts once, and its total excess.

\begin{theorem}\label{thm:pairs}
Let $\sigma\ge1$, $c_0\ge0$, $m$, and $\xi>0$ be constants. Suppose that a polynomial-time
algorithm finds, for every instance of $k$-TSP with a unit quota, a tour that meets the quota and has length at most
$\sigma\,\OPT+c_0D$, where $\OPT$ is the length of a shortest such tour and $D$ is the diameter of the instance. Then for given pairs
$(a_1,b_1),\ldots,(a_m,b_m)$ and prizes $p\ge0$, we can compute in polynomial time a list of
families such that for every family $O$ the list contains a family $P$ with
\[
  p(P)\ge p(O)\qquad\text{and}\qquad E(P)\le(\sigma+\xi)E(O).
\]
\end{theorem}

An approximation of the excess is also an approximation of the length: if $E(P)\le cE(O)$ with
$c\ge1$, then $\ell(P)\le\sum_jd(a_j,b_j)+cE(O)\le c\,\ell(O)$. Hence it suffices to keep track of
the excess, for all three quota problems.

The algorithm is a dynamic program over parts of the vertex set. It partitions $V$ recursively,
pays the edges between different parts at their original length, and calls the given algorithm for $k$-TSP, which we call the
\emph{tour algorithm}, only at the \emph{final parts}, which are not divided further. Dividing the vertices, instead of dividing the quota among the walks,
guarantees that no prize is collected twice. In \Cref{sec:table} we describe the dynamic program,
and in \Cref{sec:one-tour} the call at a final part. \Cref{sec:boxcuts,sec:refine} show that the table contains a suitable partition for $O$: the edges inside the final parts have total length
close to $E(O)$, and the diameters of the final parts are small compared with this length.

\subsection{The Dynamic Program}\label{sec:table}

Let $U$ be a set of vertices and consider a family. A \emph{fragment} in $U$ is a maximal
sequence of consecutive vertices of one walk that all lie in $U$. It has two ordered endpoints, which are
equal if the fragment is a single vertex. We write $\fr(U)$ for the number of fragments in $U$
over all walks of the family.

\paragraph{States.}
A state consists of a \emph{part} $U\subseteq V$ and an ordered list of pairs of vertices in $U$,
which are the endpoints of the fragments in $U$. The parts that we consider are given by intervals of distances from a bounded number of vertices, called \emph{centers}. We consider all states with at most a constant number
of centers and a constant number of pairs; these numbers depend only on the constants in \Cref{thm:pairs} and are fixed in the analysis. So the number of states is polynomial. At the root of the recursion, the part is $V$ and the pairs are $(a_1,b_1),\ldots,(a_m,b_m)$. An empty list of pairs means that the part is not used.

\paragraph{Splitting a part.}
A split chooses a center and a threshold between two consecutive distances from this center, and
divides the part into two nonempty parts. We process the parts by increasing size. For each split, we
try all pairs of states of the two smaller parts and all ways to join their fragments to the
fragments of the larger part: each fragment of the larger part alternates between fragments of
the two smaller parts, possibly using only one of them, and each smaller fragment is used exactly
once. Prizes add up because the two parts are disjoint. If a fragment with endpoints $(a,b)$ is joined to a
fragment with endpoints $(c,e)$ by the edge $bc$, then the sum of the two excesses increases by exactly
\[
  d(a,b)+d(b,c)+d(c,e)-d(a,e)\ge0.
\]
This increment depends only on the endpoints, and the same holds when several fragments are joined one
after the other. Instead of splitting a part, we can also declare it to be a final part and compute its fragments by the tour algorithm, as described in
\Cref{sec:one-tour}.

\paragraph{Pruning the lists.}
For each state we keep a list of candidate families of fragments. We partition the possible
positive values of the excess into intervals whose endpoints form a geometric sequence with ratio
$1+\nu$, and we keep a candidate of maximum prize for each interval, together with one for excess zero. At a split we
combine all pairs of kept candidates and prune again. Let final parts have height one in the recursion, and let the height increase by one with every split. By induction, a candidate at height $j$ that would be obtained
without pruning has a kept replacement with at least the same prize and at most $(1+\nu)^j$ times
the excess; the induction uses that all increments are nonnegative.
The height is at most $n=|V|$. For a constant $0<\zeta<1$ we take $\nu=\zeta/(2n)$, so that
$(1+\nu)^n\le1+\zeta$.

The lists have polynomial size. Indeed, all distances are multiples of the reciprocal of the product of
their denominators, which bounds every positive excess from below, and after shortcutting the
fragments have polynomially many edges, so the excess is at most a polynomial multiple of the diameter.

\subsection{The Call at a Final Part}\label{sec:one-tour}

We first extend the tour algorithm from unit quotas to prizes.

\begin{lemma}\label{lem:copies}
Under the assumption of \Cref{thm:pairs}, we can compute in polynomial time, for an instance of diameter
$D$ with a root and prizes $p\ge0$, a list of tours such that for every tour $C$ the list contains
a tour $T$ with
\begin{equation}\label{eq:list}
  p(T)\ge p(C)\qquad\text{and}\qquad\ell(T)\le\sigma\ell(C)+c_1D,
  \qquad\text{where }c_1=c_0+2 .
\end{equation}
\end{lemma}
\begin{proof}
The idea is to guess the prize that $C$ misses, instead of the prize that it collects. This allows us to round prizes to
multiples of a small unit, and the rounding error is corrected by one additional vertex.

We merge vertices at distance zero and ignore the prize of the root, which every tour collects.
Let $n$ be the number of vertices. We may assume that $D>0$ and that some prize is positive.
Let $W$ be the total prize missed by $C$. We do not know $W$, so we try several values $b$ as an upper bound for it.

\smallskip\noindent\emph{The call for a value $b$.}
Let $N=2n^2$ and give each customer $v$
\[
  m_v=\min\{N+1,\floor{Np_v/b}\}
\]
copies. We call the tour algorithm with quota $\max\{0,\sum_vm_v-N\}$, so that at most $N$ copies may
be missed, and replace copies by their original vertices in the answer. Finally, we add a round trip
from the root to a missed vertex of largest prize, if there is one, at cost at most $2D$.
Let $p_{\min}$ be the smallest positive prize. We try the values $b=(1+\frac1{2n})^ip_{\min}/2$ for $i=0,1,\ldots$
up to the first value that is at least the total prize. This gives polynomially many calls with
$O(n^3)$ copies each.

\smallskip\noindent\emph{The prize.}
If $W=0$, consider $b=p_{\min}/2$. Every customer of positive prize has $N+1$ copies, so the answer
must visit all of them. If $W>0$, then $W\ge p_{\min}$, and we consider a value $b$ with $W\le b\le(1+\frac1{2n})W$.
The tour $C$ misses at most $NW/b\le N$ copies, so it meets the quota. Let $U$ be the set
of vertices visited by the answer before the last round trip. A missed vertex $v$ has at most $N$
copies, so $m_v=\floor{Np_v/b}$, and hence
\[
  \sum_{v\notin U}p_v\le\frac{(N+n)b}{N}=\Bigl(1+\frac1{2n}\Bigr)b .
\]
The round trip collects at least a $1/n$ fraction of this amount. Since
$(1-\frac1n)(1+\frac1{2n})^2\le1$, the missed prize is at most $W$ in the end.

\smallskip\noindent\emph{The length.}
Copies have distance zero, so a tour that visits all copies of the customers of $C$ has length $\ell(C)$, and the
diameter does not change. So the answer has length at most $\sigma\ell(C)+c_0D+2D=\sigma\ell(C)+c_1D$.
\end{proof}

Now consider a final part $U$ with $\fr(U)>0$ prescribed pairs. We guess a radius $R$ among the
distances in $V$ such that the ball of radius $R$ around the first endpoint of the first pair contains all
prescribed endpoints. We apply \Cref{lem:copies} to the vertices of $U$ in this ball, with the first endpoint as
root. For each tour $T$ in the list, the first fragment first follows $T$ and then goes to its own
second endpoint by a direct edge; every other fragment is the direct edge between its two endpoints. The prizes at the prescribed endpoints are
collected in any case.

\begin{lemma}\label{lem:leaf}
Let $O$ be a family, let $U$ be a set of vertices visited by $O$, and let $w_U$ be the total length
of the fragments of $O$ in $U$. In a final part of the table that contains $U$ and whose pairs are the endpoints of these fragments, some candidate has at least the prize that $O$ collects in $U$ and total length at most
\begin{equation}\label{eq:leaf}
  \sigma w_U+(\sigma+1+2c_1)\fr(U)\diam(U).
\end{equation}
\end{lemma}
\begin{proof}
Take the radius $R=\diam(U)$. The ball contains $U$, and the diameter of the instance is at most
$2\diam(U)$. Connecting the second endpoint of each fragment to the first endpoint of the next one, cyclically,
gives a tour through the first endpoint that visits all of $U$ and has length at most
$w_U+\fr(U)\diam(U)$. By \Cref{lem:copies} the list contains a tour with at least the prize of $U$ and length at most
$\sigma(w_U+\fr(U)\diam(U))+2c_1\diam(U)$, and the direct edges add at most $\fr(U)\diam(U)$.
\end{proof}

The cyclic order in this proof only bounds the length of a comparison tour. The candidate itself respects the prescribed pairs.

\subsection{Cutting by Distances from the Start Vertices}\label{sec:boxcuts}

It remains to show that the table contains a partition in which the bounds of \Cref{lem:leaf} add up
to little more than $\sigma E(O)$. We fix $O$ for the analysis and write $E=E(O)$. In this subsection we partition the visited vertices into boxes such that the
edges inside the boxes have total length at most $(1+\zeta)E$. As in the reductions for
one or several pairs of endpoints~\cite{LiPCS2026,TV2024,TVZ2022}, we cut by distances from the start vertices.

Give each vertex $v$ the coordinates $f_j(v)=d(a_j,v)$ for $j=1,\ldots,m$. A \emph{box} is a product of $m$ intervals, one for each coordinate. We imagine that each walk
is traversed at unit speed and extend the coordinates linearly along the edges. By the triangle inequality, every coordinate changes at rate at most one.

\begin{lemma}\label{lem:time}
Consider a union of boxes in the coordinate space, and let $l_j$ be the total length of its projection to
coordinate $j$. The total time that the walks of $O$ spend in this union is at most $E+\sum_jl_j$.
\end{lemma}
\begin{proof}
Consider walk $j$ and coordinate $j$. The time spent minus the change of $f_j$ is nonnegative on every time interval, and it
equals $\ell(O_j)-d(a_j,b_j)$ for the whole walk. The change of $f_j$ during the times when $f_j$ lies in a finite union $I$ of
intervals equals $|I\cap[0,d(a_j,b_j)]|\le|I|$, since it is the change of the function $|I\cap(-\infty,f_j]|$
from the start to the end of the walk. Taking for $I$ the projection to coordinate $j$, the time that walk $j$ spends in the union is at
most $l_j+\ell(O_j)-d(a_j,b_j)$. Summing over $j$ gives the claim.
\end{proof}

Fix an integer $K>6m$. We start with one box that contains all visited vertices and split boxes as follows. For a current box, let $S$ be the
set of visited vertices in it, consider the smallest box that contains $S$, and let $d_S$ be the length of a longest side
of this smallest box. If $d_S=0$, the box is final. Otherwise consider the midpoints between consecutive
values of this coordinate over all vertices of $V$. If there is a midpoint on this side whose hyperplane
is crossed by at most $K$ edges of $O$ with \emph{at least one endpoint in $S$}, we split $S$ at such a
hyperplane. If not, the box is final.

\begin{lemma}\label{lem:boxes}
Every box that occurs has at most $m+2mK$ fragments, and the total length $F$ of the edges of
$O$ inside the final boxes satisfies
\[
  F\le\Bigl(1+\frac{2m}{K-6m}\Bigr)E .
\]
\end{lemma}
\begin{proof}
A box is given by at most $2m$ hyperplanes. An edge that leaves a box crosses one of them, and it was
counted when that hyperplane was chosen, since the count includes edges with only one endpoint in the set
that was split. So at most $2mK$ edges leave the box, and it has at most $m+2mK$ fragments, since each fragment
starts a walk or follows an edge that enters the box.

Let $W=\sum_Sd_S$, where the sum is over the final boxes. By \Cref{lem:time}, $F\le E+mW$. To bound $W$, consider a final box $S$ with $d_S>0$ and integrate
the number of crossing edges with an endpoint in $S$ over the longest side. The integral is at least $Kd_S$, since
the side contains no suitable midpoint. An edge of length $l$ contributes at most
$\min\{l,d_S\}$. We charge this contribution to the first $\min\{l,d_S\}$ time units of the edge, starting
from its endpoint in $S$. At these times the walk lies in the smallest box of $S$ enlarged by $d_S$ on
both sides in every coordinate. Every time is charged at most twice, once from each endpoint of its
edge. The enlarged boxes project to a set of length at most $3W$ in each coordinate, so
\Cref{lem:time} gives
\[
  KW\le2(E+3mW),\qquad\text{that is,}\qquad W\le\frac{2E}{K-6m}.
\]
Inserting this into $F\le E+mW$ proves the claim.
\end{proof}

We choose $K$ such that $2m/(K-6m)\le\zeta$. If $E=0$, then the final boxes contain no edge of positive length.

\subsection{Refining the Boxes}\label{sec:refine}

The boxes control the length inside the parts, but their diameters can still be large.
We now refine each box so that the diameters of the parts, weighted by the numbers of their fragments, add
up to a small fraction of the length inside the box. For this we use the fragmentation argument of~\cite{LiPathATSP2026}. Since our distances are symmetric, it can be applied directly to the visited vertices, and
crossings can be counted in either direction.

\begin{lemma}\label{lem:radii}
For all constants $m\ge1$ and $0<\tau<1$ there is a constant $M$ such that the following holds. Let $O$ be
a family of at most $m$ walks with vertex set $X$ and length $F=\ell(O)$. Then $X$ can be partitioned recursively, in every step splitting
one part into two, such that
\begin{enumerate}[label=(\roman*)]
\item every part that occurs has at most $M$ fragments,
\item the final parts $U$ satisfy
\begin{equation}\label{eq:stop}
  \sum_U\fr(U)\diam(U)\le\tau F ,
\end{equation}
\item every part is described within $X$ by at most $2M$ intervals of distances from vertices of $X$.
\end{enumerate}
\end{lemma}
\begin{proof}
Consider a part $U$ of positive diameter. Choose $a\in U$ such that some vertex of $U$ has distance $\diam(U)$ from $a$, and let the \emph{height} of a
vertex $v$ be $d(a,v)$. For a height $t$ that is not the height of a vertex, let $N_U(t)$ be the number of edges of $O$
inside $U$ that cross $t$. If we cut $U$ at several heights at once, we obtain \emph{slabs}, each of which consists of the vertices of $U$ between two consecutive heights. We use two facts.

First, each slab $S$ satisfies
\begin{equation}\label{eq:width}
  \fr(S)\le\fr(U)+\sum_{t\text{ bounding }S}N_U(t),
\end{equation}
since a fragment in $S$ starts a fragment of $U$ or enters $S$ through a bounding height. A slab
has at most two bounding heights, no matter how many heights we use. The same bound holds for the parts that occur when we split off the slabs one after the
other in increasing order of height. Second,
\begin{equation}\label{eq:coarea}
  \int_0^{\diam(U)}N_U(t)\,dt\le\ell(O[U]),
\end{equation}
where $O[U]$ denotes the edges of $O$ inside $U$, because each edge contributes the difference of the heights of its endpoints. If
we integrate only over some of the gaps between consecutive heights of vertices, then the right-hand side can be restricted
to the edges that cross one of these gaps.

We start with the single part $X$ and an upper bound $\beta=m$ on the number of fragments of every part. We stop as soon
as~\eqref{eq:stop} holds. Otherwise we perform one of two steps.

\smallskip\noindent\emph{Free splits.}
If a part can be split at a height that no edge crosses, we do this. Both sides contain a vertex of
$X$ and no fragment is broken, so both new parts have fewer fragments than the old one, and $\beta$ does not change.
This also covers the case $F=0$.

\smallskip\noindent\emph{Simultaneous splits.}
Suppose that no free split exists, so $N_U(t)\ge1$ in every gap of every part. Since~\eqref{eq:stop} fails, the diameters of the current parts
sum to more than $\tau F/\beta$. By~\eqref{eq:coarea}, the gaps with $N_U(t)>2\beta/\tau$ have total width
at most $\tau F/(2\beta)$. We group the remaining gaps of all parts according to
\[
  h\le N_U(t)<2h,\qquad h=1,2,4,\ldots
\]
There are at most $g(\beta):=1+\floor{\log_2(2\beta/\tau)}$ groups, so one of them has total width at least
$\tau F/(2\beta g(\beta))$. We cut all parts in every gap of this group. By~\eqref{eq:width}, the new
parts have at most $\beta'=\beta+4h$ fragments. By~\eqref{eq:coarea}, the edges that are cut in this step have total length at least
\begin{equation}\label{eq:progress}
  h\cdot\frac{\tau F}{2\beta g(\beta)}=\frac{\tau F}{8}\cdot\frac{\beta'-\beta}{\beta g(\beta)} .
\end{equation}

\smallskip\noindent\emph{Termination.}
Every edge is cut at most once. Since $x\,g(x)$ is increasing, summing~\eqref{eq:progress} over all simultaneous
splits gives, for the final value $\beta_{\mathrm{end}}$,
\[
  \int_m^{\beta_{\mathrm{end}}}\frac{dx}{x\,g(x)}\le\sum\frac{\beta'-\beta}{\beta g(\beta)}\le\frac8\tau .
\]
The integral diverges as $\beta_{\mathrm{end}}\to\infty$, because $\int dx/(x\log x)$ does. So $\beta_{\mathrm{end}}$ is at most
a constant $M$ that depends only on $m$ and $\tau$. Every step splits a part, so the process terminates. This proves~(i) and~(ii).

For~(iii), consider the sequence of parts that contain a fixed final part. The number of fragments increases by at most
$M-m$ in total along this sequence, and each free split decreases it by at least one. So there are at most $M$ free splits, and also at most $M$
simultaneous splits, in the sequence. Each of them restricts the part to one interval of distances from one vertex.
\end{proof}

\begin{proof}[Proof of \Cref{thm:pairs}]
Set $\tau=\zeta/(\sigma+1+2c_1)$. We take the final boxes of \Cref{sec:boxcuts} and apply \Cref{lem:radii} to the fragments in each of them, of which there are at most $m+2mK$. Let $M$ be the resulting constant. The combined partition uses at most $m+2M$
centers and at most $\max\{m+2mK,M\}$ fragments per part, and we choose these numbers as the bounds of the table. A cut that
separates visited vertices can be placed between two consecutive distances in $V$, so the table contains this partition of $X$, extended
to all of $V$.

We compare the candidate that the table obtains for this partition with $O$, without pruning. Replacing the fragments of $O$ in each final part by the candidate
of \Cref{lem:leaf} keeps the endpoints of all fragments, so it changes the excess by the change of the length. The lengths $w_U$ sum to at most $F$, and by~\eqref{eq:stop}, applied in each box, the terms $\fr(U)\diam(U)$ sum to at
most $\tau F$. With \Cref{lem:boxes}, the excess becomes at most
\[
  E+(\sigma-1)F+(\sigma+1+2c_1)\tau F=E+(\sigma-1+\zeta)F\le\bigl(1+(\sigma-1+\zeta)(1+\zeta)\bigr)E .
\]
The prize is at least $p(O)$, and pruning increases the excess by a factor of at most $1+\zeta$. For a sufficiently small constant $\zeta$, the
total factor is at most $\sigma+\xi$.
\end{proof}

\section{From \texorpdfstring{$k$}{k}-TSP to Orienteering}\label{sec:budget}

We now prove \Cref{thm:main-chain}. We first consider the quota problems, which follow directly from
\Cref{thm:pairs}, and then the budget.

\begin{proposition}\label{prop:chain}
Let $\rho\ge1$ and $\varepsilon>0$ be constants. A $\rho$-approximation for $k$-TSP with unit quotas yields
$(\rho+\varepsilon)$-approximations for $k$-stroll and for the minimum-excess path problem, also with prizes.
\end{proposition}
\begin{proof}
Apply \Cref{thm:pairs} with one pair $(s,t)$, $\sigma=\rho$, $c_0=0$, and $\xi=\varepsilon$, and return a walk of minimum length among
those in the list that meet the quota. Comparing with an optimal walk $O$, its excess is at most $(\rho+\varepsilon)E(O)$, and its length is at most
$(\rho+\varepsilon)\ell(O)$.
\end{proof}

\begin{theorem}\label{thm:budget}
Let $\rho\ge1$ and $\varepsilon>0$ be constants. A $\rho$-approximation for $k$-TSP with unit quotas yields a $(\rho+\varepsilon)$-approximation for
orienteering.
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.9cm,y=1.15cm,font=\small]
\foreach \i/\h in {0/.95,2/1.1}{
 \pgfmathtruncatemacro{\j}{\i+1}
 \draw[black!45,dashed] (\i,0) .. controls (\i+.26,\h) and (\i+.67,\h) .. (\j,0);
 \draw[very thick] (\i,0)--(\j,0);}
\foreach \i/\h in {1/.45,3/.55,4/.36}{
 \pgfmathtruncatemacro{\j}{\i+1}
 \draw[very thick] (\i,0) .. controls (\i+.26,\h) and (\i+.67,\h) .. (\j,0);
 \draw[black!45,densely dotted] (\i,0)--(\j,0);}
\foreach \i in {0,...,5}{\fill (\i,0) circle (1.6pt);}
\node[below] at (0,0) {$s$};
\node[below] at (5,0) {$t$};
\foreach \i in {1,...,4}{\node[below] at (\i,0) {$v_{\i}$};}
\end{tikzpicture}
\caption{Five segments of equal prize and $\rho=5/3$. The three segments of smallest excess are solved jointly,
and the other two are replaced by direct edges. The three kept segments use at most $3/5$ of the total excess, so an
approximation within $5/3$ respects the budget.}
\label{fig:bypass}
\end{figure}

The idea is shown in \Cref{fig:bypass}. Blum et al.~\cite{BCKLMM2007} and Bansal et al.~\cite{BBCM2004}
reduce orienteering to the minimum-excess path problem by keeping one part of an optimal walk whose excess is
small. We cut the walk into many segments, as in the Euclidean case~\cite{CH2008,GKR2022}, keep those of smallest excess, and solve them jointly. The algorithm uses a constant integer $m$ and works as follows.
\begin{enumerate}[label=(\arabic*)]
\item Guess a sequence $s=v_0,v_1,\ldots,v_{m-1},v_m=t$ of vertices, where repetitions are allowed, and a set $I\subseteq\{1,\ldots,m\}$ of
segments to keep. Set the prizes of $v_0,\ldots,v_m$ to zero; the final walk visits these vertices in any case.
\item Compute the list of \Cref{thm:pairs} for the pairs $(v_{i-1},v_i)$ with $i\in I$. For $i\notin I$ use the edge
$v_{i-1}v_i$.
\item For each family in the list, concatenate the $m$ walks in their order. Among all resulting walks of length at most $B$, return one
of maximum prize.
\end{enumerate}

\begin{proof}[Proof of \Cref{thm:budget}]
If $B<d(s,t)$, the instance is infeasible. Consider an optimal walk, shortcut such that it visits every vertex other than
$s$ and $t$ at most once and visits $s$ and $t$ only as its endpoints. Let $\Pi$ be the total prize of its vertices other than $s$ and $t$. We may assume $\Pi>0$.

Choose a rational $\gamma$ with $\rho<\gamma<\rho+\varepsilon$ and an integer constant $m$ such that
\[
  a=\floor{m/\gamma}\qquad\text{satisfies}\qquad\frac am\ge\frac1{\rho+\varepsilon} .
\]
We cut the optimal walk into $m$ consecutive segments of prize $\Pi/m$ each. For this purpose, we may cut at a vertex and
divide its prize arbitrarily between the adjacent segments, and several cuts may be at the same vertex. This
division is used only to compare prizes; our walk collects the full prize of every vertex it visits.

Let $D_i$ be the distance between the endpoints of segment $i$ and let $e_i$ be its excess. Let $I$ contain the $a$ segments of
smallest excess. Then
\begin{equation}\label{eq:bypass}
  \gamma\sum_{i\in I}e_i\le\gamma\,\frac am\sum_{i=1}^me_i\le\sum_{i=1}^me_i .
\end{equation}
Consider the guess with these cut vertices and this set $I$. Apply \Cref{thm:pairs} with $\sigma=\rho$, $c_0=0$, and $\xi=\gamma-\rho$, and compare
with the kept segments of the optimal walk. Some family in the list yields a walk of length at most
\[
  \sum_{i=1}^mD_i+\gamma\sum_{i\in I}e_i\le\sum_{i=1}^m(D_i+e_i)\le B .
\]
It collects at least the prize that the segments in $I$ collect at vertices other than cut vertices, and it
visits all cut vertices. Hence it collects at least $\frac am\Pi$ in addition to the prizes of $s$ and $t$, which is at least a
$1/(\rho+\varepsilon)$ fraction of the optimum. Since $m$ is a constant, the number of guesses is polynomial.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main-chain}]
\Cref{prop:chain} gives the claim for $k$-stroll and the minimum-excess path problem. \Cref{thm:budget} gives the claim for orienteering.
\end{proof}

\section{Primal--Dual Growth and Repair}\label{sec:growth}

The proofs of \Cref{thm:main-lmp,thm:main-back,thm:main-pctsp} share one tool, the primal--dual growth of Goemans and
Williamson~\cite{GW1995} in the rooted form used by Gholami et al.~\cite{GHJMY2026}. We use it in the
following situation. We have a tour and may insert excursions at any vertex that it visits, in order to
reach further vertices, or we may pay a value for a vertex that we do not reach. The growth is computed once, before the tour
is known. When the tour is known, we obtain the excursions from the edges that were recorded during the growth.

\subsection{The Growth and Its Record}\label{sec:record}

Let $T\subseteq V$ be a nonempty set of vertices, the \emph{base}, and let every vertex $v\notin T$ have a budget
$\beta_v\in[0,\infty]$. The growth maintains a partition of $V$ into \emph{blocks} and a \emph{load} on
every edge, which is initially zero. Initially, $T$ is one block, the base block, and every other vertex is a block of its own. The base block is always
\emph{active}. Another block is active as long as some vertex in it has budget left. In each active block other than the base block,
one vertex with remaining budget, the first one in a fixed order, is the \emph{payer} and pays at unit rate.
The base block pays nothing. Every active block increases the load of all edges leaving it at
unit rate, so an edge between two active blocks is loaded at rate two. When the load of an edge reaches its length, the edge becomes
\emph{tight}, its two blocks merge, and we record the edge. If one of them is the base block, then the remaining budgets
in the other block are frozen. When the budget of a payer is exhausted, the next vertex pays, or the block becomes inactive.
Simultaneous events are processed in a fixed order. The growth ends when only the base block is left. The \emph{record} of the growth consists of
the recorded edges in their order, all blocks with the times at which they are active, and their payers.

For a block $C$ other than the base block, let $l_C$ be the total time during which $C$ is active. The following facts are immediate.
\begin{itemize}
\item No vertex pays more than its budget, and the payer of a block lies in the block.
\item The load of an edge never exceeds its length, and recorded edges are tight.
\item If every vertex has distance at most $D$ from $T$, then the growth ends by time $D$, since an edge between a vertex and the base
is loaded at least at unit rate until its endpoints are in one block.
\item There are at most $|V|$ mergers and at most $|V|$ exhausted budgets, and all times are obtained by additions,
subtractions, comparisons, and divisions by two. So the growth runs in polynomial time.
\end{itemize}

We will often use the following consequence of the second fact. If a tour through $T$ visits a vertex of a block $C$ other than the base block, then
it crosses the boundary of $C$ at least twice. The same holds for a walk with both endpoints in $T$. Hence, for every such walk $P$,
\begin{equation}\label{eq:crossing}
  2\sum_{C:\,C\cap V(P)\ne\emptyset}l_C\le\ell(P),
\end{equation}
where the sum is over blocks other than the base block. For several walks, we add these inequalities.

\subsection{Repairing a Tour}\label{sec:repair}

The following lemma extends a tour that visits a set $Y\supseteq T$ to further vertices, which we call \emph{repairing} the tour. It connects these vertices to $Y$ by a forest.
Doubling the forest gives
closed excursions that can be inserted into the tour at the vertices where the forest is attached to $Y$. The proof combines the degree count of Goemans and Williamson~\cite{GW1995} with the way in which Gholami et
al.~\cite{GHJMY2026} describe the vertices that remain after superfluous parts have been removed.

\begin{lemma}\label{lem:repair}
Consider the record of a growth with base $T$ and budgets $\beta$. For $Y\supseteq T$ let
\[
  \Lambda(Y)=\sum_{C:\,C\cap Y=\emptyset}l_C .
\]
We can compute in polynomial time a set $U\supseteq Y$ and a forest $F$ of recorded edges that connects every vertex of $U$ to $Y$ such that
\begin{equation}\label{eq:repair}
  2\ell(F)+4\beta(V\setminus U)\le4\Lambda(Y).
\end{equation}
In particular, $U$ contains all vertices with infinite budget.
\end{lemma}
\begin{proof}
We contract $Y$ to one vertex, the \emph{contracted root}. We scan the recorded edges in their order and keep an edge
unless it closes a cycle. Let $F_Y$ be the resulting spanning tree.

\smallskip\noindent\emph{Blocks are connected in the tree.}
We claim that for every block $C$, the edges of $F_Y$ with both original endpoints in $C$ connect the vertices of $C$ after the contraction. Their number is therefore
\begin{equation}\label{eq:rank}
  |C\setminus Y|-\ind[C\cap Y=\emptyset].
\end{equation}
The recorded edges inside $C$ connect $C$, and up to the formation of $C$ no recorded edge crosses the
boundary of $C$. If such an edge is skipped in the scan, its endpoints are already connected by earlier edges. The connecting path consists of
edges inside $C$: a path that leaves $C$ and returns could do so only through the contracted root, and a simple path passes through this vertex only once.
This proves the claim.

\smallskip\noindent\emph{The closure.}
A block disjoint from $Y$ in which all budgets are exhausted at some time is called a \emph{prunable set}; its vertices may be omitted together. For a set $Z$ of vertices that contains the contracted root,
the \emph{closure} of $Z$ is the smallest set that contains $Z$, is connected in $F_Y$, and whose complement is a union of prunable sets. It exists because these properties
are preserved under intersection. We compute it by repeatedly adding the paths between vertices of the current set and adding omitted
vertices that are contained in no completely omitted prunable set. Let $U$ be the closure of the contracted root alone, with the original vertices of $Y$
restored, and let $F$ consist of the edges of $F_Y$ inside $U$.

\smallskip\noindent\emph{Degrees.}
Consider a time between two events. We contract the parts of the current blocks in $U$ to single nodes, and we contract all blocks
that meet $Y$ to one node. By~\eqref{eq:rank} and since intersections of subtrees are connected, $F$ becomes a tree on these nodes. Let $j$ be the number of active
blocks disjoint from $Y$ that meet $U$, and let $i$ be the number of inactive ones. The tree has $1+j+i$ nodes, so the degrees sum to $2(j+i)$. Every inactive node
has degree at least two; otherwise the block would be a prunable set whose vertices could be omitted. So the degrees of the node
of $Y$ and of the $j$ active nodes sum to at most $2(j+i)-2i=2j$. This bounds the rate at which the edges of $F$ are loaded at this time.

\smallskip\noindent\emph{Integration.}
A vertex $v\in V\setminus U$ lies in an omitted prunable set $A$. It paid its whole budget in blocks contained in
$A$, and these blocks are disjoint from $U$. Therefore the active blocks that are disjoint from $Y$ and meet $U$ have total active time at most
$\Lambda(Y)-\beta(V\setminus U)$. The edges of $F$ are tight, so
\[
  \ell(F)\le\int2j\,dt\le2\bigl(\Lambda(Y)-\beta(V\setminus U)\bigr),
\]
and multiplying by two proves~\eqref{eq:repair}. The bound shows that no vertex with infinite budget is omitted.
\end{proof}

\subsection{Free Edges}\label{sec:restore}

At several points we buy a few edges and treat them as free afterwards, that is, we set their lengths to zero and replace all distances by shortest-path distances.
At the end we \emph{restore} the free edges, that is, we replace them by original edges. The following lemma bounds the cost.

\begin{lemma}\label{lem:restore}
Suppose that the endpoints of each free edge are connected in a forest of total length $Z$, measured with the original lengths. Then a tour that uses free
edges can be turned into a tour without free edges that visits the same vertices, at additional cost at most $2Z$.
\end{lemma}
\begin{proof}
Remove all free edges from the tour and add one copy of each tree of the forest that is needed to reconnect it, including every tree that was used to reach a visited vertex.
The resulting multigraph is connected. Each of these trees contains both endpoints of every free edge inside it, so it has an even number of vertices of odd degree. We process the tree from the leaves to a root and add a second copy of the edge from a vertex
to its parent whenever the vertex has odd degree. Afterwards all degrees are even, the root included, and an Euler tour is the desired tour.
\end{proof}

The same argument joins several walks to one tour if a forest of length $Z$ connects all their endpoints.

\subsection{Truncating Penalties}\label{sec:cap}

A penalty can be much larger than the cost of visiting the vertex. The next lemma replaces penalties by smaller ones that are proportional to lengths of tours. A tour for the
smaller penalties can be repaired such that it is good for the original ones.

\begin{lemma}\label{lem:cap}
Given a root $r$ and penalties $w\ge0$ with $w_r=0$, we can compute in polynomial time penalties $p$ with $0\le p\le w$ such that
\begin{enumerate}[label=(\roman*)]
\item $p(O)\le2\ell(O)$ for every tour $O$ through $r$, and
\item every tour $H$ through $r$ can be extended in polynomial time by inserting excursions to a tour $H^+$ with
\[
  \ell(H^+)+w(V\setminus V(H^+))\le\ell(H)+p(V\setminus V(H)).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Run the growth with base $\{r\}$ and budgets $w_v/4$, and let $p_v$ be four times the amount paid by $v$. If a vertex of $O$ pays in a
block $C$, then $O$ meets $C$. Since each block has one payer at a time, \eqref{eq:crossing} gives $2\cdot p(O)/4\le\ell(O)$, which is~(i).
For~(ii), apply \Cref{lem:repair} with $Y=V(H)$ and insert the doubled forest into $H$. A block disjoint from $V(H)$ is paid for by vertices outside $V(H)$, so
$4\Lambda(V(H))\le p(V\setminus V(H))$, and the claim is~\eqref{eq:repair}.
\end{proof}

As a first application, \Cref{lem:cap} gives an LMP $2$-approximation for PCTSP. Take $w=2\pi$ and repair the tour
that consists of the root only. The result $H$ satisfies $\ell(H)+2\pi(V\setminus V(H))\le p(V)$, and for every tour $O$ we have
$p(V)\le2\ell(O)+2\pi(V\setminus V(O))$ by~(i) and $p\le2\pi$.

\section{From an LMP Guarantee to \texorpdfstring{$k$}{k}-TSP: Outline}\label{sec:transfer}

\Cref{sec:transfer,sec:interpolate,sec:fractional,sec:sampling,sec:collapse} prove
\Cref{thm:main-lmp}. In this section we fix the notation, state three lemmas, derive the theorem from them,
and prove the first lemma. We are given an LMP $\alpha$-approximation for PCTSP and want to solve $k$-TSP
with a unit quota $q$. We may assume $\alpha\le2$, since \Cref{sec:cap} gives an LMP $2$-approximation.
We write $\kappa=1+\ln2$.

\subsection{Why a Uniform Penalty Is Not Enough}\label{sec:break}

Scale the edge lengths such that some tour of length at most one visits $q$ customers, and let $N(P)$ denote the number of
customers that a tour $P$ visits. If we call the LMP algorithm with penalty $\lambda/\alpha$ on every customer, then~\eqref{eq:LMP}
gives
\begin{equation}\label{eq:lagrange}
  \ell(P)+\lambda(q-N(P))\le\alpha .
\end{equation}
If $P$ visits fewer than $q$ customers, then its length is at most $\alpha$, but the quota is not met. If $P$ visits more than $q$ customers, then its length can exceed
$\alpha$. For two such tours $P_1$ and $P_2$ for the same penalty with $N(P_1)<q<N(P_2)$, a convex combination has $q$ customers and length at most $\alpha$ on average, but in general
it does not correspond to a tour. To obtain a tour we have to know which parts of $P_1$ and $P_2$ can be exchanged, and how they are connected. In our proof we therefore first
construct a set of small parts that can be exchanged, and only then search for a penalty.

\subsection{Allowing a Small Shortfall}\label{sec:criterion}

The next lemma shows that we may miss a small fraction of the quota and that we may assume a small diameter.

\begin{lemma}[Completing a partial quota]\label{lem:criterion}
Let $\sigma\ge1$ be a constant. Suppose that for every rational constant $0<\delta<1$ there are a constant $c_\delta>0$ and a polynomial-time algorithm
that, given an instance with a root and of diameter at most $c_\delta$ in which some tour of length at most one visits $q$ customers, returns a tour $H$ with
\begin{equation}\label{eq:partial}
  N(H)\ge(1-\delta)q\qquad\text{and}\qquad\ell(H)\le\sigma+\delta .
\end{equation}
Then $k$-TSP admits a $(\sigma+\varepsilon)$-approximation for every constant $\varepsilon>0$.
\end{lemma}

The proof is in \Cref{sec:near}. It calls the algorithm repeatedly on instances with copies of customers. The copies give partial credit for customers that are
already visited, and every call at least halves the number of missing customers or completes the quota with a short piece of a tour.

\subsection{Positions, Items, and Plans}\label{sec:plan}

From now on, consider an instance as in \Cref{lem:criterion}, let $D$ be its diameter, and let $O$ be an unknown tour of length at most one that visits exactly $q$ customers. We think of $O$ as traveling between certain
\emph{positions} and collecting the customers on excursions from the positions, which we call \emph{services}. If $O$ spends length $L$ on the travel and length $C$ on the services, we aim for a tour of length about
$\kappa L+\alpha C\le\max\{\kappa,\alpha\}(L+C)$. We now define the objects that represent travel and services.

\begin{itemize}
\item An \emph{item} is a closed walk from a vertex, together with a cost that is at least its length and a set of customers on the walk that it \emph{claims}. Its \emph{gain} is the number of claimed
customers. The walk may visit further customers, but only the claimed ones count.
\item Items are grouped into \emph{item classes}. We use at most one item of each item class, and items of different item classes claim disjoint sets of customers.
\item A \emph{plan} at a position $v$ consists of a closed walk from $v$ of length at most a small constant, the \emph{connecting walk}, and items attached to
vertices of this walk, at most one from each item class. Its gain is the total gain of its items, and its cost is the length of the connecting walk plus the total cost of the items. The \emph{empty plan} has gain and cost zero.
\item Each position $v$ offers a constant number of plans, including the empty plan, of which we use one. Plans at different positions use different item classes.
\end{itemize}
Hence, if we choose one plan at each position that a tour visits, we obtain a tour whose number of customers is at least the sum of the gains.
Once we pay for the connecting walk of a plan, we may also use any subset of its items. This is what makes an exchange in small steps possible.

At a price $\lambda\ge0$ per customer, the best plan at $v$ has \emph{net value}
\begin{equation}\label{eq:net}
  u_v(\lambda)=\max_j\{\lambda g_{vj}-c_{vj}\}\ge0,
\end{equation}
where the maximum is over the plans at $v$ and $g_{vj}$ and $c_{vj}$ are their gains and costs.

\paragraph{Reaching the positions.}
We have a \emph{base} $T\ni r$ of vertices that are already connected, and a collection of \emph{walk groups}. Each group is a probability distribution with finite support on walks with both endpoints in $T$, where the trivial walk is allowed. We will sample walks from these
groups to reach positions. Each position $v$ has a \emph{weight} $x^*_v\in(0,1]$, which is the extent to which a fractional solution uses the services at $v$.
Let $L_*$ be the sum of the expected lengths of the groups, and let $z_v$ be the sum over all groups of the probability that a walk of the group visits $v$. Different positions
at the same vertex are treated as different vertices at distance zero.

\paragraph{Accuracy.}
Given $0<\delta<1$, we fix a constant $\eta$ with $0<\eta\le\min\{10^{-10},\delta/100\}$ such that $1/\eta$ is an integer. All further accuracy parameters are powers of $\eta$. We set
\begin{equation}\label{eq:residual}
  q_0=(1-10\eta)q,\qquad\omega=\eta^4,\qquad h=\eta^8 .
\end{equation}
We aim for $q_0$ customers, where $q_0$ need not be an integer. Every item will claim at most $\omega q$ customers, the connecting walks will have length at most $\eta$, and the walks in
the groups will have length at most $3h$. We assume $D\le\eta^{24}$ and $q\ge1/\omega$.
We also assume that different vertices have positive distance. Otherwise we add $\eta D/|V|$ to the distance between any two different vertices, where we may assume $D>0$, and then divide all
distances by $1+\eta$. This does not increase the diameter, and the tour $O$, which we may assume to visit every vertex at most once, still has length at most one. With respect to the original distances,
every tour is longer by a factor of at most $1+\eta$. After increasing
$\alpha$ by at most $\eta$, we may assume that $\alpha\le2$ is rational, and we fix a rational number
$\gamma_0$ with $\max\{\alpha,\kappa\}\le\gamma_0\le\max\{\alpha,\kappa\}+\eta$, which is the factor that we aim for.

\subsection{The Two Main Lemmas}

The first lemma constructs positions, plans, and walk groups from the LMP algorithm. In its statement, some short connections have been bought and are free. The second lemma
turns the result into a tour.

\begin{lemma}[Constructing the plans]\label{lem:make}
Under the assumptions above, we can compute in polynomial time a set of edges that we make free, a base, walk groups, positions with weights $x_v^*$, and at most two nonempty plans at each position such that
the bounds of \Cref{sec:plan} hold and
\begin{align}
  z_v&\ge(1-2\eta)x_v^* &&\text{for every position }v\notin T,\label{eq:meetstar}\\
  (\gamma_0+10\eta)L_*+\lambda q_0-\sum_vx_v^*u_v(\lambda)&\le\gamma_0+20\eta&&\text{for every }\lambda\ge0.\label{eq:target}
\end{align}
Restoring the free edges and the connections inside the base costs at most $10\eta^2$.
\end{lemma}

Inequality~\eqref{eq:target} expresses that the travel, at factor $\gamma_0$, and the services together cost at most about $\gamma_0$ and have total gain at least $q_0$. Indeed, if a fractional selection of plans with weights $x_v^*$ had gain $q_0$ and
cost $C$, then $\sum_vx_v^*u_v(\lambda)\ge\lambda q_0-C$ for every $\lambda$. We only need this consequence, and different prices may use different plans. For example, a position that offers
a plan with gain $3$ and cost $1$ and a plan with gain $5$ and cost $2$ has value at least $4\lambda-3/2$ for every $\lambda$, although no plan has gain $4$.

\begin{lemma}[Rounding the plans]\label{lem:round}
Given the objects of \Cref{lem:make}, we can compute in polynomial time a tour that may use the free edges, visits at least $q_0-\omega q$ customers, and has length at most
$\gamma_0+51\eta+8D$.
\end{lemma}

The rounding stops just before the number of customers reaches $q_0$. Since every single step adds at most $\omega q$ customers, the loss is at most $\omega q$, no matter how
expensive the next step would be.

\begin{proof}[Proof of \Cref{thm:main-lmp}, assuming \Cref{lem:criterion,lem:make,lem:round}]
Set $\sigma=\max\{\alpha,\kappa\}$ with the original value of $\alpha$. Let $\delta$ be as in \Cref{lem:criterion} and set $c_\delta=\eta^{24}$. If
$q<1/\omega$, then we visit $q$ arbitrary customers by round trips from the root, at cost at most $2D/\omega<1$. Otherwise we apply \Cref{lem:make,lem:round} and restore the free edges.
The resulting tour visits at least $q_0-\omega q\ge(1-\delta)q$ customers, and its length with respect to the original distances is at most
\[
  (1+\eta)\bigl(\gamma_0+51\eta+8D+10\eta^2\bigr)\le(1+\eta)(\gamma_0+52\eta)\le(1+\eta)(\sigma+54\eta)\le\sigma+\delta .
\]
This is~\eqref{eq:partial}, and \Cref{lem:criterion} completes the proof.
\end{proof}

In \Cref{sec:interpolate} we prove \Cref{lem:round}. The proof shows how~\eqref{eq:meetstar} and~\eqref{eq:target} are used, which motivates their construction. The proof of \Cref{lem:make}
then has three steps. In \Cref{sec:fractional} we set up a linear program that selects travel and services, where the services are found by the LMP algorithm. In \Cref{sec:sampling} we sample from its solution, so that every customer is claimed by at most one item class and every item is small.
In \Cref{sec:collapse} we combine nearby services to plans.

\subsection{Completing the Quota}\label{sec:near}

\begin{proof}[Proof of \Cref{lem:criterion}]
We may replace $\sigma$ by a slightly larger rational number. Choose a rational $u$ with $0<u<\min\{1/4,\varepsilon/8\}$, set $c_2=\sigma+1$, and
let $\delta$ be a rational number with $0<\delta\le u^2/(16c_2^2)$. We first meet the full quota on instances with a tour $O$ of length at most one that visits $q$ customers and with diameter
\[
  D\le c:=\min\{c_\delta,u/2\}.
\]

\paragraph{The invariant.}
We maintain a tour $S$ of length at most $\sigma+2u\le c_2$, initially consisting of the root. The customers of $S$ are called \emph{old} and the others \emph{new}. Let $b=q-N(S)>0$ be the number of missing
customers, and set
\[
  \lambda=\frac{u^2}{c_2b}.
\]
We apply \Cref{lem:cap} with penalty $w_v=\lambda$ for each old customer and $w_v=0$ for all other vertices. We obtain $p_v\le\lambda$ and, by \Cref{lem:cap}(i), $p(S)\le2c_2$. The price $\lambda$ is chosen such that
fewer than $c_2b/u$ new customers are worth at most $u$, whereas a tour with at least $c_2b/u$ new customers contains a short arc, that is, a short piece of consecutive edges, with $b$ of them.

\paragraph{One call.}
Let $n=|V|$. We create $n$ copies of each new customer and
\[
  m_v=\max\{1,\ceil{np_v/\lambda}\}\le n
\]
copies of each old customer $v$, and ask for $q'=nb+\sum_{v\text{ old}}m_v$ copies. If $O$ misses $j$ old customers, it visits at least $b+j$ new ones, and their copies make up for the missing copies. So $O$ meets the quota $q'$. Copies have distance zero, so
the diameter is still at most $c\le c_\delta$, and we can call the given algorithm. Its answer is a tour $P$ of length at most
$\sigma+\delta\le\sigma+u$.

Let $X$ be the number of new customers that $P$ visits and let $W$ be the set of old customers that $P$ misses. Counting copies gives
$nX+\sum_{v\text{ old}}m_v-\sum_{v\in W}m_v\ge(1-\delta)q'$, that is,
\[
  nX-\sum_{v\in W}m_v\ge nb-\delta q' .
\]
We multiply by $\lambda/n$. On the one hand, $p_v\le\lambda m_v/n$. On the other hand, $\lambda m_v/n\le p_v+\lambda/n$, so $\lambda q'/n\le\lambda b+p(S)+\lambda\le4c_2$. Therefore
\begin{equation}\label{eq:positive-step}
  \lambda X-p(W)\ge\lambda b-4c_2\delta\ge\frac{\lambda b}2,
\end{equation}
where the last step uses $\lambda b=u^2/c_2$ and the choice of $\delta$.

\paragraph{Append an arc or replace the tour.}
Suppose first that $X\ge c_2b/u$. Mark each new customer once on $P$. On average over the starting point, an arc of $P$ through $b$ consecutive marks has length at most $b\,\ell(P)/X\le u$. We append such an arc to $S$
using two edges to the root. The quota is met, at total length at most $\sigma+2u+u+2D\le\sigma+4u$.

Now suppose $X<c_2b/u$. We repair $P$ by \Cref{lem:cap}(ii). Let $m$ be the number of old customers that the repaired tour $P^+$ still misses. Then
\[
  \ell(P^+)-\ell(P)+\lambda m\le p(W)\le\lambda\Bigl(X-\frac b2\Bigr).
\]
Since $P^+$ visits all vertices of $P$, it visits at least $X-m\ge b/2$ more customers than $S$, and it is longer than $P$ by at most $\lambda X<u$. We replace $S$ by $P^+$, which has length at most
$\sigma+2u$. The number of missing customers is at least halved, so after at most $1+\ceil{\log_2q}$ calls the quota is met.

\paragraph{General instances.}
Consider an arbitrary instance of $k$-TSP with a unit quota and diameter $D>0$. We divide all distances by $jD$ for each integer $j$ from $\ceil{1/c}$ to $\ceil{1/c}+n$ and apply the algorithm above, which we
stop after its polynomial time bound, ignoring answers that do not meet the quota. The resulting diameter is at most $c$. Since $\OPT\le nD$, there is a smallest $j$ in this range with $jD\ge\OPT$, and $jD\le\OPT+\ceil{1/c}D$. For this $j$ we obtain a tour of length at most
\[
  (\sigma+4u)\bigl(\OPT+\ceil{1/c}D\bigr)
\]
with respect to the original lengths. This has the form required in \Cref{thm:pairs}. Applying \Cref{thm:pairs} with the single pair $(r,r)$, for which the excess is the length, gives a tour of length at most
$(\sigma+\varepsilon)\OPT$ that meets the quota.
\end{proof}

\section{Crossing the Quota at One Price}\label{sec:interpolate}

In this section we prove \Cref{lem:round}. The positions, plans, and walk groups are fixed. At a single price we first bound the cost of a random solution, in
analogy to~\eqref{eq:lagrange} (\Cref{sec:discount,sec:oneprice}). We then find a price at which one solution has gain less than $q_0$ and another one has gain at least $q_0$, and we move
from one to the other in small steps (\Cref{sec:laststep}).

\subsection{The Cost of Reaching the Positions}\label{sec:discount}

This subsection only concerns the travel, and we also use it in \Cref{sec:collapse}. Let positions with amounts $0<x_v\le1$ and arbitrary values $u_v\ge0$ be given, together with walk groups whose walks have both endpoints in the base $T$. Let $L$ be the sum of the expected lengths of the groups. We contract the base to one vertex, and we suppose that every position $v$ outside the base satisfies
\begin{equation}\label{eq:meet}
  z_v=\sum_g\Pr[\text{the walk of group }g\text{ visits }v]\ge(1-2\eta)x_v .
\end{equation}
Other vertices have amount and value zero. We want to connect some of the positions, and we pay $u_v$ for each position that we do not reach.
As in the sample-and-augment algorithms of Gupta, Kumar, P\'al, and Roughgarden~\cite{GKPR2007} for network design, we
buy a random part of the solution and then connect what is missing.

\paragraph{Sampling and repairing.}
The function $\phi+2e^{-\phi}$ has its minimum $1+\ln2=\kappa$ at $\phi=\ln2$. We fix a rational $\phi\in(0,1)$ for which its value is at most $\kappa+\eta$. We select each group independently with probability $\phi$ and draw a walk from each selected group. Let $Q$ be the
collection of these walks, and let $M_v$ be the number of them that visit $v$. We run the growth of \Cref{sec:growth} with base $T$ and budgets $u_v/4$, and let $\tau_v\le u_v/4$ be the total amount paid by $v$. Then we apply \Cref{lem:repair} with $Y=T\cup V(Q)$. We obtain a set $S\supseteq Y$ of \emph{reached} vertices and a forest that connects them to $Y$, the \emph{repair forest}, which we double. We define
\begin{equation}\label{eq:reach-cost}
  \mathcal P(Q)=\ell(Q)+4\sum_v\tau_v\ind[M_v=0].
\end{equation}

\begin{lemma}[Cost of reaching positions]\label{lem:discount}
Let $S$ be the set of reached vertices, and let $c_{\mathrm{acc}}$ be the length of $Q$ plus the length of the doubled forest. Then
\begin{align}
  c_{\mathrm{acc}}+u(V\setminus S)&\le\mathcal P(Q),\label{eq:reach-bound}\\
  \E\,\mathcal P(Q)&\le(\kappa+9\eta)L+\sum_v(1-x_v)u_v .\label{eq:reach-mean}
\end{align}
Inequality~\eqref{eq:reach-bound} remains true if $Q$ contains additional \emph{temporary} walks with both endpoints in $T$, whose lengths are counted in $\ell(Q)$ but which are not counted in $M_v$, and if $Y$ contains, in addition to $T$ and the vertices of all other walks, an arbitrary subset of the vertices of the temporary walks.
\end{lemma}
The first term on the right-hand side of~\eqref{eq:reach-mean} pays for the travel, and the second one is what a solution loses that reaches $v$ to the extent $x_v$.
\begin{proof}
A block that is disjoint from $Y$ is paid for by vertices with $M_v=0$. Hence $4\Lambda(Y)\le4\sum_v\tau_v\ind[M_v=0]$, also with temporary walks, and~\eqref{eq:reach-bound} follows from \Cref{lem:repair}.

For the expectation, note that a walk that visits the payer of a block crosses the boundary of the block at least twice, so~\eqref{eq:crossing}, summed over the groups, gives
\begin{equation}\label{eq:mean-crossing}
  2\sum_v\tau_vz_v\le L .
\end{equation}
By independence, $\Pr[M_v=0]\le e^{-\phi z_v}$. We claim that for every position $v$ outside the base
\[
  e^{-\phi z_v}\le1-x_v+(e^{-\phi}+4\eta)z_v .
\]
If $z_v\le1$, then convexity of the exponential function gives $e^{-\phi z_v}\le1-z_v+e^{-\phi}z_v$, and~\eqref{eq:meet} implies $x_v\le(1+4\eta)z_v$. If $z_v>1$, then $e^{-\phi z_v}\le e^{-\phi}z_v$ and $x_v\le1$. All other vertices have $\tau_v=0$. We multiply the claim by $4\tau_v\le u_v$, sum over $v$, use~\eqref{eq:mean-crossing}, and add the
expected length $\phi L$ of $Q$. This yields
\[
  \E\,\mathcal P(Q)\le(\phi+2e^{-\phi}+8\eta)L+\sum_v(1-x_v)u_v,
\]
and~\eqref{eq:reach-mean} follows from the choice of $\phi$.
\end{proof}

All expectations can be computed exactly, from the probabilities that a group visits or avoids a vertex. So we can fix the groups one after the other without increasing the conditional expectation of $\mathcal P(Q)$.

\subsection{The Cost at a Fixed Price}\label{sec:oneprice}

Fix a price $\lambda\ge0$ and write $u_v=u_v(\lambda)$ for the net value~\eqref{eq:net}. We apply \Cref{lem:discount} with $x=x^*$ and $L=L_*$, which is possible by~\eqref{eq:meetstar}, and define
\begin{equation}\label{eq:J}
  J_\lambda(Q)=\mathcal P(Q)-\sum_vu_v+\lambda q_0 .
\end{equation}
Since $\kappa\le\gamma_0$, inequalities~\eqref{eq:reach-mean} and~\eqref{eq:target} give
\begin{equation}\label{eq:U}
  \E J_\lambda\le(\gamma_0+10\eta)L_*+\lambda q_0-\sum_vx_v^*u_v\le U_*,\qquad\text{where }U_*=\gamma_0+20\eta .
\end{equation}
Suppose that we use a plan of maximum net value at every position in $S$, and let $G$ be the total gain. These plans cost $\lambda G-u(S)$, so~\eqref{eq:reach-bound} yields
\begin{equation}\label{eq:under}
  \text{total length}\le J_\lambda(Q)-\lambda(q_0-G).
\end{equation}
This is the analogue of~\eqref{eq:lagrange}. If $G<q_0$, then the length is at most $J_\lambda(Q)$. If $G\ge q_0$, it can be larger.

\subsection{Stopping before the Last Item}\label{sec:laststep}

For a fixed price, a \emph{solution} consists of the sampled walks, the repair forest, and one plan at every reached position. Its gain is the total gain of these plans. We call a solution \emph{insufficient} if its gain is less than $q_0$ and \emph{sufficient} otherwise. We search for a price at which both types occur. Then we transform an insufficient solution at this price into a sufficient one, by changing the sampled walks, the repair forest, and
finally the choice among plans of equal net value, such that in every step only one position is added or changes its plan. We look at the first step that leads to a sufficient solution. The next lemma describes the
result. Its proof is in \Cref{sec:records}.

\begin{lemma}[The last position]\label{lem:path}
Suppose that $\E J_\lambda\le U_*$ for every $\lambda\ge0$, that $L_*\le4$, that all walks in the groups have length at most $3h$, and that the maximum gains of the positions sum to at least $q_0$. Then we can compute in polynomial time either a
sufficient solution at price zero of length at most $U_*+30\eta$, or a price $\lambda$, a position $v$, two plans at $v$, and a choice of plans at other positions with the following properties. Let $G_0$ be the total gain of the plans at the other positions. Their cost, together with
the cost of reaching all these positions and $v$, is at most
\begin{equation}\label{eq:reserve}
  U_*+30\eta+8D+\lambda(G_0-q_0)+u
\end{equation}
for a number $u\ge0$ such that both plans at $v$ have net value at least $u$. The gain of the first plan is less than $q_0-G_0$, and the gain of the second plan is at least $q_0-G_0$.
\end{lemma}

If $v$ is a position that was not reached before, then the first plan is empty and $u=0$. If the plan at $v$ changes, then both plans have maximum net value $u=u_v(\lambda)$.

\begin{proof}[Proof of \Cref{lem:round}, assuming \Cref{lem:path}]
We check the assumptions of \Cref{lem:path}. The first one is~\eqref{eq:U}. For $\lambda=0$ all net values are zero, so~\eqref{eq:target} gives $L_*\le(\gamma_0+20\eta)/(\gamma_0+10\eta)\le4$. Dividing~\eqref{eq:target} by $\lambda$ and letting $\lambda\to\infty$ gives
$\sum_vx_v^*\max_jg_{vj}\ge q_0$, and $x_v^*\le1$.

If \Cref{lem:path} returns a solution at price zero, we are done. Otherwise we keep the plans at the other positions and transform the first plan at $v$ into the second one. We pay for the connecting walks of both plans, so that the items of both plans are available. For each item class that occurs in one of
the two plans, we replace the item of the first plan by the item of the second plan, where a missing item counts as an empty one. We perform these replacements one after the other, first those that do not decrease $\lambda\cdot\text{gain}-\text{cost}$, and then the others.

Let $b_1,b_2\le\eta$ be the lengths of the two connecting walks. The total value $\lambda\cdot\text{gain}-\text{cost}$ of the items is at least $u+b_1$ at the beginning and at least $u+b_2$ at the end. By the order of the replacements it never falls below the minimum of these two values. So, after subtracting both connecting walks, the
net value at $v$ is always at least
\[
  \min\{u+b_1,u+b_2\}-b_1-b_2\ge u-\eta .
\]
We stop immediately before the first replacement after which the total gain is at least $q_0$. If $g$ is the current gain at $v$, then
\[
  q_0-\omega q\le G_0+g<q_0,
\]
since one item claims at most $\omega q$ customers. The cost at $v$ is at most $\lambda g-u+\eta$. With~\eqref{eq:reserve}, the total length is at most
\[
  U_*+31\eta+8D+\lambda(G_0+g-q_0)\le\gamma_0+51\eta+8D .
\]
All items in the final solution belong to different item classes, so they claim different customers, and the tour visits at least $G_0+g$ customers.
\end{proof}

\section{A Linear Program for Travel and Services}\label{sec:fractional}

We begin the proof of \Cref{lem:make}. In this section we compute a fractional solution that describes how a tour of length at most one can visit $q$ customers. The services in this solution are tours found by the LMP algorithm.

\paragraph{High and low customers.}
A customer that is visited to a non-negligible extent should be a position of its own. A customer that is visited only to a small extent can be claimed by several services, because conflicts between them are rare and we can discard them. We call the customers of the first type
\emph{high} and the others \emph{low}. The difficulty is that we have to fix the high customers, and the positions near them, before we know the fractional solution. We therefore use a vector $f\ge0$ on the edges as a prediction of the tour. Let
\begin{equation}\label{eq:edge-counts}
  \ell(f)=\sum_ed_ef_e,\qquad y_v(f)=\frac12\sum_{e\ni v}f_e,
\end{equation}
where $d_e$ is the length of $e$. For a walk $P$, let $f(P)$ be the vector that counts how often $P$ uses each edge. If $f=f(O)$ for a simple tour $O$, then $\ell(f)=\ell(O)$, and $y(f)$ is the indicator vector of the visited vertices; a tour on two vertices uses its edge twice. We search
for a suitable $f$ by the ellipsoid method. Each trial $f$ determines the high customers and one partition of the instance into regions. Either the linear program for this partition is feasible for our purposes, or we obtain a linear inequality that $f(O)$ satisfies and $f$ violates.
This is the round-or-cut method~\cite{ASS2017,CFLP2000}.

\paragraph{Parameters.}
The following table collects the powers of $\eta$ that we use in this section and the next two. The objects are introduced below.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
threshold for high customers & $\beta_0=\eta^{24}$\\
bound on the amount of a low customer & $\nu=\eta^{22}$\\
number of samples per group in \Cref{sec:sampling} & $k_0=\eta^{-18}$\\
threshold for keeping a region or a separate class & $\eta^2$\\
bound on the gain of an item, as a fraction of $q$ & $\omega=\eta^4$\\
length scale of the walks in the groups & $h=\eta^8$\\
bound on the diameter & $D\le\eta^{24}$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{A Partition into Regions}\label{sec:partition-spec}

\paragraph{Motivation.}
Consider a short piece of a comparison tour that lies in a ball of radius $R$. In the dynamic program of \Cref{sec:boxes}, it would be convenient to guess the ball and to visit \emph{all} high customers in it. This is affordable if they can be connected at cost
$O(R)$. It may not be affordable even if the ball is small: a star with many leaves at distance $R$ from its center has diameter $2R$, but connecting all leaves is arbitrarily expensive compared with $R$. In such a case we create a region that contains the
high customers of the ball and replace them by a single representative outside the region. Inside the region, we consider only balls of much smaller radius. In the example, a ball of radius less than $R$ around a leaf contains only this leaf.
Bartal, Gottlieb, and Krauthgamer~\cite{BGK2016} also split an instance at a ball with an expensive minimum spanning tree, and solve the two parts one after the other.
Here all regions are parts of one linear program.

We distinguish between a vertex and the \emph{token} that represents it in this process. Initially every customer has a token. Tokens are moved into regions and replaced by representatives, while the vertices remain available for travel everywhere.

\paragraph{The regions.}
Suppose that the high customers are given, together with a tour $Z$ through the root and all high customers with $\ell(Z)\le8/\beta_0$. This tour is only used to bound the cost of creating regions. The partition is a rooted tree of \emph{regions} with root region $0$. A region $i\ne0$ has a
\emph{scale} $s_i>0$, a set $T_i$ of vertices called \emph{seeds}, a \emph{representative} $o_i\in T_i$, and a metric $d_i$. Regions are created in rounds, one for each scale. When we create a region, we buy edges that connect its seeds and make them free from then on, and $d_i$ is the metric immediately before the round in which region $i$ is created. We write $d^{\mathrm f}$ for the final metric, in which all purchased edges are free. It is also the metric of region $0$, for which we set $T_0=\{r\}$ and $o_0=r$. The \emph{tokens} of a region are the original customers assigned to it and the representatives of its child regions. The \emph{tested tokens} are the high customers and the
representatives among them.

Splitting a walk at the boundaries of regions causes additional travel. We describe it by a vector $\psi\ge0$ of \emph{boundary charges} on the edges, summed over all scales, and write $\psi(P)=\psi\cdot f(P)$ for a walk $P$.

\begin{lemma}[Partition into regions]\label{lem:regions}
There are constants $\cd$, $\cs$, and $\ct$, which depend only on $\eta$, such that the following holds. Given the high customers, the tour $Z$, and a rational vector $f\ge0$ with $\ell(f)\le2$, we can compute in polynomial time a tree of regions and boundary charges $\psi$ with
\begin{equation}\label{eq:z-pred}
  \psi\cdot f\le\eta^3/8
\end{equation}
such that:
\begin{enumerate}[label=(\roman*)]
\item\label{it:links} The purchased edges can be replaced by original edges of total length at most $\eta^3$, and $2\cd\sum_{i\ne0}s_i\le\eta^3$. Every token of a region $i\ne0$ has distance at most $\cd s_i$ from a seed of $i$ in $d_i$.
\item\label{it:regions-short} For $i\ne0$, a vertex $v$, and a radius $R\le s_i/\cs$, there is a tour in $d_i$ from $v$ through all tested tokens of $i$ in the ball of radius $R$ around $v$ of length at most $4\ct\cs R$, and it can be computed in polynomial time. For region $0$ this holds for every radius $R$.
\item\label{it:ref-regions} Let $O$ be a tour with $\ell(O)\le1$ and $\psi(O)\le\eta^3$. Then there are walks with endpoints at seeds, each assigned to a region and measured in its metric, of total length at most $1+2\eta^3+2D$, and we can select visits of these walks as follows: for every customer of $O$, one visit in the region to which the customer is assigned, and for every region $i\ne0$ that receives a walk, one visit of its representative in the parent region.
\end{enumerate}
\end{lemma}

The proof is in \Cref{sec:regions}. The idea is to replace the tokens in a ball by one representative whenever it is expensive to connect them. The tour $Z$ pays for the edges that connect seeds, and the boundary of each region is chosen such that the predicted vector $f$ crosses it rarely. We
call the partition \emph{good for $O$} if $\psi(O)\le\eta^3$. Only~\ref{it:ref-regions} needs this property.

\subsection{Walk Groups and Columns}\label{sec:groups}

Fix a partition. We describe the building blocks of the linear program. They are motivated by the walks that a good partition provides by \Cref{lem:regions}\ref{it:ref-regions}, but they are defined for every partition.

\paragraph{Short walks.}
For a region $i\ne0$ let $h_i=\min\{\Delta_0s_i,h\}$ with the constant $\Delta_0=10^4\cd/\eta^2$, and let $h_0=h$. We cut every walk of length $w>h_i$ in region $i$ into at most $1+2w/h_i$ pieces of length at most $h_i/2$. A selected visit at the boundary of two pieces is assigned to one of them. We discard pieces
without selected visits, shorten the others to the part between their first and last selected visit, and connect both endpoints to nearest seeds. By \Cref{lem:regions}\ref{it:links}, each connection costs at most $\min\{\cd s_i,D\}\le\eta^2h_i/10^4$ if $i\ne0$, and the same bound holds for $i=0$ since $D\le\eta^{24}$. So the
new walks have length at most $h_i$, and the total length increases by at most $6\eta^2w/10^4$ for a walk of length $w$, which is less than $\eta^2$ in total. The number of pieces that we keep is at most the number of selected visits.

\paragraph{Travel and services in a final part.}
We apply \Cref{lem:radii} to each of the resulting walks separately, in the metric $d_i$, with a constant $\tau$ such that
\[
  \tau\Delta_0\le1/\cs\qquad\text{and}\qquad(4\ct\cs+5)\tau\le\eta^2/10 .
\]
As in \Cref{sec:boxes}, the edges between different parts keep their length. Consider a final part $U$ with $\fr(U)>0$ fragments, and let $a$ be the first endpoint of its first fragment. We guess the radius $\diam(U)$. For a walk of length $w$, \Cref{lem:radii} gives $\fr(U)\diam(U)\le\tau w\le\tau h_i$, so
$\diam(U)\le s_i/\cs$ if $i\ne0$. In the ball of this radius around $a$, intersected with the final part of the table that contains $U$, we do the following.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Travel.} Replace each fragment by the direct edge between its endpoints. At $a$, insert the closed walk of \Cref{lem:regions}\ref{it:regions-short} through the tested tokens in the ball, and \emph{report} any subset of these tokens, that is, count them as visited. Other visits do not count.
\item \emph{Service.} Connect the fragments cyclically to one tour from $a$. It visits all low customers of $U$. In general, a \emph{service column} is a tour from $a$ together with a subset of the low customers on it, called \emph{marked}, in the ball and assigned to region $i$.
\end{enumerate}
Compared with the walk, the two steps increase the length in $U$ by at most
\[
  \underbrace{\fr(U)\diam(U)}_{\text{direct edges}}+\underbrace{4\ct\cs\diam(U)}_{\text{tested tokens}}+\underbrace{\fr(U)\diam(U)}_{\text{closing the service}}\le(4\ct\cs+2)\fr(U)\diam(U),
\]
which is at most $\eta^2w/10$ for the whole walk. Hence, for a good partition, the total length of travel and services is at most $1+4\eta^2$, and the travel of each walk has length at most $2h$. Every customer is marked by the service of at most one final part, since the final parts are disjoint.

\paragraph{Walk groups.}
For every region and every ordered pair of its seeds, we introduce $n+1$ \emph{groups}, where $n$ is the number of customers. This is enough, since we may assume that each of the walks that we obtain from a comparison tour visits a different selected token, and the number of tokens never increases. A \emph{realization} of a group is either
empty, or it consists of one choice of splits and final parts in the table of the dynamic program, which determines the travel, a set of reported tokens, and one service column for each final part. We require that the travel of a realization has length at most $3h$. To enforce this, we add an index to the states that counts the travel in
units of $h/(10N)$, rounded up for each edge and each inserted closed walk, where $N$ is a polynomial upper bound on the number of these terms. The travel of these walks has length at most $2h$ and satisfies this restriction, and all costs are computed with the actual lengths.

\paragraph{Backup columns.}
For each region $i\ne0$ we also allow \emph{backup columns}. A backup column is a tour in the final metric $d^{\mathrm f}$ from $o_i$ together with a subset of marked customers among all original customers in the subtree of $i$. It serves the whole subtree at once and will be used if
region $i$ is reached with very small probability only.

\paragraph{Two versions of the program.}
In the \emph{ideal} program, a service column or backup column is charged its length. In the \emph{available} program, it is charged its length divided by $\alpha$. The travel is charged its full length in both programs. We compare with a solution of the ideal program, and we compute a solution of the
available program with columns found by the LMP algorithm.

\subsection{The Linear Program}\label{sec:master}

All variables are nonnegative. For each region $i$ there is an \emph{activation} $a_i$, the extent to which the region is used, with $a_0=1$. The extent to which a realization or a column is used is called its \emph{mass}. All masses are absolute, that is, they are not divided by the activation of the region. If a region is active, then all its groups are used, so each group of region $i$ has total
mass $a_i$ on its realizations, including the empty one. The variable $t_v$ is the total mass that serves customer $v$, and $c_i$ is the length charged to region $i$. The constraints are the following.
\begin{enumerate}[label=(\alph*)]
\item For each child $j$ of $i$, the total mass of realizations in the groups of $i$ that report $o_j$ is $a_j$, and $a_j\le a_i$. For each customer $v$ assigned to $i$, the total mass that serves $v$ is $t_v$, and $t_v\le a_i$. A high customer is served when it is reported, and a low customer is served when it is marked in a service column.
\item For each region $i$, the length of the travel and the charges of the service columns, weighted by their masses, sum to at most $c_i$.
\item For each region $i\ne0$, the backup columns have total mass $a_i$, mark every original customer $v$ in the subtree of $i$ with total mass $t_v$, and have total charge at most $\sum_jc_j$, where $j$ ranges over the subtree of $i$. They do not contribute to the quota or to the total cost, since
they are a substitute for the solution in the subtree.
\item Finally,
\begin{equation}\label{eq:massLP}
  \sum_ic_i\le1+5\eta^2,\qquad\sum_vt_v=q,\qquad t_v\le\nu\quad\text{for each low customer }v .
\end{equation}
\end{enumerate}

\paragraph{A compact description.}
The masses of realizations are represented by a flow through the table of the dynamic program. The initial state of a group has mass $a_i$, and at each state the masses of the transitions sum to the mass of the state. A split passes its whole mass to \emph{both} smaller states. A transition at a final part passes its mass to the service columns of this part, and for each token in the ball, the mass that reports the
token and the mass that does not report it sum to the mass of the transition. The number of variables other than the masses of service and backup columns is polynomial.

A solution can be decomposed into realizations. Starting at the initial state of a group, we choose a transition of positive mass at every state, a service column of positive mass at every final part, and one alternative of positive mass for every token. No state occurs twice, since the parts shrink along the recursion and the two parts of a split are disjoint. We subtract the smallest chosen mass from all chosen variables. All equations remain valid, and at least one variable becomes zero, so the number of realizations is polynomial.

\paragraph{A solution given by the comparison tour.}
Let $y^*$ be the indicator vector of the $q$ customers of $O$. If the partition is good for $O$, then the ideal program has a solution with $t=y^*$, after the bounds $t_v\le\nu$ have been replaced by $t_v\le y_v^*$ for low customers. To see this, set $a_i=1$ for all regions whose subtree contains a customer of $O$, and $a_i=0$ otherwise. In the active
regions, use the realizations constructed in \Cref{sec:groups}, and use the empty realization for all other groups. Every representative of an active child region is reported once. By \Cref{sec:groups} the total length is at most $1+4\eta^2$. For the backup columns, consider an active region $i\ne0$. In $d^{\mathrm f}$ the seeds of each region have distance zero, and distances are at most those
in the metrics $d_j$. We insert the walks of each child region at the visit of its representative, recursively. This gives a tour from $o_i$ that visits all customers of $O$ in the subtree of $i$ and has length at most the total length in the subtree.

\subsection{Solving the Program for One Partition}\label{sec:pricing}

The LMP algorithm takes the role of an approximate separation algorithm, as an approximation algorithm for Steiner trees does in~\cite{JMS2003}. We use the following consequence of the ellipsoid method~\cite{GLS1993}. Suppose that for every query point, a subroutine either returns the desired output or an inequality that is violated at the point. After a number of queries that is polynomial in the dimension, the encoding lengths, and $\log(R_0/r_0)$, either the
subroutine has returned an output, or no ball of radius $r_0$ inside the initial ball of radius $R_0$ satisfies all inequalities found so far.

\paragraph{Multipliers.}
Write the program with nonnegative variables, equations, and inequalities of the form $\le$, and let $b$ be its right-hand side. Let $P_0$ be twice the number of variables other than masses of columns plus twice the number of column pools, where a \emph{pool} is the set of service columns for one transition at a final part, or the set of backup columns of one
region. The variables of the ideal solution above sum to at most $P_0$. We search for a vector $z$ of multipliers that is nonnegative on the inequalities and satisfies
\begin{equation}\label{eq:dual-test}
  z^\top b\le-1\qquad\text{and}\qquad z^\top a\ge-\frac1{2P_0}\quad\text{for each column }a .
\end{equation}
Suppose that $z$ satisfies these conditions for all columns of the \emph{ideal} program and that the partition is good for $O$. Let $b^*$ be the right-hand side with $\nu$ replaced by $y_v^*$ for low customers. We multiply the second inequality by the values of the ideal solution and sum. Since the multipliers of
inequalities are nonnegative, this gives
\begin{equation}\label{eq:rhs-gap}
  z^\top b^*\ge-\frac12,\qquad\text{and hence}\qquad z^\top(b^*-b)\ge\frac12 .
\end{equation}

\paragraph{One call of the LMP algorithm per pool.}
At a query point $z$, we first check the signs, the condition on $b$, the columns of the variables other than masses of columns, and all columns found before. For each pool, call the customers that its columns may mark \emph{eligible}. The best subset of marked customers gives an ideal column for a tour $C$ the value $z_0+\mu\ell(C)-p(C)$, where $z_0$ is the multiplier of the equation for the total mass of
the pool, $\mu\ge0$ is the multiplier of the cost inequality, and $p_v\ge0$ is the positive part of the reward for marking an eligible customer $v$. If $\mu>0$, we call the LMP algorithm with penalties $p_v/\mu$. By~\eqref{eq:LMP-prize}, its output $H$ satisfies
\begin{equation}\label{eq:pricing}
  z_0+\frac\mu\alpha\ell(H)-p(H)\le z_0+\mu\ell(C)-p(C)\qquad\text{for every tour }C .
\end{equation}
The left-hand side is the value of the \emph{available} column given by $H$. If $\mu=0$, we visit all eligible customers. Vertices at distance zero are merged for the call, a reward at the root only adds a constant to both sides, and we shortcut $H$ to its marked customers. If the available column violates~\eqref{eq:dual-test}, we store it and use the violated inequality. Otherwise~\eqref{eq:pricing} shows
that all ideal columns of this pool satisfy~\eqref{eq:dual-test}. So a query point that passes all tests satisfies~\eqref{eq:rhs-gap} if the partition is good for $O$.

\paragraph{If no query point passes.}
Then the available program is feasible, even if it is restricted to the columns that we have stored, and we compute a solution. Indeed, suppose it is infeasible. By Farkas' lemma there is a vector $z$, nonnegative on the inequalities, with $z^\top b\le-2$ and $z^\top a\ge0$ for all stored columns and all columns of the other variables, and we can choose it with polynomial encoding length. Let $M_0\ge1$ be an
upper bound on the $1$-norms of $b$ and of all columns. We increase the multipliers of the inequalities by $1/(8P_0M_0)$. Then every point in the ball of radius $1/(16P_0M_0)$ around the new vector satisfies all inequalities found so far, for a sufficiently large initial ball with radius of polynomial encoding length. This contradicts the guarantee of the ellipsoid method.

\subsection{Searching for the Partition}\label{sec:find-high}

We now search for the vector $f$. Let $O$ be a simple tour of length at most one that visits exactly $q$ customers, and let $f^*=f(O)$. Then $f_e^*\le2$ for all edges, and $y^*=y(f^*)$ is the indicator vector of its customers. At a query point $f$, we first test $0\le f_e\le3$ for all edges and $\ell(f)\le2$.

\paragraph{The high customers.}
We call a customer $v$ high if $y_v(f)\ge\beta_0$. We run the growth of \Cref{sec:growth} with base $\{r\}$, infinite budgets for high customers, and zero budgets for all other vertices. Let $p_v$ be the amount paid by $v$. If $\sum_vp_v>2/\beta_0$, we use the inequality
\[
  p\cdot y(f)\le2 .
\]
It is violated at the query point, since only high customers pay and hence $p\cdot y(f)\ge\beta_0\sum_vp_v$. It is satisfied by $f^*$, since $p\cdot y^*\le\ell(O)/2$ by~\eqref{eq:crossing}. If $\sum_vp_v\le2/\beta_0$, then doubling the forest of \Cref{lem:repair} with $Y=\{r\}$ gives a tour $Z$ through all high customers of length at most $8/\beta_0$.

\paragraph{The linear program.}
We compute the partition of \Cref{lem:regions} and run the procedure of \Cref{sec:pricing}. If it returns a solution of the available program, we stop. Otherwise it returns multipliers. Let $\theta_v\ge0$ be the multipliers of the bounds $t_v\le\nu$ for low customers and $\theta_v=0$ for all other vertices. Let $p=\theta/\sum_v\theta_v$ if $\theta\ne0$ and $p=0$ otherwise. We use the inequality
\begin{equation}\label{eq:joint-update}
  p\cdot y(f)+\frac\nu{\eta^3}\,\psi\cdot f\ge\nu .
\end{equation}
It is violated at the query point: low customers have $y_v(f)<\beta_0$, so with~\eqref{eq:z-pred} the left-hand side is at most $\beta_0+\nu/8<\nu$. It is satisfied by $f^*$, because both terms are nonnegative and at least one of them is large enough:
\begin{itemize}
\item If $\psi(O)>\eta^3$, then the second term exceeds $\nu$.
\item If $\psi(O)\le\eta^3$, then the partition is good for $O$, and~\eqref{eq:rhs-gap} gives $\sum_v\theta_v(y_v^*-\nu)\ge\frac12$. So $\theta\ne0$, and the first term exceeds $\nu$.
\end{itemize}
We do not need to know which case applies.

\paragraph{Termination.}
Let $m$ be the number of edges. All inequalities are satisfied by every vector in the box $f^*+[0,1/(4m)]^m$. For~\eqref{eq:joint-update} this holds because all coefficients are nonnegative. For $\ell(f)\le2$ and $p\cdot y(f)\le2$, note that all edge lengths and all payments are at most $D\le1$, so the left-hand side increases by at most
$1/4$ in the box. The box is contained in $[0,3]^m$ and contains a ball of radius $1/(8m)$. Hence the search returns a solution of the available program after polynomially many steps. The partition depends on $f$ only through finitely many choices, and all multipliers and inequalities have polynomial encoding length.

In the following sections, we use the solution, its partition, and the parts~\ref{it:links} and~\ref{it:regions-short} of \Cref{lem:regions}. The tour $O$ is no longer needed.

\section{Sampling Disjoint Item Classes}\label{sec:sampling}

The linear program serves every customer to an extent of at most one. This does not yet allow us to combine services from different realizations: if one realization has a service at $x$ that visits a customer and another realization has a service at $y$ that visits the same customer, then using both services counts the customer twice. In this section we sample from the solution and assign every customer to at most one item class. We also split services, so that every item claims at most $\omega q$ customers. The loss of $10\eta q$ customers in~\eqref{eq:residual} is used as follows: sampling loses at most $\eta q$, conflicts lose at most
$8\eta q$, and $\eta q$ is needed in \Cref{sec:collapse}.

The masses of the linear program are absolute. The \emph{conditional} mass at region $i$ is the absolute mass divided by $a_i$. The activations $a_i$ keep their values throughout.

\subsection{Stopping at Small Activations}\label{sec:stopping}

We keep the regions with $a_i\ge\eta^2$. Since activations do not increase from a region to its children, the kept regions form a tree that contains region $0$. If $j$ is a child of a kept region and $0<a_j<\eta^2$, then we replace the whole subtree of $j$ by its backup columns, attached at $o_j$. We call such a region $j$ a
\emph{stopped child}. The subtrees of different stopped children are disjoint, so every charge $c_j$ pays for at most one backup.

We divide the masses of every group at a kept region $i$ by $a_i$ and obtain a probability distribution on realizations. The tested tokens of $i$ are reported with conditional amounts
\[
  x_v=t_v/a_i\ \text{ for a high customer }v,\qquad x_{o_j}=a_j/a_i\ \text{ for a child }j .
\]
A tested token is \emph{large} if its amount is at least $\eta^2$, and \emph{small} otherwise. Kept children are large, since $a_i\le1$. Stopped children can be large as well; for example, $a_i=2\eta^2$ and $a_j=\eta^2/2$ give $x_{o_j}=1/4$. The conditional mass of a low customer is at most $\nu/\eta^2$.

\paragraph{Services at tested tokens.}
A high customer has a service of cost zero at its own vertex. A stopped child $j$ has the distribution of its backup columns, divided by $a_j$. We treat these services differently for large and small tokens.
\begin{itemize}
\item For a large token, we keep the distribution of services as a \emph{separate class}, independent of the walks. The walks only report the token.
\item For a small token, which appears in few samples, we attach a service to every realization that reports it. The conditional distribution of the attached service is that of the token. For several tokens in one realization, we choose all attached services with one uniform random variable, that is, we use the
common refinement of the intervals given by the cumulative distributions. The number of realizations increases by at most the sum of the support sizes, and only the marginal distributions matter.
\end{itemize}

\paragraph{The total cost.}
Let $L_i$ be the sum over the groups of region $i$ of the conditional expected length of the travel. Let $C$ be the total length of the services of low customers and of the backup columns of stopped children, weighted by their absolute masses. The cost constraints of the linear program charge travel at its length and services at their length divided by $\alpha\le\gamma_0$. Together with~\eqref{eq:massLP} we obtain
\begin{equation}\label{eq:before-sampling}
  \gamma_0\sum_ia_iL_i+C\le\gamma_0(1+5\eta^2),
\end{equation}
where the sum is over kept regions. The total mass that serves customers is still $\sum_vt_v=q$.

\paragraph{Customers of small mass.}
We will use that every customer that is served by an attached service, a service column, or a backup column has absolute mass $t_v\le\eta^2$. For a low customer, $t_v\le\nu$. For a small high customer assigned to $i$, $t_v=a_ix_v<\eta^2$. For a customer in the subtree of a stopped child $j$, $t_v\le a_j<\eta^2$. The only remaining services are those of large high
customers, and each of them claims a single customer.

\subsection{Splitting Services with Many Customers}\label{sec:split-gain}

A \emph{bundle} is either the collection of all services of low customers and all attached services in one realization of a group, or a single service in a separate class. The customers marked in a bundle are different. We ensure that every bundle marks at most $\omega q$ customers. All lengths are measured in $d^{\mathrm f}$ from now on, where
the lengths computed before are upper bounds.

Let $b=\floor{\omega q}$, which is at least one since $q\ge1/\omega$. A bundle with at most $b$ marked customers is not changed. For a bundle with $g>b$ marked customers and absolute mass $w$, we proceed as follows.
\begin{enumerate}[label=(\arabic*)]
\item Remove the services of the bundle. The realization keeps its travel and its reports of large tokens, and a separate class keeps an empty service with this mass.
\item If the bundle belongs to a realization, copy its travel, of length at most $3h$, to connect its services to one walk. Divide the marked customers, in the order of this walk, into lists of $b$ consecutive ones, where the last list can be shorter.
\item For each list, take the part of the walk from its first to its last marked customer and connect both endpoints to the root $r$. The result is called an \emph{independent tour}. It has absolute mass $w$.
\end{enumerate}
Every marked customer keeps its mass. By the previous paragraph, customers on independent tours satisfy $t_v\le\eta^2$, since services of large high customers are never split.

We bound the additional cost. The total mass of marked customers is $q$ and each split bundle marks more than $\omega q$ customers, so the masses $w$ of the split bundles sum to at most $1/\omega$. A bundle with $g$ marked customers gives at most $2g/b\le4g/(\omega q)$ lists. The parts of the walks for different lists are disjoint. Hence the expected additional length is
at most
\begin{equation}\label{eq:split-cost}
  \frac{3h+8D}\omega\le\eta^2 .
\end{equation}

\subsection{Sampling and Conflicts}\label{sec:conflicts}

We perform the following random choices, all independently.
\begin{itemize}
\item For every group of a kept region $i$, take $k_0$ independent samples of its distribution on realizations, and give each sample absolute mass $a_i/k_0$. The separate classes are not sampled.
\item Select each independent tour of mass $w$ with probability $w$, and give it mass one if it is selected.
\end{itemize}
Let $\widehat C$ be $\gamma_0$ times the absolute length of the travel plus the absolute length of all services after sampling, and let $\widehat G$ be the absolute mass of all marked customers. Both include the separate classes. Every independent choice contributes an amount between $0$ and $\omega q$ to $\widehat G$. So its variance is at most $\omega q$ times its expectation, and with~\eqref{eq:before-sampling}
and~\eqref{eq:split-cost} we obtain
\begin{equation}\label{eq:moments}
  \E\widehat C\le\gamma_0(1+5\eta^2)+\eta^2,\qquad\E\widehat G=q,\qquad\Var\bigl(\widehat G/q\bigr)\le\omega .
\end{equation}

\paragraph{Resolving conflicts.}
An \emph{occurrence} of a customer is a mark of this customer on a sampled service, on a service in a separate class, or on a selected independent tour. Its weight is its absolute mass. We delete marks by the following rules, while all walks and reports remain. To bound the deleted mass, we define for each rule a charge for every occurrence, which is at least the weight of the
occurrence if the occurrence is deleted by the rule. The charges are computed before any deletion.
\begin{enumerate}[label=(R\arabic*)]
\item Suppose that a low customer assigned to region $i$ has $m\ge2$ occurrences in samples at $i$. Delete all of them. For each of these occurrences, charge $m-1$ times its weight.
\item Suppose that a small tested token of region $i$ is reported by $m>k_0$ samples in which its attached service has marks. Delete all these marks. For arbitrary $m\ge1$, charge $(m-1)/k_0$ times the weight for each occurrence. If $m\le k_0$, nothing is deleted, and the services attached to these reports will be alternatives in one item class.
\item Suppose that a customer occurs on selected independent tours. If there are at least two of them, delete the customer from all of them. In any case, delete all its other occurrences. For an occurrence on an independent tour, charge its weight times the number of \emph{other} selected independent tours on which the customer is marked. For any other occurrence, charge its weight times the
number of all selected independent tours on which the customer is marked.
\end{enumerate}

We bound the expected charge, conditioned on an occurrence. In (R1), the conditional mass of the customer is at most $\nu/\eta^2$, so the expected number of other occurrences is at most $k_0\nu/\eta^2=\eta^2$. This uses that a sample contains at most one occurrence of a low customer, since each final part has one service column and the final parts are disjoint. In (R2), the expected number of other
reports is at most $k_0x_v<k_0\eta^2$, so the expected charge is at most $\eta^2$ times the weight. In (R3), the expected number of other selected tours on which the customer is marked is at most $t_v\le\eta^2$; a customer that is marked on no independent tour is not charged. Rules (R1) and (R2) concern different occurrences. So the expected charge is at most $2\eta^2$ times the weight. Let $Q_{\mathrm c}$ be the total charge divided by
$q$. Then
\begin{equation}\label{eq:conflict-mean}
  \E Q_{\mathrm c}\le2\eta^2 ,
\end{equation}
and every term of $Q_{\mathrm c}$ depends on at most two of the independent choices.

\subsection{Repair Edges for Large Tokens}\label{sec:forest}

After sampling, a large token $v$ should still be reported to the extent $x_v$, up to a small error. This holds for most tokens. For the others, we buy a few edges that connect them to tokens that are reported often enough. We now bound the cost of these edges.

Fix a kept region $i$ and contract its seeds to one vertex, the root, in $d^{\mathrm f}$.

\paragraph{A tour through the large tokens.}
Run the growth of \Cref{sec:growth} on the root and the large tokens of $i$ with infinite budgets. Every block other than the base block contains a token $v$ with $x_v\ge\eta^2$. So the walks of the groups of $i$ cross its boundary at least $2\eta^2$ times in expectation. Their total expected length is at most $L_i$, so the total active time of these blocks is at most $L_i/(2\eta^2)$. By \Cref{lem:repair}, doubling
the resulting tree gives a tour through all large tokens of length at most $2L_i/\eta^2$.

\paragraph{Predecessors.}
Divide $[0,1]$ into $\eta^{-3}$ intervals of length $\eta^3$, and assign each large token $v$ to the interval that contains $x_v$. For each interval, order its tokens by their first visit on the tour, starting from the root, and give every token an edge to its predecessor, where the predecessor of the first token is the root. Let $b_v$ be the length of this edge. The tokens of one interval form a shortcut of the tour, so
$\sum_vb_v\le\eta^{-3}\cdot2L_i/\eta^2=2L_i/\eta^5$.

\paragraph{Choosing the repair edges.}
Let $\widehat z_v$ be the number of reports of $v$ in all samples of all groups of $i$, divided by $k_0$. Its expectation is $x_v$, and its variance is at most $x_v/k_0\le1/k_0$. We buy the edge from $v$ to its predecessor if $\widehat z_v<x_v-\eta^3$.

Starting from a large token $v$, we follow the purchased edges to the predecessors until we reach the root or a token $w$ with $\widehat z_w\ge x_w-\eta^3$. Since $w$ is in the same interval as $v$,
\[
  \widehat z_w\ge x_w-\eta^3\ge x_v-2\eta^3\ge(1-2\eta)x_v .
\]
When the purchased edges are free, $v$ and $w$ have distance zero, so every walk that visits $w$ can be extended to visit $v$ without additional length. The errors do not accumulate along the path, because all its tokens lie in the same interval.

An edge is bought only if $|\widehat z_v-x_v|>\eta^3$, so the total length of the purchased edges in region $i$ is at most
\begin{equation}\label{eq:exception}
  Z_i=\sum_vb_v\frac{(\widehat z_v-x_v)^2}{\eta^6},\qquad\text{and}\qquad\E Z_i\le\frac{2L_i}{k_0\eta^{11}}=2\eta^7L_i .
\end{equation}

\subsection{Fixing the Samples}\label{sec:fixing}

We need an upper bound on the cost, but a two-sided bound on the gain. We therefore consider
\begin{equation}\label{eq:conditional}
  \Phi=\widehat C+4\biggl(\frac{(\widehat G/q-1)^2}{\eta^2}+\frac{Q_{\mathrm c}}{8\eta}+\frac{\sum_ia_iZ_i}{\eta^4}\biggr).
\end{equation}
By~\eqref{eq:before-sampling}, $\sum_ia_iL_i\le2$. With~\eqref{eq:moments}, \eqref{eq:conflict-mean}, and~\eqref{eq:exception},
\[
  \E\Phi\le\gamma_0(1+5\eta^2)+\eta^2+4\Bigl(\frac\omega{\eta^2}+\frac\eta4+4\eta^3\Bigr)\le\gamma_0+2\eta<4 .
\]
After expanding the squares, every term of $\Phi$ depends on at most two of the independent choices, so all conditional expectations can be computed exactly. We fix the choices one after the other without increasing the conditional expectation. The result satisfies $\Phi\le\gamma_0+2\eta<4$. In particular, each of the three terms in the parentheses is less than one.

Hence $\widehat G\ge(1-\eta)q$, and the deleted marks have mass at most $qQ_{\mathrm c}\le8\eta q$. The mass $G_{\mathrm s}$ of the remaining marks satisfies
\begin{equation}\label{eq:gainafter}
  G_{\mathrm s}\ge(1-9\eta)q=q_0+\eta q .
\end{equation}
Let $\bar L_i$ be the sum over the groups of $i$ of the average travel length of their $k_0$ samples, and let $C_{\mathrm s}$ be the absolute cost of all services after sampling. Then
\begin{equation}\label{eq:costafter}
  \gamma_0\sum_ia_i\bar L_i+C_{\mathrm s}=\widehat C\le\gamma_0+2\eta\qquad\text{and}\qquad\sum_ia_iZ_i\le\eta^4 .
\end{equation}

\subsection{The Resulting Item Classes}\label{sec:claims}

After fixing the samples, each group is a uniform distribution on $k_0$ walks. We define \emph{service positions} with item classes, together with conditional amounts $\widetilde x_v$, as follows.
\begin{itemize}
\item \emph{Large token $v$.} It keeps its separate class and its amount $\widetilde x_v=x_v$. If $v$ represents a kept child $j$, then there is no item class yet, and we call $v$ a \emph{child position}. The activation $a_j$ is not changed.
\item \emph{Small token $v$.} All services that are attached to reports of $v$ and still have marks form one item class at $v$, each with amount $1/k_0$. By (R2) there are at most $k_0$ of them.
\item \emph{Services of low customers.} Each service column in a sample that still has marks gets a position of its own at its start vertex, with an item class consisting of this service, of amount $1/k_0$.
\item \emph{Independent tours.} Each selected independent tour has an item class of its own at $r$, of amount one.
\end{itemize}
Every service with its remaining marks is an item, and every item class contains the empty item. All amounts are at most one. By (R1), a low customer is claimed by at most one local service. By construction, all services at a tested token are in one item class. By (R3), a customer that is claimed on an independent tour is claimed nowhere else. So different item classes claim disjoint sets of customers. By
\Cref{sec:split-gain}, every item claims at most $\omega q$ customers.

\paragraph{Free edges.}
Since $a_i\ge\eta^2$ for all kept regions, \eqref{eq:costafter} gives $\sum_iZ_i\le\eta^{-2}\sum_ia_iZ_i\le\eta^2$. We make the edges of a spanning forest of the union of all repair edges free in $d^{\mathrm f}$. By \Cref{lem:restore}, restoring them at the end costs at most $2\eta^2$. From now on, we extend every walk in the groups such that it visits all vertices that have distance zero in $d^{\mathrm f}$ from one of its vertices. This does not change its length. For each region $i$, every position $v$ that does not have distance zero from the seeds satisfies
\begin{equation}\label{eq:after-meet}
  z_v\ge(1-2\eta)\widetilde x_v,
\end{equation}
where $z_v$ is the sum over the groups of $i$ of the probability that the extended walk visits $v$. For large tokens we proved this in \Cref{sec:forest}. For a small token, the reports in its item class belong to different samples, and each sample contributes $1/k_0$ to $z_v$ and to $\widetilde x_v$. The same argument applies to a service of low customers. Independent tours start at $r$.

\section{Combining Regions to Plans}\label{sec:collapse}

At a fixed price, two services can be compared by their net values, and so can two solutions for a whole subtree of regions. So a region can pass a single number to its parent, together with a plan that attains this net value. In this section we first divide the tree of regions into a constant number of separate regions and components of
small total travel (\Cref{sec:flat}). For a fixed price, we then combine the services in each component to a single plan at its representative (\Cref{sec:plans}). Finally, we show that the plans for two prices suffice to satisfy~\eqref{eq:target} for \emph{every} price (\Cref{sec:trials}).

\subsection{Separators}\label{sec:flat}

The $k_0$ samples of all groups of region $i$ together have length
\[
  b_i=k_0\bar L_i .
\]
Since the seeds of $i$ have distance zero from each other, these walks can be joined to one closed walk. It visits every position of $i$ of positive amount, by~\eqref{eq:after-meet} and since the extended walks visit all vertices at distance zero from the seeds. So we never need to spend more than $b_i$ to connect positions of region $i$. By~\eqref{eq:costafter} and $a_i\ge\eta^2$, we have $\sum_ib_i\le2k_0/\eta^2$.

We process the kept regions from the leaves to the root. For each region we add $b_i$ to the sums passed by its children. If the result exceeds $\eta$, then we declare $i$ to be a \emph{separator} and pass zero to its parent, and otherwise we pass the sum. Region $0$ is always a separator. Let $A$ be the set of separators. Each separator other than region $0$ uses up a sum of more than
$\eta$, and these sums are disjoint. So
\begin{equation}\label{eq:separator}
  |A|\le1+\frac{2k_0}{\eta^3}\qquad\text{and}\qquad\sum_{i\in\mathcal C}b_i\le\eta\quad\text{for every component }\mathcal C\text{ of the tree after removing }A .
\end{equation}

We connect the representative of every separator to $r$ by an edge and make these edges free. This costs at most $2D|A|\le\eta^2$, including the restoration by \Cref{lem:restore}. The \emph{base} $T$ consists of all vertices that now have distance zero from $r$. It contains the seeds of all separators. A separator is now always reached, so its representative is no longer a position of its parent.

\paragraph{Top positions and walk groups.}
The walk groups in \Cref{lem:make} are the groups of the separators: a group of a separator $i$ is one of its $k_0$ samples, each with probability $a_i/k_0$, and the trivial walk with probability $1-a_i$. All walks have both endpoints in $T$ and length at most $3h$, and the sum of their expected lengths is $L_*=\sum_{i\in A}a_i\bar L_i$. The positions in \Cref{lem:make} are the following
\emph{top positions}.
\begin{itemize}
\item Every service position $v$ of a separator $i$ is a top position with weight $x_v^*=a_i\widetilde x_v$. This includes the independent tours at $r$.
\item Every component $\mathcal C$ has a highest region $j$, whose parent $i$ is a separator. Its representative $o_j$ is a top position with weight $x_{o_j}^*=a_i\cdot(a_j/a_i)=a_j$.
\end{itemize}
We omit positions of weight zero. Multiplying~\eqref{eq:after-meet} by $a_i$ gives~\eqref{eq:meetstar}.

\subsection{Combining the Services at a Fixed Price}\label{sec:plans}

Fix a price $t\ge0$. Each service position offers the item of maximum net value $t\cdot\text{gain}-\text{cost}$ in its item class, which may be empty. In each component we process the regions from the leaves upward and construct for each region $j$ a plan with net value $U_j\ge0$ at its representative $o_j$.

\paragraph{The step at region $i$.}
Let $u_v\ge0$ be the net value offered at position $v$ of region $i$: for a service position it is the net value of the item, and for a child position that represents region $j$ it is $U_j$. We claim that we can compute a closed walk from the seeds of $i$ to a set $S$ of positions of length $c$ with
\begin{equation}\label{eq:local-offer}
  u(S)-c\ge\sum_v\widetilde x_vu_v-(\gamma_0+10\eta)\bar L_i\qquad\text{and}\qquad c\le b_i .
\end{equation}
We apply \Cref{lem:discount} with $x=\widetilde x$, $L=\bar L_i$, and all vertices at distance zero from the seeds of $i$ as base, which is possible by~\eqref{eq:after-meet}, and fix the samples without increasing the conditional expectation. Since $\kappa\le\gamma_0$, we obtain a set $S$ and a connection of length $c$ with
\[
  c+\sum_{v\notin S}u_v\le(\gamma_0+10\eta)\bar L_i+\sum_v(1-\widetilde x_v)u_v .
\]
Subtracting $\sum_vu_v$ gives the first inequality in~\eqref{eq:local-offer}. If $c>b_i$, we use the closed walk through all samples instead, which has length $b_i$ and visits all positions, so $u(S)-c$ only increases.

The plan for region $i$ consists of this connection, the items chosen at the service positions in $S$, and the plans of the child regions in $S$. Its net value is $u(S)-c$. If this is negative, we use the empty plan. Let $U_i$ be the resulting net value. The connecting walk of the plan is composed of the connections of all regions of the component that are used, so
by~\eqref{eq:separator} it has length at most $\eta$. Every item claims at most $\omega q$ customers, and no item class is used twice.

\paragraph{Summing over a component.}
We show that the factor $\gamma_0$ is lost only once, although plans are nested. Let $G^{(i)}$ and $C^{(i)}$ be the absolute gain and the absolute cost of the services at the service positions of $i$ after sampling, so that $\sum_iG^{(i)}=G_{\mathrm s}$ and $\sum_iC^{(i)}=C_{\mathrm s}$. At a service position, the best item has at least the average net value of the services in the
item class. At a child position $o_j$ we have $a_i\widetilde x_{o_j}=a_j$. So multiplying~\eqref{eq:local-offer} by $a_i$ gives
\begin{equation}\label{eq:node-telescope}
  a_iU_i\ge tG^{(i)}-C^{(i)}-(\gamma_0+10\eta)a_i\bar L_i+\sum_{j\text{ child of }i\text{ in the component}}a_jU_j .
\end{equation}
When we sum this over all regions of a component, the terms $a_jU_j$ cancel, except for the highest region.

For every top position $v$, we now have one plan at price $t$: the best item at a service position of a separator, or the plan of the highest region of a component. Let $g_v(t)$ and $c_v(t)$ be its gain and cost, and let
\[
  G(t)=\sum_vx_v^*g_v(t),\qquad C(t)=\sum_vx_v^*c_v(t).
\]
Adding~\eqref{eq:node-telescope} over all components and the service positions of the separators, we obtain
\begin{equation}\label{eq:offer}
  tG(t)-C(t)\ge tG_{\mathrm s}-C_1,\qquad\text{where }C_1=C_{\mathrm s}+(\gamma_0+10\eta)\sum_{i\notin A}a_i\bar L_i .
\end{equation}
By~\eqref{eq:costafter}, the total cost of travel and services is bounded by
\begin{equation}\label{eq:travel-total}
  (\gamma_0+10\eta)L_*+C_1=(\gamma_0+10\eta)\sum_ia_i\bar L_i+C_{\mathrm s}\le\gamma_0+2\eta+10\eta\Bigl(1+\frac{2\eta}{\gamma_0}\Bigr)\le\gamma_0+13\eta .
\end{equation}

\subsection{Two Prices Suffice}\label{sec:trials}

We compute two prices $t_-<t_+$ with $G(t_-)<q_0\le G(t_+)$ and $t_+-t_-\le\eta/q$. We start with $t_-=0$, where we use the empty plans, and $t_+=4/(\eta q)$. By~\eqref{eq:offer}, \eqref{eq:travel-total}, and~\eqref{eq:gainafter},
\[
  G(t_+)\ge G_{\mathrm s}-\frac{C_1}{t_+}\ge q_0+\eta q-\frac{3\eta q}4>q_0 .
\]
As long as $t_+-t_->\eta/q$, we compute the plans at the midpoint $t$ and replace $t_-$ by $t$ if $G(t)<q_0$, and $t_+$ by $t$ otherwise. This takes at most $\ceil{\log_2(4/\eta^2)}$ steps. The function $G$ need not be monotone. At each top position we offer the plans computed for the final prices $t_-$ and $t_+$, and the empty plan.

\begin{proof}[Proof of \Cref{lem:make}]
We have to prove~\eqref{eq:target} for every price $\lambda\ge0$. The net value $u_v(\lambda)$ is at least the net value of each offered plan at price $\lambda$. For $t\in\{t_-,t_+\}$, \eqref{eq:offer} and $G_{\mathrm s}\ge q_0$ give
\begin{equation}\label{eq:two-prices}
  \sum_vx_v^*u_v(\lambda)\ge\lambda G(t)-C(t)=tG(t)-C(t)+(\lambda-t)G(t)\ge\lambda q_0-C_1+(\lambda-t)(G(t)-q_0).
\end{equation}
If $\lambda\ge t_+$, we use $t=t_+$, and the last product is nonnegative. If $\lambda\le t_-$, we use $t=t_-$, and it is nonnegative as well. If $t_-<\lambda<t_+$, we use $t=t_-$, and the last product is at least $-(t_+-t_-)q_0\ge-\eta$. In all cases,
\[
  \sum_vx_v^*u_v(\lambda)\ge\lambda q_0-C_1-\eta,
\]
and with~\eqref{eq:travel-total} the left-hand side of~\eqref{eq:target} is at most $\gamma_0+14\eta$.

The remaining properties have been shown above. The item classes of different top positions are different, so their claims are disjoint by \Cref{sec:claims}. The free edges are the purchased edges of \Cref{lem:regions}, the repair edges of \Cref{sec:claims}, and the connections of the separators. By \Cref{lem:restore}, applied in the reverse order of the purchases, restoring them costs at most
$2\eta^3+2\eta^2+\eta^2\le10\eta^2$.

The running time is polynomial. The number of regions, realizations, and samples is polynomial, and there are a constant number of prices $t$. At each price, every plan is given by an integer gain and a cost that is a sum of input lengths, so the encoding lengths do not grow along the tree.
\end{proof}

\section{From Orienteering to an LMP Guarantee}\label{sec:product}

In this section we prove \Cref{thm:main-back}. We are given a $\rho$-approximation for orienteering and want an LMP
$(\rho+\varepsilon)$-approximation for PCTSP. We only use orienteering with both endpoints at the root.

By~\eqref{eq:LMP-prize}, we look for a tour $H$ whose \emph{net value} $\pi(H)-\ell(H)/a$, with $a$ slightly larger than $\rho$, is at least $\pi(O)-\ell(O)$ for every tour $O$. A direct call of the orienteering algorithm with budget
$\ell(O)$ loses a factor $\rho$ in the prize, which is too much if $\pi(O)$ is large compared with $\ell(O)$. We therefore use an instance with several levels, in which the total prize grows by a constant factor from level to level, while the factor $\rho$ is lost only once.
Amplifying an approximation guarantee by such products is a classical idea; Karger, Motwani, and
Ramkumar~\cite{KMR1997} use it for the longest path problem.

\begin{proof}[Proof of \Cref{thm:main-back}]
Choose rational constants $0<\delta<1$ and $a$ with
\[
  \rho(1+\delta)<a\qquad\text{and}\qquad a(1+\delta)\le\rho+\varepsilon,
\]
and an integer $h\ge1$ with
\begin{equation}\label{eq:depth}
  2^h\Bigl(\frac a\rho-1-\delta\Bigr)>a-1 .
\end{equation}
We merge vertices at distance zero and may assume that there are at least two vertices. Let $n$ be their number, $D$ the diameter, and $d_{\min}$ the smallest positive distance.
Apply \Cref{lem:cap} to $w=(1+\delta)\pi$, and let $p$ be the resulting penalties, so that $p(O)\le2\ell(O)$ for every tour $O$. We will find a tour $H$ with
\begin{equation}\label{eq:net-goal}
  p(H)-\frac{\ell(H)}a\ \ge\ p(O)-(1+\delta)\ell(O)\qquad\text{for every tour }O .
\end{equation}

\paragraph{The nested instance.}
We try all targets $b=(1+\delta)^i\delta d_{\min}/2$ with $i=0,1,\ldots$ up to the first value that exceeds $nD$. For each target $b$, we build an instance of orienteering from scaled copies of the graph. At level $0$ there is one copy of scale $1$. For $j=0,\ldots,h-2$, consider each copy at level $j$. If it has scale $s$, then for each vertex $v$ of this copy with $p_v>0$, we add a
new copy of scale $sp_v/b$ at level $j+1$ and identify its root with $v$. In a copy of scale $s$, all distances are $s$ times the original distances,
and the distances between different copies are shortest-path distances. A vertex $v$ of a copy of scale $s$ at level $h-1$
has prize $sp_v/b$, and all other prizes are zero; see \Cref{fig:copies}. Since $h$ is constant, the instance has $O(n^h)$ vertices. For each target $b$ we call the orienteering algorithm at the root of level $0$ with all budgets
\[
  B=b(1+\delta)^j,\qquad j=0,\ldots,J,
\]
where $J$ is the smallest integer with $(1+\delta)^J\ge(4/\delta)^h$. So the number of budgets per target is constant.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 site/.style={circle,fill,inner sep=1.6pt},
 tip/.style={circle,draw,fill=white,inner sep=1.7pt}]
\coordinate (r) at (0,0);
\coordinate (a) at (-1.9,-.91);
\coordinate (b) at (1.9,-.91);
\draw[thick] (r)--(a)--(b)--cycle;
\draw[thick] (a)--(-3.04,-1.99)--(-.76,-1.99)--cycle;
\draw[thick] (b)--(.76,-1.99)--(3.04,-1.99)--cycle;
\foreach \z in {r,a,b}{\node[site] at (\z) {};}
\node[above=2pt] at (r) {$r$};
\node[left=2pt] at (a) {$u$};
\node[right=2pt] at (b) {$v$};
\node at (0,-.58) {$1$};
\node at (-1.90,-1.67) {$p_u/b$};
\node at (1.90,-1.67) {$p_v/b$};
\foreach \x/\z in {-3.04/{p_u^2},-.76/{p_up_v},.76/{p_vp_u},3.04/{p_v^2}}{
\node[tip] at (\x,-1.99) {};
\node[below=3pt] at (\x,-1.99) {$\z/b^2$};}
\node[anchor=west] at (3.62,-.58) {scale of the copy at level $0$};
\node[anchor=west] at (3.62,-1.45) {scales of the copies at level $1$};
\node[anchor=west] at (3.62,-2.29) {prizes};
\end{tikzpicture}
\caption{The nested instance for $h=2$ and two vertices $u,v$ of positive penalty. The root of each copy at level $1$ is identified with a vertex of the copy at level $0$.}
\label{fig:copies}
\end{figure}

\paragraph{Local tours.}
Consider a closed walk in the nested instance that starts at the root of level $0$. We expand its steps to shortest paths. A copy is \emph{reached} if
the walk visits its root. For each reached copy $u$, we delete all excursions into copies attached to $u$ and read the rest in the original graph. Since a copy is attached to
its parent at one vertex only, this gives a single tour $H_u$ through $r$, possibly only the root. Let $s_u$ be the scale of $u$, let $A_j$ be the sum of the scales of the reached copies at level $j$, and let $A_h$ be the collected prize.
Then $A_0=1$ and
\begin{equation}\label{eq:mass}
  bA_{j+1}=\sum_{u\text{ at level }j}s_up(H_u)\quad(0\le j<h),\qquad
  \text{length of the walk}=\sum_us_u\ell(H_u),
\end{equation}
where the sums are over reached copies.

\paragraph{A good local tour exists.}
Fix a simple tour $O$ and write $L=\ell(O)$ and $g=p(O)-L$. If $g\le\delta L$, then the right-hand side of~\eqref{eq:net-goal} is at most zero, and the tour
consisting only of the root satisfies the inequality for this $O$. So let $g>\delta L$. By \Cref{lem:cap}(i), $g\le L\le nD$. Let $b$ be the largest target with
$b\le g$, so $b\ge g/(1+\delta)>\delta L/2$ and $g-b\le\delta b\le\delta L$. For $x=p(O)/b$ we have
\[
  2\le x\le\frac4\delta\qquad\text{and}\qquad L\le b(x-1).
\]
Indeed, $b\le g=p(O)-L\le p(O)/2$ since $p(O)\le2L$, then $p(O)\le2L<4b/\delta$, and finally $b(x-1)=p(O)-b\ge L$. By the choice of $J$, some budget $B$ satisfies
\begin{equation}\label{eq:budget-choice}
  b(x^h-1)\le B\le(1+\delta)b(x^h-1).
\end{equation}

The walk that uses $O$ in every copy that it reaches has $A_j=x^j$ for all $j$, and its length is
$L(1+x+\cdots+x^{h-1})\le b(x^h-1)\le B$. So the orienteering algorithm returns a walk of length at most $B$ and prize $A_h\ge x^h/\rho$. Suppose that all local tours of this walk satisfy
$p(H_u)-\ell(H_u)/a<b$, that is, $\ell(H_u)>a(p(H_u)-b)$. Then~\eqref{eq:mass} gives
\begin{equation}\label{eq:telescope}
  B\ \ge\ \sum_us_u\ell(H_u)\ >\ a\sum_{j=0}^{h-1}(bA_{j+1}-bA_j)=ab(A_h-1)\ \ge\ ab\Bigl(\frac{x^h}\rho-1\Bigr).
\end{equation}
On the other hand, \eqref{eq:depth} and $x\ge2$ imply $x^h(a/\rho-1-\delta)>a-1-\delta$, which means
\[
  a\Bigl(\frac{x^h}\rho-1\Bigr)>(1+\delta)(x^h-1).
\]
Together with~\eqref{eq:telescope} this contradicts~\eqref{eq:budget-choice}. So some local tour has net value at least $b\ge g-\delta L=p(O)-(1+\delta)\ell(O)$. In~\eqref{eq:telescope}, the scales of all
intermediate levels cancel, and only the prize at the last level carries the factor $\rho$.

\paragraph{The output.}
Let $H$ maximize $p(H)-\ell(H)/a$ among all local tours of all calls and the tour consisting only of the root. By the previous paragraph and since shortcutting $O$ does not change
its vertex set, $H$ satisfies~\eqref{eq:net-goal}. We repair $H$ by \Cref{lem:cap}(ii). Since $a\ge1$ and the repair only adds length,
\[
  \frac{\ell(H^+)}a+w(V\setminus V(H^+))\le\frac{\ell(H)}a+p(V\setminus V(H))\le(1+\delta)\ell(O)+w(V\setminus V(O))
\]
for every tour $O$, where the last step uses~\eqref{eq:net-goal} and $p\le w$. We divide by $1+\delta$ and multiply by $a(1+\delta)\le\rho+\varepsilon$.
Since $w=(1+\delta)\pi$, the tour $H^+$ satisfies~\eqref{eq:LMP} with $\alpha=\rho+\varepsilon$. The number of targets is polynomial, and the scales are products of at most $h$ rationals of polynomial encoding length.
\end{proof}

\section{Concluding Remarks}\label{sec:conclusion}

The main open question is whether the threshold $1+\ln2$ in \Cref{thm:main-lmp} can be removed, so that $k$-TSP, $k$-stroll, the minimum-excess path problem, orienteering, and LMP approximation for PCTSP are equivalent for all factors. Independently of this question, every improvement of the LMP factor $2\sqrt2-1$ for PCTSP down to $1+\ln2$ directly
improves the ratios for all four quota and budget problems by our reductions.

\section*{AI Use Statement}

The core proofs in this paper were derived by GPT Astra. The author only guided the direction, namely to improve the LMP guarantee for PCTSP, following the
LMP approximation with factor below $2$ for PCST by Gholami et al.~\cite{GHJMY2026}, and to relate this guarantee to orienteering and the quota problems by reductions with an arbitrarily small loss. The reductions build on some earlier work and notes of the
author~\cite{LiPathATSP2026,LiPCS2026}. The manuscript was written with the assistance of Claude Opus and Codex. The author
has understood and checked the details of the proofs and is responsible for the content.

We do not claim priority for these results over proofs developed independently of this manuscript; we regard any such proof as independent work and will cite it as such.

\appendix

\section{Finding the Last Position}\label{sec:records}

In this appendix we prove \Cref{lem:path}. The proof has four steps. We find an insufficient and a sufficient solution at the same price (\Cref{sec:common-price}). We transform the sampled walks of the first solution into those of the second one such that $J_\lambda$ never exceeds
$U_*+30\eta$ (\Cref{sec:bridge}). Then we transform the repair forest, such that each step can be replaced by insertions into one fixed tree (\Cref{sec:change}). Finally, we insert vertices one at a time and bound the cost at the first insertion that leads to a sufficient solution (\Cref{sec:first-crossing}).

\Cref{sec:common-price,sec:change,sec:first-crossing} follow the transition of Gholami et al.~\cite{GHJMY2026} between two trees for the same penalty: we take from them the search for a common price, the steps between the two trees, the insertion of one vertex at a time, and the bound on the cost at an intermediate set. In our setting the two solutions
also contain different sampled walks. \Cref{sec:bridge} deals with this difference, and the changes of the walks lead to a further type of step in \Cref{sec:change}.

We use the notation of \Cref{sec:interpolate}. In particular, the budgets of the growth are $u_v/4$, and $\tau_v$ is the amount paid by $v$.

\subsection{Two Solutions at the Same Price}\label{sec:common-price}

\paragraph{A solution at a given price.}
At a price $\lambda$ we choose a plan of maximum net value at each position, run the growth, and fix the walks of the groups one after the other in a fixed order, without increasing the conditional expectation of
\[
  J_\lambda(Q)+\bigl(\ell(Q)-\E\ell(Q)\bigr)^2 .
\]
The lengths of the walks of a group are at most $3h$, and the expected lengths of all groups sum to at most $4$, so the variance of $\ell(Q)$ is at most $12h$. Therefore, after each prefix of groups has been fixed, the conditional expectation of $J_\lambda$ is at most $U_*+12h$. We also need a bound on the length of the final choice.

\begin{lemma}\label{lem:length12}
The walks that are chosen in this way have total length at most $12$.
\end{lemma}
\begin{proof}
Up to terms that do not depend on $Q$, the function $J_\lambda(Q)$ equals
\[
  J'(Q)=\ell(Q)-4\sum_v\tau_v\ind[M_v>0].
\]
By~\eqref{eq:crossing}, the sum $2\sum_v\tau_v\ind[M_v>0]$ is at most $\ell(Q)$, so $-\ell(Q)\le J'(Q)\le\ell(Q)$. In particular, the expectation of $J'(Q)$ is at most $4$. If the final length were larger than $12$, then the final value of $J'(Q)+(\ell(Q)-\E\ell(Q))^2$ would be at least $(\ell(Q)-4)^2-\ell(Q)>4+12h$, a contradiction.
\end{proof}

\paragraph{Bisection.}
If the solution at price zero is sufficient, then its length is at most $J_0(Q)\le U_*+30\eta$ by~\eqref{eq:under}, and we are done. Otherwise we choose a price that is so large that at every position with a plan of positive gain, the chosen plan has maximum gain and $u_v/4>D$. Since gains are integers, any price larger than $4D+1$ plus the largest cost of a plan suffices. A single vertex pays at most $D$ in total, so none of
these positions has exhausted its budget, and none of them is omitted. So the total gain is the sum of the maximum gains, and the solution is sufficient. By bisection we find an insufficient and a sufficient solution at prices whose difference is as small as we need. The gain need not be a monotone function of the price.

\paragraph{Moving to a common price.}
The \emph{record} of a solution consists of the chosen plans, the events of the growth with the payers and the prunable sets, and the chosen walks. The gain is determined by the record. We determine for which prices a given record is valid, which means that all choices recorded in it are allowed choices at this price.
\begin{itemize}
\item For fixed plans, each $u_v$ is an affine function of $\lambda$, and so is the budget $u_v/4$. By induction, all event times and all remaining budgets are affine functions of $\lambda$ as long as the order of the events is the same, because the next event is an exhausted budget or a tight edge, and all rates are zero, one, or two.
\item We keep all equations of the record and replace the strict inequalities by weak ones. So a time interval between two events may shrink to length zero, and different choices are allowed in case of ties. A recorded prunable set still has exhausted its budgets, and in every interval of positive length the recorded payer has remaining budget.
\item The distributions of the groups do not depend on $\lambda$. So all conditional expectations of $J_\lambda$ for the prefixes are affine in $\lambda$, and the squared length does not depend on $\lambda$.
\end{itemize}
Hence the set of prices for which a record is valid is a closed interval given by polynomially many affine inequalities. Its finite endpoints are rational numbers with denominators at most some number $M$ of polynomial encoding length. Two disjoint intervals of this kind have distance at least $1/M^2$. So if we continue the bisection until the two prices differ by less than $1/M^2$, then the
intervals of the two records intersect, and we choose a price $\lambda$ in the intersection.

\begin{lemma}\label{lem:agree}
Consider two records that are valid at the same price $\lambda$. In both growths, the active blocks at almost every time, their payers, and the amounts paid are the same. Hence both records define the same function $J_\lambda$.
\end{lemma}
\begin{proof}
We follow an argument of Gholami et al.~\cite{GHJMY2026}. Both records use plans of maximum net value at each position, so the values $u_v$ and hence the budgets agree. We consider the common refinement of the two sequences of event times. At the start of an interval of positive length, let $\vartheta_v$ be the total time during which the block of $v$ was active, where the base block counts as active. Consider the graph on $V$ in which the base is contracted to one vertex and $v$ and $v'$ are adjacent if $\vartheta_v+\vartheta_{v'}\ge d(v,v')$. If $v$ and $v'$ are in different blocks, then the load of the edge $vv'$ is exactly $\vartheta_v+\vartheta_{v'}$. So edges inside blocks that were recorded belong to this graph, and an edge between different blocks belongs to it only if it is tight. A tight edge cannot leave an active block during an interval of positive length. Therefore the components of this graph that contain the base or a vertex with remaining budget are
exactly the active blocks.

So the active blocks are determined by the values $\vartheta_v$ and the remaining budgets, and by the fixed order the payers are determined as well. By induction over the intervals, both growths agree in these data. If one growth ends, then its recorded edges connect all vertices, and the other growth has no further interval of positive length. The inactive blocks and the recorded edges can be different, but $J_\lambda$ depends only on the amounts $\tau_v$ and the values $u_v$.
\end{proof}

From now on, the price $\lambda$ is fixed. We transform the insufficient solution into the sufficient one. First we change the walks and the set $Y$, then the repair forest, and finally the plans. During the first two parts, the plans of the insufficient solution are kept. We stop as soon as a solution is sufficient.

\subsection{Changing the Walks}\label{sec:bridge}

If we changed the groups one after the other, then each change would have a small effect on $J_\lambda$, but many of them could increase it by a large amount in total. We therefore use an intermediate choice $X$ of all groups that fits to both solutions.

\paragraph{The effect of one group.}
If the walk of one group is changed from a walk of length $l$ to a walk of length $l'$, then $J_\lambda$ changes by at most $l+l'$. Indeed, adding a walk of length $l$ increases the first term of~\eqref{eq:reach-cost} by $l$ and decreases the second term by an amount between $0$ and $2l$, by~\eqref{eq:crossing}.

\paragraph{Batches.}
Give each group a weight equal to the sum of the lengths of its walks in the two solutions and its expected length. By \Cref{lem:length12}, the weights sum to at most $28$, and each weight is at most $9h$. We divide the sequence of groups into at most $60/\eta$ \emph{batches} of consecutive groups, each of weight at most $\eta$. Let $P^-$ and $P^+$ denote the choices of the walks in the insufficient and in the sufficient solution. We will first replace $P^-$ by $X$, starting with the last
batch, and then replace $X$ by $P^+$, starting with the first batch.

\paragraph{The intermediate choice.}
Let $X$ be a random choice of all groups according to their distributions. For every $j$ from zero to the number of batches, consider the two combinations
\[
  (P^-_{\le j},X_{>j})\qquad\text{and}\qquad(P^+_{\le j},X_{>j}),
\]
which use the walks of $P^-$ or $P^+$ in the first $j$ batches and the walks of $X$ in the others. By the construction of the solutions, the expectation of $J_\lambda$ is at most $U_*+12h$ for each of these combinations. We bound the variance by the Efron--Stein inequality~\cite{Steele1986}: resampling one group changes $J_\lambda$ by at most $l+l'$, and half the sum of the expected squares is at most $2\sum_g\E l_g^2\le2\cdot3h\cdot4=24h$, where $l_g$ is
the length of the walk of group $g$. The variances of the total lengths of the batches of $X$ sum to at most $12h$.

There are at most $2(1+60/\eta)$ combinations, and $h=\eta^8$. So the expected sum of the squared deviations from the expectations, over all combinations and all batches, is less than $\eta^2$. By fixing the groups of $X$ one after the other we find a choice for which this sum is less than $\eta^2$. Then $J_\lambda\le U_*+12h+\eta$ for every combination, and every batch of $X$ has length at most $2\eta$. The conditional expectations can be computed exactly in polynomial time, because $J_\lambda(Q)$ is an affine function of $\ell(Q)$ and the indicators $\ind[M_v=0]$, and the groups are independent.

\paragraph{Intermediate states.}
Between two consecutive combinations we change one batch. We first add the walks of the new choice as temporary walks, in the sense of \Cref{lem:discount}, and add their vertices to $Y$ one after the other. Then we exchange the roles, so that the new walks are counted in $M_v$ and the old ones are temporary, and remove the vertices that are not needed anymore from $Y$, again one after the other. The temporary walks have length at most $2\eta$ and
increase $\mathcal P(Q)$ by at most $2\eta$. So in every state
\begin{equation}\label{eq:bridge}
  J_\lambda\le U_*+30\eta .
\end{equation}

\subsection{Changing the Repair Forest}\label{sec:change}

By \Cref{sec:bridge}, the walks change by adding or removing single vertices of $Y$. For these changes we use the order of the recorded edges and the prunable sets of the first solution. When we have reached the set $Y$ of the second solution, we also have to replace the recorded edges and the prunable sets by those of the second solution. A small change of the tree $F_Y$ can change the closure of \Cref{lem:repair} by many vertices.
The following lemma describes each change by at most two additional vertices in the \emph{old} tree.

\begin{lemma}\label{lem:two-req}
The repair forest of the first solution can be transformed into the one of the second solution by a polynomial number of steps with the following property. Let $S$ and $S'$ be the closures before and after a step. Then $S'\subseteq S$, or there are at most two vertices such that the closure of the contracted root and these vertices, in the tree and with the prunable sets before the step, contains $S'$. Moreover, in every intermediate tree, each active block and each prunable set induces a connected
subtree, with the exact number of edges given by~\eqref{eq:rank}.
\end{lemma}
\begin{proof}
We consider three types of steps. The second and the third type are those of~\cite{GHJMY2026}.

\smallskip\noindent\emph{Adding or removing a vertex of $Y$.}
Suppose that $v$ is added to $Y$. An edge that was skipped in the scan before is also skipped now, since its endpoints are connected by earlier edges. The number of edges of the tree decreases by one. So the new tree is obtained by merging $v$ with the root and removing one edge of the resulting cycle. In the old tree, consider the closure of the root and $v$. It contains the path from the root to $v$, so it is still connected in the new tree. Its complement is a union of prunable sets that
do not contain $v$, and these are prunable sets for the new set $Y$. So it contains the new closure of the root.

Conversely, suppose that $v$ is removed from $Y$. Then $v$ is separated from the contracted root, and one edge $f$ is added to the tree. In the old tree, consider the closure of the root and the two endpoints of $f$. After the separation, it consists of at most two connected parts, one containing the root and one containing $v$, and they are connected by $f$, since both endpoints of $f$ are contained. Its complement is a union of prunable sets. So it contains the new closure.

\smallskip\noindent\emph{Common prunable sets.}
Now $Y$ is fixed. By \Cref{lem:agree}, both records have the same active blocks at almost every time, but the inactive blocks can be different. We define a family of prunable sets that belongs to both records. In an interval of positive length, assign to each vertex in an inactive block the last active block that contained it during an interval of positive length, or the vertex itself if there is none. Different assigned sets are disjoint: an active block that intersects an earlier one
contains it. Every assigned set has exhausted its budgets, since otherwise the vertex would be in an active block later, or in the base block. So the assigned sets partition the inactive vertices and refine the inactive blocks of both records. We collect these sets over all intervals and keep those that are disjoint from $Y$. We call them \emph{common prunable sets}.

We first add the common prunable sets to the prunable sets of the first record and then remove the other prunable sets one after the other. Until the first removal we use the inactive blocks of the first record in the degree argument of \Cref{lem:repair}, and afterwards we use the partition into assigned sets. For the second record, we perform the same steps in reverse. Adding a prunable set does not enlarge the closure. Suppose that the removal of a prunable set $A$ enlarges it from $S$ to $S'$. Then $S'$ contains a vertex of $A$; otherwise $A$
would be covered by the remaining prunable sets that are omitted by $S'$, and the complement of $S$ would be a union of the remaining prunable sets. Consider the closure of the root and this vertex with the old prunable sets. It does not omit $A$ completely, so its complement is a union of the remaining prunable sets, and it contains $S'$.

\smallskip\noindent\emph{Exchanging edges.}
Finally, we transform the tree $F_1$ of the first record into the tree $F_2$ of the second record, using the common prunable sets. Consider the family of all sets that are active blocks during an interval of positive length or common prunable sets, together with all single vertices and $V$. This family is \emph{laminar}, that is, any two of its sets are disjoint or one of them contains the other. Define the weight of an edge as the number of sets in this family that contain both its endpoints. The weight of a tree is the sum, over the sets of the family, of the numbers of tree
edges inside the set. By~\eqref{eq:rank}, each of these numbers is as large as possible in both $F_1$ and $F_2$. So $F_1$ and $F_2$ are maximum-weight spanning trees, and every maximum-weight spanning tree attains the numbers in~\eqref{eq:rank} for all sets in the family.

Let $e$ be an edge of $F_2$ that is not in the current tree. The cycle that $e$ closes with the current tree contains an edge $f$ that connects the two components of $F_2-e$. Both the current tree with $f$ replaced by $e$ and $F_2$ with $e$ replaced by $f$ are spanning trees, so $e$ and $f$ have the same weight by optimality. We replace $f$ by $e$ in the current tree, which remains a maximum-weight spanning tree. After at most $|V|$ exchanges we obtain $F_2$. For one exchange, consider the closure of the root and the two endpoints of
$e$ in the tree before the exchange. It contains the path between the endpoints of $e$, so it is still connected after the exchange. The prunable sets do not change, so it contains the new closure.
\end{proof}

All recorded edges of both records are tight at the end, and their loads agree. So the bounds of \Cref{lem:repair} and \Cref{lem:discount} hold for all intermediate trees.

\subsection{Inserting One Vertex at a Time}\label{sec:first-crossing}

Consider the first step of \Cref{lem:two-req} after which the solution is sufficient. The plans are fixed, so a larger closure has a larger gain. Hence the closure in the old tree of the root and the at most two additional vertices is sufficient. We add these vertices one after the other. So there is a set $Z$ that consists of the root and at most one further vertex, and a vertex $u$, such that in the old tree the closure of $Z$ is insufficient and the closure of $Z\cup\{u\}$ is
sufficient. We now move from the first closure to the second one by inserting single vertices. The next lemma is a part of a lemma by Gholami et al.~\cite{GHJMY2026}; we include a proof.

\begin{lemma}[Insertion]\label{lem:insert}
Let $F$ be a tree and let $\mathcal H$ be a laminar family of vertex sets that induce connected subtrees of $F$ and that contains $V(F)$ and all single vertices. Let a subfamily of $\mathcal H$ be given, whose sets are called prunable sets, and define closures as in \Cref{lem:repair}. For a set $Z$ containing the root and a vertex $u$, we can compute in polynomial time a sequence of connected sets that starts with the closure of $Z$, ends with the closure of
$Z\cup\{u\}$, and in which each set $S$ arises from the previous one by inserting one vertex $v$, such that $v$ is contained in
\begin{enumerate}[label=(\roman*)]
\item every prunable set that is disjoint from $Z$, intersects $S$, and has exactly one edge of $F[S]$ on its boundary, and
\item every set of $\mathcal H$ that intersects $S$ and contains an \emph{exposed} vertex, where a vertex $x\notin S$ is exposed if no prunable set that contains $x$ is disjoint from $S$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $W$ be the closure of $Z\cup\{u\}$. If $S\subseteq W$, then every exposed vertex belongs to $W$, and it remains exposed until it is inserted. For the closure of $Z$, there are no sets as in~(i), since the part of such a prunable set could be omitted, and no exposed vertices. Suppose that the sequence has been constructed up to a set $S\ne W$. The sets in~(i) for $S$ all contain the last inserted vertex, so they form a chain by laminarity, that is, any two of them are comparable by inclusion. The same holds for the sets in~(ii).

\smallskip\noindent\emph{Choosing a destination.}
If there are exposed vertices, let $H$ be the smallest set in~(ii) and let the destination $x$ be an exposed vertex in $H$. Otherwise let $H=V(F)$ and $x=u$; in this case $u\notin S$, since otherwise $S$ would satisfy all conditions for the closure of $Z\cup\{u\}$, and $S=W$. We insert the first vertex on the path in $F$ from $S$ to the destination. It belongs to $H$ and to $W$, since both sets are connected and contain the destination and vertices of $S$.

\smallskip\noindent\emph{Adjusting the destination.}
Let $P$ be the smallest set in~(i), if there is one. If $H\subseteq P$, then all sets in~(i) and~(ii) contain $H$ and hence the inserted vertex. Suppose that $P\subsetneq H$. We want that the path to the destination starts in $P$. Then each set of~(i) that is strictly contained in $H$ either contains the inserted vertex, or it contains the last vertex of $S$ on the path but not the inserted one and gets a second boundary edge. All other sets in~(i) and~(ii) contain $H$.

Suppose that the path starts at a vertex $s\in S\setminus P$. Consider the step in which the first vertex of $P$ was inserted, let $S_{\mathrm o}$ be the set before this step, and let $y$ be its destination. Such a step exists: if $P$ intersected the closure of $Z$, then it would have had at least two boundary edges there, and the number of boundary edges inside the current set never decreases. For the same reason, $P$ belonged to~(i) in every step since then, so
$S\setminus S_{\mathrm o}\subseteq P$. In particular $s\in S_{\mathrm o}$.

We claim that $y$ is still exposed, or $y=u$ is not yet inserted, and that $y$ can be used as destination. If $y$ was exposed at $S_{\mathrm o}$, then $y\notin P$, because $P$ is a prunable set disjoint from $S_{\mathrm o}$. The path from $S_{\mathrm o}$ to $y$ passes through $P$, so if $y$ had been reached, then $P$ would have a second boundary edge. So $y$ is still exposed. If $y$ was not exposed at $S_{\mathrm o}$, then $y=u$ and there were no exposed vertices at $S_{\mathrm o}$.

Suppose first that there is no exposed vertex now. Then $y=u=x$, and the path from $S$ to $x$ starts in $P$, a contradiction. So $x$ is exposed. The vertex $s$ belongs to $S_{\mathrm o}\cap H$. Consider a prunable set that contains $x$. It intersects $S$. If it does not intersect $S_{\mathrm o}$, then it intersects $S\setminus S_{\mathrm o}$. Since it is connected and the path from $x$ to any vertex of $S$ passes through $s$, it contains $s\in S_{\mathrm o}$, a contradiction. So $x$ was already exposed at
$S_{\mathrm o}$, and $H$ was a set in~(ii) at $S_{\mathrm o}$. Therefore $y$ was exposed at $S_{\mathrm o}$ and was chosen in the smallest set in~(ii), so $y\in H$. We use $y$ instead of $x$. The path from $S_{\mathrm o}$ to $y$ passes through $P$, and its last vertex in $S$ is in $P$, as desired.

\smallskip\noindent\emph{The invariant.}
After the insertion, consider a set that satisfies~(i) or~(ii) for the new set and did not satisfy it before. If it did not intersect $S$ before, then it contains the inserted vertex. Otherwise it belongs to~(ii) and contains a vertex that has just become exposed. This vertex is contained in a prunable set that was disjoint from $S$ and contains the inserted vertex. By laminarity, and since the set intersects $S$ and the prunable set does not, the prunable set is contained in the set. So the set contains the
inserted vertex.
\end{proof}

We apply \Cref{lem:insert} to the contracted tree, where $\mathcal H$ consists of the blocks disjoint from $Y$, or the common family of \Cref{lem:two-req} during an exchange of edges, together with all single vertices and the whole vertex set. We stop at the first insertion $v$ for which the current set $S$ is sufficient. So $S^-=S\setminus\{v\}$ is insufficient.

\begin{lemma}\label{lem:last-cost}
Consider the sampled walks $Q$, the forest $F_Y[S]$ with the original vertices of $Y$ restored, and the corresponding repair. Its total cost $c_{\mathrm{acc}}$ satisfies
\begin{equation}\label{eq:first}
  c_{\mathrm{acc}}+u(V\setminus S^-)\le\mathcal P(Q)+8D .
\end{equation}
\end{lemma}
\begin{proof}
Note that the left-hand side contains the value $u_v$ of the last vertex, although $v$ is reached. We first repeat the degree argument of \Cref{lem:repair}. At a fixed time, let $j$ be the number of active blocks that are disjoint from $Y$ and intersect $S$. An inactive block of degree one either contains the vertex of $Z$ other than the root, or by \Cref{lem:insert}(i) it contains $v$. So there are at most two such blocks at any time, and the edges of $F_Y[S]$ are loaded at total rate at most
$2j+2$.

Next we compare the payments. Every vertex outside $S^-$ is outside the closure of $Z$, so it exhausts its budget inside a prunable set that is disjoint from this closure, and all its payments are made in blocks disjoint from $Y$. Suppose that a vertex $v'\notin S^-$ pays in a block that intersects $S$. We claim that this block contains $v$. This is clear if $v'=v$. Otherwise $v'\notin S$. If some prunable set that contains $v'$ is disjoint from $S$, then all payments of $v'$ are made inside this prunable set, so the block
does not intersect $S$. Hence $v'$ is exposed, and the block contains $v$ by \Cref{lem:insert}(ii). At any time at most one block contains $v$, and the growth ends by time $D$. So the payments of vertices outside $S^-$ in blocks that intersect $S$ sum to at most $D$.

Since the budgets are $u_v/4$, the blocks counted by $j$ have total active time at most $\Lambda(Y)-\frac14u(V\setminus S^-)+D$, and doubling the forest costs at most
\[
  2\int(2j+2)\,dt\le4\Lambda(Y)-u(V\setminus S^-)+8D .
\]
Together with $\ell(Q)+4\Lambda(Y)\le\mathcal P(Q)$ this proves the claim.
\end{proof}

\subsection{Conclusion}

\begin{proof}[Proof of \Cref{lem:path}]
Suppose first that a change of the walks or of the repair forest leads to a sufficient solution. We take the vertex $v$ of \Cref{lem:last-cost}. The first plan at $v$ is the empty plan, the second one is the current plan of maximum net value, and $u=0$. The other plans are those at the positions in $S^-$. They have total gain $G_0$ and total cost $\lambda G_0-u(S^-)$. By~\eqref{eq:first}, \eqref{eq:J}, and~\eqref{eq:bridge}, their cost and the
cost of reaching $S$ sum to at most
\[
  \mathcal P(Q)+8D+\lambda G_0-\sum_vu_v=J_\lambda(Q)+8D+\lambda(G_0-q_0)\le U_*+30\eta+8D+\lambda(G_0-q_0).
\]

Now suppose that the solution is still insufficient after these changes. Then the walks and the closure are those of the second solution, and only the plans are different. We replace the plans of the first solution by those of the second one, one position after the other. All these plans have maximum net value at the price $\lambda$. Since the second solution is sufficient, there is a position $v$ whose replacement leads to a sufficient solution. Let $u=u_v(\lambda)$. By~\eqref{eq:under}, the total
cost before this replacement is at most $J_\lambda(Q)+\lambda(G-q_0)$, where $G$ is the total gain. Removing the plan at $v$, of gain $g$ and cost $\lambda g-u$, changes this bound to $J_\lambda(Q)+\lambda(G_0-q_0)+u$ with $G_0=G-g$. This is at most~\eqref{eq:reserve} by~\eqref{eq:bridge}.
\end{proof}

\section{Constructing the Regions}\label{sec:regions}

In this appendix we prove \Cref{lem:regions}. We are given the vector $f$ and the tour $Z$ through all high customers. The regions are created in rounds, one for each scale. In a round we consider all balls of radius equal to the scale in which it is expensive to connect the tested tokens, and we create regions that contain these tokens. Two costs have to be controlled: the edges
that connect the seeds of the regions, which we charge to $Z$, and the boundary charges, which should be small for $f$. The main difficulty is that an edge might be separated by the boundaries of regions in many rounds. We avoid this by protecting a larger set around each region, its \emph{buffer}, which is never split again.

\subsection{Constants}

Let
\begin{align*}
  b_0&=\ceil{10^7/\eta^3},\quad\cm=2^{b_0+3},\quad\cb=(b_0+2)\cm,\quad\cd=\cb+20,\quad\cs=100\cd,\\
  \cl&=\cd^2+4\cd,\quad\zeta_0=\frac{\eta^3}{100(\cl+\cd+1)},\quad\ct=10(\cl+\cd+1)+\frac{10^4}{\beta_0\zeta_0}.
\end{align*}
At scale $s$, the boundary of a region is chosen at distance at most $\cm s$ from its seeds, in one of $b_0$ ranges between consecutive powers of two, and its buffer extends to distance $\cb s$. The scales of consecutive rounds differ by the factor $\cs$, which makes old buffers small compared with the current scale. The factor $\cl$ bounds the cost of the purchased edges, and $\ct$ is the threshold for an expensive ball.

\subsection{One Round}\label{sec:round}

We start with the original distances and one token at every customer. The tested tokens are the tokens of the high customers. The scale $s$ starts with the smallest positive distance and increases by the factor $\cs$ from round to round, up to the first scale that is at least the diameter.

Consider the round of scale $s$. Let $d$ be the current metric, in which all edges purchased so far are free. For a vertex $v$ let $\mst(v,s)$ be the length of a minimum spanning tree, with respect to $d$, on $v$ and all vertices in the ball of radius $s$ around $v$ that carry a tested token. Let $I_s$ be a maximal set of vertices $v$ with $\mst(v,s)>\ct s$ and pairwise distances greater than $6s$. We call them \emph{centers}. If $I_s$ is empty, nothing happens in this
round. Otherwise the round consists of three parts: we construct buffers and buy edges, we choose the boundaries of the new regions, and we move tokens.

\paragraph{Old buffers.}
The buffers of all previous rounds are pairwise disjoint or nested. We maintain the invariant that every buffer of a previous round of scale $s'$ contains a vertex, its \emph{representative}, that has distance at most $\cd s'$ from every vertex of the buffer in the current metric. We call $\cd s'$ the \emph{size} of the buffer. Since $\cd s'\le\cd s/\cs$, old buffers have size at most $s/100$.

\paragraph{Seeds.}
To make sure that old buffers are not split, we temporarily contract each maximal old buffer to one vertex. Every center forms a \emph{seed set} of its own. Let $t(v)$ be the distance from $v$ to the nearest seed in the temporary metric, and consider a forest of shortest paths from the seeds, where all vertices of a contracted buffer are assigned to the same seed. Two centers are never in the same old buffer, since their distance is greater than $6s$.

A path in this forest may pass through many old buffers, which are free in the temporary metric only. Consider a path from a seed to a vertex with $t\le\cb s$, and add up the sizes of the old buffers on it, except for the one that contains the seed. If the sum reaches $4s$, we take the shortest initial part of the path with this property. The sum $z$ of the sizes on this part satisfies $4s\le z\le4.01s$. We buy edges that connect the seed and the representatives of these buffers in their order along the path. Each buffer on
the path costs a detour of at most twice its size, so these edges have total length at most
\[
  \cb s+2z+\frac{2s}{100}\le\cd z .
\]
We add these representatives to the seed set of the seed and recompute the distances and the forest. We repeat this until no such path exists. Every repetition turns at least one old buffer into a seed. At the end, the same estimate with $z<4s$ shows for all vertices $v$ with $t(v)\le\cb s$ that
\begin{equation}\label{eq:seed-distance}
  d(v,\text{the seed to which }v\text{ is assigned})\le t(v)+12s .
\end{equation}

\paragraph{New buffers.}
As long as there are two vertices $v,v'$ with $t(v),t(v')\le\cb s$ that are assigned to different seed sets and satisfy $d(v,v')\le b_0\cm s$, we merge the two seed sets and buy an edge between the seeds to which $v$ and $v'$ are assigned. Its length is at most $4\cd s$. There are at most $|I_s|-1$ such mergers. For each final seed set, the vertices $v$ with $t(v)\le\cb s$ that are assigned to it form a new buffer, and one of the centers in it is the representative.
After the round, all purchased edges are free, so the seeds of a seed set have distance zero, and by~\eqref{eq:seed-distance} the representative has distance at most $(\cb+12)s\le\cd s$ from all vertices of the buffer. Every old buffer is either contained in a new one or disjoint from it. So the invariant is maintained.

\paragraph{New regions.}
We choose a common \emph{threshold} $\vartheta_s\in[8,\cm]$, as described in \Cref{sec:boundary}. In each new buffer, the vertices $v$ with $t(v)\le\vartheta_ss$ get the \emph{color} of the buffer. All other vertices are uncolored; see \Cref{fig:buffer}. For each color we create a region $i$ of scale $s_i=s$, whose seeds are the seed set and whose representative $o_i$ is that of the buffer. The region receives all tokens at vertices of this color, and they are replaced by one tested token at $o_i$. If
a token of a representative is received by a region, then this region becomes the parent. After the last round, the remaining tokens are assigned to region~$0$.

The ball of radius $s$ around a center is completely colored with the color of its buffer, since its vertices have $t\le s$ and since vertices of different seed sets at distance at most $b_0\cm s$ have been merged. In particular every region receives at least two tested tokens. After the round we undo the temporary contractions, and only the purchased edges remain free.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.05cm,y=.84cm,font=\small]
\fill[black!7,rounded corners=3pt] (0,.05) rectangle (11.6,2.05);
\fill[black!18,rounded corners=3pt] (.18,.22) rectangle (6.8,1.88);
\foreach \x in {2.05,3.8,5.25,7.55,9.7} \fill (\x,.95) circle (1.7pt);
\draw[fill=white] (.65,.95) circle (2.2pt);
\node[above] at (.65,1.05) {$o_i$};
\draw[densely dashed] (2.85,.35) rectangle (4.65,1.5);
\node[font=\footnotesize] at (3.75,.57) {old buffer};
\draw[densely dotted] (6.8,-.28)--(6.8,2.3);
\draw[->] (.65,-.26)--(12.2,-.26) node[right] {$t$};
\foreach \x/\lbl in {.65/{0},1.45/{s},6.8/{\vartheta_ss},11.6/{\cb s}}{
 \draw (\x,-.18)--(\x,-.35) node[below=2pt] {$\lbl$};}
\node[above] at (3.48,2.07) {tokens received by region $i$};
\node[above] at (9.1,2.07) {tokens that remain};
\end{tikzpicture}
\caption{A new buffer, ordered by the distance $t$ from the seeds. The region receives the tokens up to the threshold $\vartheta_ss$. In later rounds the whole buffer up to $\cb s$ is treated as one vertex.}
\label{fig:buffer}
\end{figure}

\paragraph{The cost of the purchased edges.}
Let
\[
  \Sigma=\sum_ss|I_s| .
\]
Each region contains a center, so $\sum_{i\ne0}s_i\le\Sigma$. The sizes of all buffers sum to at most $\cd\Sigma$. A buffer that is turned into a seed is contained in a new buffer afterwards, so this happens at most once for each buffer. So the edges between seeds and representatives of old buffers cost at most $\cd\cdot\cd\Sigma$, and the edges for mergers cost at most $4\cd\Sigma$. Hence
\begin{equation}\label{eq:check-scales}
  \text{all purchased edges have total length at most }(\cd^2+4\cd)\Sigma=\cl\Sigma .
\end{equation}
A purchased edge is realized by a path of original edges and edges that were free before. The union of the original edges in all these paths has at most this length, and by induction it connects the endpoints of every free edge. Note that only the endpoints of a free edge have distance zero, not the internal vertices of the path that realizes it.

We will show in \Cref{lem:sigma} that $\Sigma\le\zeta_0$. Then the purchased edges cost at most $\eta^3$, and $2\cd\sum_{i\ne0}s_i\le\eta^3$. Together with~\eqref{eq:seed-distance}, this proves part~\ref{it:links} of \Cref{lem:regions}, since a token received by region $i$ has distance at most $(\vartheta_s+12)s\le\cd s_i$ from a seed.

\subsection{Choosing the Boundaries}\label{sec:boundary}

For each round of scale $s$ and each original edge $e=vv'$ whose endpoints get different colors, where being uncolored counts as a color, we charge $10\vartheta_ss$ to $e$. The vector $\psi$ contains the total charges of all edges.

\begin{lemma}\label{lem:boundary}
For every vector $\varphi\ge0$ on the edges, the thresholds $\vartheta_s$ can be computed, one after the other in the order of the rounds, such that
\[
  \sum_e\varphi_e\psi_e\le\frac{40}{b_0}\sum_e\varphi_ed_e .
\]
\end{lemma}
\begin{proof}
Fix an edge $e=vv'$. In the rounds with $d_e>b_0\cm s$, all possible charges to $e$ form a geometric sum of at most $20d_e/b_0$. Consider the other rounds. In such a round we have $|t(v)-t(v')|\le d(v,v')\le d_e\le b_0\cm s$. If $\min\{t(v),t(v')\}>\cm s$, then both endpoints are uncolored. Otherwise both endpoints have $t\le(b_0+1)\cm s<\cb s$ and are in the same new buffer, since their distance is at most $b_0\cm s$. From then on they are in a common buffer and always get the
same color. So among these rounds there is at most one in which $e$ can be charged. We call it the \emph{decision round} of $e$. Whether a round is the decision round of $e$ is known before its threshold is chosen.

Suppose that we choose $j\in\{0,\ldots,b_0-1\}$ uniformly at random and then $\vartheta_s$ uniformly at random in $[2^{j+3},2^{j+4}]$. In its decision round, $e$ is charged only if $\vartheta_ss$ lies between $t(v)$ and $t(v')$, which is an interval of length at most $d_e$. The product of the density of $\vartheta_s$ and the charge $10\vartheta_ss$ is at most $10\cdot2^{j+4}s/(b_02^{j+3})=20s/b_0$. So the expected charge is at most $20d_e/b_0$.

In each round we choose the threshold that minimizes the sum of $\varphi_e$ times the charge over all edges $e$ for which it is the decision round. This minimum is at most the expectation. The colors change only at the values $t(v)/s$, and the charges increase with $\vartheta_s$ in between, so finitely many values have to be tested. Summing over all rounds gives the claim.
\end{proof}

We apply \Cref{lem:boundary} with $\varphi_e=f_e+f_e(Z)/\ell(Z)$, where we omit the second term if $\ell(Z)=0$. Since $\sum_e\varphi_ed_e\le3$, we obtain
\begin{equation}\label{eq:two-edges}
  \psi\cdot f\le\frac{120}{b_0}\le\frac{\eta^3}8\qquad\text{and}\qquad\psi(Z)\le\frac{120}{b_0}\,\ell(Z)\le\ell(Z).
\end{equation}
The first inequality is~\eqref{eq:z-pred}.

\subsection{Splitting a Tour among the Regions}\label{sec:two-walks}

We describe how to split a tour among the regions. We apply this to the comparison tour $O$, to prove part~\ref{it:ref-regions}, and to the tour $Z$, to bound $\Sigma$. We maintain an \emph{outer tour}, which is the part that is not yet assigned to a region. Initially, it is the given tour. In each round we decompose it into maximal runs of vertices of the same color. For a run with color $i$ from $x$ to $x'$ we do the following.
\begin{itemize}
\item In the metric before the round, take the run and connect both endpoints to the seeds to which they are assigned. This gives a walk between two seeds of region $i$, which we assign to region $i$.
\item In the outer tour, replace the run by $x,o_i,x'$, using the new metric, in which the seeds of $i$ have distance zero from $o_i$.
\end{itemize}
By~\eqref{eq:seed-distance}, each endpoint of a run causes additional length at most $2(\vartheta_s+12)s\le5\vartheta_ss$ in total. An edge between different colors is adjacent to at most two such endpoints, so its boundary charge $10\vartheta_ss$ pays for them. The new edges of the outer tour have both endpoints in one buffer and never cause a charge again. If the whole outer tour has one color $i$, then we open it at an arbitrary vertex, connect both
endpoints to the same seed at cost at most $2\cd s$, and leave only $o_i$ in the outer tour.

\paragraph{The comparison tour.}
Let $O$ be a tour with $\ell(O)\le1$ and $\psi(O)\le\eta^3$. We select one visit for every customer of $O$. In each round, a selected visit in a run is passed to the corresponding region. If a region receives selected visits, then we select exactly one of the new visits of its representative in the outer tour. Walks without selected visits are discarded. At the end, we connect the outer tour to $r$, at cost at most $2D$. All walks together have length at most
\begin{equation}\label{eq:move}
  \ell(O)+\psi(O)+2\cd\Sigma+2D .
\end{equation}

\paragraph{The tour $Z$.}
Here we maintain the invariant that the outer tour visits all vertices that carry tested tokens. It holds at the beginning. Every new region receives a tested token, so it receives a run of $Z$, and hence its representative is visited by the outer tour afterwards. In each round, we join all walks that a region $i$ receives to one closed walk in the metric before the round. By \Cref{lem:restore}, this costs at most twice the length of the edges purchased for this region. This closed walk visits all tested tokens that the region receives. Over
all rounds, these closed walks have total length at most
\begin{equation}\label{eq:inner-z}
  \ell(Z)+\psi(Z)+2(\cd+\cl)\Sigma .
\end{equation}

\begin{lemma}\label{lem:sigma}
We have $\Sigma\le\zeta_0$.
\end{lemma}
\begin{proof}
Consider a round of scale $s$, a center $v\in I_s$, and the closed walk $Z_i$ of the region $i$ that contains $v$. We bound $\mst(v,s)$ by the length of $Z_i$ near $v$. All tested tokens in the ball $B(v,s)$ are visited by $Z_i$. If $Z_i$ is contained in $B(v,2s)$, then $v$ is the only center in the region, since centers have distance greater than $6s$. So $v$ is the representative and is visited by $Z_i$, and $\mst(v,s)$ is at most the length of $Z_i$.

Otherwise, consider the maximal runs of $Z_i$ in $B(v,2s)$ that intersect $B(v,s)$. We shorten each of them to the part from its first to its last vertex in $B(v,s)$ and connect both endpoints to $v$, at cost at most $2s$. The remaining part of the run after its last vertex in $B(v,s)$, together with the edge that leaves $B(v,2s)$, has length more than $s$. So the shortened run and its two connections cost at most twice the length of the edges of $Z_i$ that start in the run, plus the length
of the shortened run. In total, $\mst(v,s)$ is at most three times the length of the edges of $Z_i$ that start in $B(v,2s)$, where $Z_i$ is oriented.

The balls $B(v,2s)$ of different centers are disjoint, so every edge is used for at most one center in each round. Since $\mst(v,s)>\ct s$ for all centers, summing over all centers and rounds and using~\eqref{eq:inner-z} gives
\[
  \ct\Sigma\le3\bigl(\ell(Z)+\psi(Z)\bigr)+6(\cd+\cl)\Sigma .
\]
By~\eqref{eq:two-edges} and $\ell(Z)\le8/\beta_0$, we get $(\ct-6(\cd+\cl))\Sigma\le6\ell(Z)\le48/\beta_0$. The definition of $\ct$ implies $\Sigma\le\zeta_0$.
\end{proof}

Hence part~\ref{it:links} of \Cref{lem:regions} holds, and by~\eqref{eq:move} the walks for $O$ have total length at most $1+\eta^3+\eta^3+2D$, which proves part~\ref{it:ref-regions}.

\subsection{Balls of Small Radius}

It remains to prove part~\ref{it:regions-short}. Free edges decrease distances, and we have to show that this does not bring many tested tokens into a small ball that was not considered in an earlier round.

\begin{lemma}\label{lem:one-token}
Suppose that two vertices get the same color in some round. Then, after this round, at most one of them carries a token. The same holds for two vertices of distance zero in the current metric.
\end{lemma}
\begin{proof}
After the round, the only token in the colored set is that of the representative. In every later round, the buffer that contains both vertices is either uncolored or gets one color as a whole, and in the latter case at most one token remains in it. For the second statement, note that different vertices have positive distance in the original metric, as we assumed in \Cref{sec:plan}. So two vertices of distance zero are connected by free edges, and both endpoints of a free edge are seeds of the same color.
\end{proof}

\begin{proof}[Proof of \Cref{lem:regions}\ref{it:regions-short}]
Consider the metric $d_i$ before the creation of region $i\ne0$ and a radius $R\le s_i/\cs$, or region $0$ with the metric $d^{\mathrm f}$ and any $R$. If the ball of radius $R$ around $v$ contains at most one tested token of $i$, then a round trip of length at most $2R$ suffices. So let it contain at least two. By \Cref{lem:one-token} their vertices have positive distance, so one of them has positive distance from $v$, and $R$ is at least the smallest positive original distance. We may also assume that $R$ is at most the diameter. Let $s$ be the first
scale with $s\ge R$. Then $s\le\cs R$, and if $i\ne0$, then $s\le s_i/\cs$, so this round is strictly before the creation of $i$.

Consider two of the tested tokens, at vertices $x$ and $x'$, and a walk from $x$ to $v$ and on to $x'$ of length at most $2R\le2s$ in the current metric, which consists of original edges and free edges. We claim that this walk uses no edge purchased in the round of scale $s$ or later. Suppose it does, and consider the last such round, of scale $s'\ge s$. All edges of this round on the walk belong to the same seed set, since the part of the walk between two consecutive ones has length at most $2s$ in the
metric before this round, so different seed sets would have been merged. So $x$ and $x'$ have distance at most $2s'$ from seeds of this seed set in the metric before the round. Since $\vartheta_{s'}\ge8$, both get the same color in this round. By \Cref{lem:one-token}, at most one of them carries a token afterwards, a contradiction.

So the walk exists in the metric at the beginning of the round of scale $s$. Both tokens exist at this time. Indeed, if one of them were the token of a representative created in a round of scale $s'\ge s$, then its vertex would be a seed in that round, and the other vertex, which has distance at most $2s'$ from it, would get the same color, again a contradiction. Applying this to all pairs, all tested tokens in question are in the ball of radius $s$ around $v$ at the beginning of this round.

Suppose that $\mst(v,s)>\ct s$ in this round. By the choice of $I_s$, there is a center within distance $6s$ of $v$. Then all these tokens have distance at most $7s$ from this center and get the same color, a contradiction. Hence $\mst(v,s)\le\ct s$. Doubling this tree and shortcutting to $v$ and the desired tokens gives a tour of length at most $2\ct s$, and distances only decrease later. The algorithm computes a minimum spanning tree on $v$ and the desired tokens in the metric $d_i$ or $d^{\mathrm f}$. It has length at most $2\ct s$, and doubling it gives a tour of length at most
$4\ct s\le4\ct\cs R$.
\end{proof}

\section{An LMP Algorithm for PCTSP}\label{sec:histories}

In this appendix we prove \Cref{thm:main-pctsp}, up to two lemmas that are proved in \Cref{sec:sparse,sec:reassign}. The proof uses the growth of \Cref{sec:record} and is independent of the reductions.

We adapt the algorithm of Gholami et al.~\cite{GHJMY2026} for PCST, whose analysis of the savings in turn adapts that of Gupta and Traub~\cite{GT2026}. The main ideas are described in \Cref{sec:overview}. When the algorithm buys a tour that connects several groups, we call this a \emph{purchase}. The following parts are taken from~\cite{GHJMY2026}: the form of the test (\Cref{sec:purchase}), the growth with purchases (\Cref{sec:two-views}), the labels and their update after a purchase (\Cref{sec:accounts}), the combination of two bounds on a comparison tour (\Cref{sec:comparison}), and the removal of superfluous parts at the end (\Cref{sec:output}). There are two main changes. First, we buy tours instead of trees, and we need a test that certifies lower bounds for tours (\Cref{lem:test}). Its proof in \Cref{sec:sparse} is different from the one for trees. Second, the constants are adapted to tours.

We merge vertices at distance zero and assume $\pi_r=0$. Throughout \Cref{sec:histories,sec:sparse,sec:reassign} we fix rational constants
\[
  \frac12<\gamma<1\qquad\text{and}\qquad1<\lambda_0<2\gamma,\qquad\text{and write}\qquad\bar\gamma=1-\gamma .
\]

\subsection{Two Sufficient Inequalities}\label{sec:two-ineq}

Let $A=\gamma+\bar\gamma/\lambda_0$ and $w=\frac A2\pi$. Suppose that we compute a tour $H$ and a number $U$ such that for every tour $O$
\begin{equation}\label{eq:target-lmp}
  \ell(H)\le4(w(H)-U)\qquad\text{and}\qquad w(O)-U\le\frac A2\,\ell(O).
\end{equation}
Then $\ell(H)-4w(H)\le-4U\le2A\ell(O)-4w(O)$, and since $4w=2A\pi$, this is the LMP guarantee~\eqref{eq:LMP-prize} with factor $2A$. We will run a growth with initial budgets $w$, and $U$ will be the amount that is frozen at the root. The first inequality bounds the cost of what we build. The second one combines
two different bounds on the same growth.

\subsection{Purchases and the Test for Tours}\label{sec:purchase}

Suppose that every vertex $v$ has a \emph{label} $p_v\ge0$, with $p_r=0$. For a set $E$ of at least two vertices we define
\[
  W_p(E)=\begin{cases}p(E)&\text{if }r\in E,\\ p(E)-\max_{v\in E}p_v&\text{if }r\notin E.\end{cases}
\]
In our application (\Cref{sec:accounts}), groups of vertices have representatives, and the labels are twice the times during which vertices have represented separate groups. If the groups are merged with the root, then all these times are saved. If they are merged with each other, then one representative must remain, which explains why we subtract the largest label. For example, for labels $5,3,2$ the value is $10$ if $r\in E$ and $5$ otherwise.

\begin{lemma}[Test for tours]\label{lem:test}
There is a polynomial-time algorithm that, given labels $p$, either finds a simple cycle $B$ with vertex set $E$, $|E|\ge2$, in which every vertex other than $r$ has a positive label and
\begin{equation}\label{eq:cheap}
  \ell(B)<2\gamma\,W_p(E),
\end{equation}
or gives a \emph{negative answer} and certifies that \begin{equation}\label{eq:certify}
  \ell(O)\ge\lambda_0\,p(O)\qquad\text{for every tour }O\text{ through }r .
\end{equation}
Moreover, if a negative answer of the test for labels $p^-$ is given, we can require in addition that $r\in E$ or $p_v\ne p_v^-$ for some $v\in E$. For $p^-=0$ this requirement is always satisfied.
\end{lemma}

The factor $\lambda_0$ in the certified bound is smaller than the factor $2\gamma$ for the cycle. We use this difference to find a cycle with a simple structure. The proof is in \Cref{sec:sparse}. The last statement is used to call the test repeatedly while the labels change.

\subsection{Growth with Purchases}\label{sec:two-views}

We start the growth of \Cref{sec:record} with base $\{r\}$ and budgets $w_v$. Only the total remaining budget of a block matters, which we call its \emph{balance}. A block other than the base block is active as long as its balance is positive, and it pays at unit rate. Balances add up in a merger, and when a block joins the base block, its balance is
frozen. Let $U$ be the total amount frozen so far. In addition to the usual events, we now buy tours, which merge several blocks at once.

We distinguish two views. The \emph{actual} growth records the loads and payments as they happened. In the \emph{retrospective} view, we imagine that the vertices of each purchase had been connected from the beginning. This would have reduced the number of active blocks in the past. The reduction is the saving
of the purchase. A fraction $\gamma$ of it pays for the purchased tour, and the remaining fraction $\bar\gamma$ is given to the merged block as additional balance.

\paragraph{Retrospective groups.}
Let $t$ be the current time and $u<t$ an earlier time. Take the partition into actual blocks at time $u$ and merge all blocks that are connected through the vertex sets of the purchases made up to time $t$. The resulting sets are the \emph{retrospective groups} at time $u$. A group is active if it contains a block that was active at time $u$.

\paragraph{The effect of a purchase.}
Let the $j$-th purchase be a tour $B_j$ with vertex set $E_j$. It merges the retrospective groups that meet $E_j$, at every time $u<t$. Let $D_j$ be the integral over $u\in[0,t)$ of the decrease of the number of active groups. We require
\begin{equation}\label{eq:purchase}
  D_j>0\qquad\text{and}\qquad\ell(B_j)\le4\gamma D_j,
\end{equation}
and that some vertex of $E_j$ was in an active group during all of $[0,t)$ just before the purchase, except for finitely many times. We call the last condition the \emph{activity condition}. We then merge all current blocks that meet $E_j$ and add $\bar\gamma D_j$ to the balance of the merged block. If it is the base block, the whole incoming balance is frozen, including this
bonus. The purchase is also allowed if $E_j$ lies in one current block.

The activity condition has two consequences. First, the merged groups are active at all earlier times. So an inactive group at time $u$ consists of a single inactive block. Second, for a fixed list of purchases, the partition into groups only becomes coarser as $u$ increases, as the actual blocks do.

There are at most $n-1$ purchases, where $n=|V|$. Indeed, consider the partition of $V$ generated by the vertex sets of the purchases alone. If $E_j$ were contained in one class of this partition, then its vertices would already be in one group at all times, and $D_j$ would be zero. So every purchase makes this partition strictly coarser.

\subsection{Representatives and Accounts}\label{sec:accounts}

To apply \Cref{lem:test}, we assign the past activity of the groups to vertices. When a purchase merges two groups, only one of their representatives can keep the activity, and we have to bound the loss for every comparison tour at once. For this purpose we maintain a probability distribution with finite support on assignments, and we bound the expected amount assigned to each vertex.

A \emph{history} chooses a representative in each active group at every time $u<t$ and in each active current block. The group of the root is represented by $r$. For every vertex, the times at which it is a representative must form an interval that starts at time $0$ and may be empty. A vertex is \emph{live} if it represents a current block, and otherwise \emph{retired}. Let $h_v$ be the length of the interval
of $v$. The \emph{account} of a vertex $v\ne r$ is
\[
  x_v=h_v+\begin{cases}\text{balance of its current block}&\text{if }v\text{ is live},\\0&\text{if }v\text{ is retired},\end{cases}
\]
and $x_r=0$. Initially, the root and all vertices of positive balance represent themselves, and the other vertices are retired with $h_v=0$. So $x=w$.

During the growth, accounts are constant, because the representative of a block gains time at the rate at which the block pays. When the balance of a block is exhausted, its representative retires. When blocks other than the base block merge and their total balance is positive, we choose one of their live representatives with probability proportional to the balances of their blocks and give it the total balance; the others
retire. If the total balance is zero, for example because an edge becomes tight at the time at which both blocks exhaust their balances, then all their live representatives retire. In all these cases, the expected account of every vertex is unchanged. When a block joins the base block, its representative retires, and the lost amount is exactly the amount that is frozen. Purchases are handled by the following lemma, which is proved in \Cref{sec:reassign}.

\begin{lemma}[Update after a purchase]\label{lem:history}
Consider the $j$-th purchase, satisfying the activity condition. Every history before the purchase can be replaced by a probability distribution with finite support on histories after the purchase such that
\begin{enumerate}[label=(\roman*)]
\item the expected account of every vertex does not increase,
\item the expected sum of all accounts decreases by exactly $\gamma D_j$ plus the amount frozen by this purchase, and only accounts of vertices in the merged current block change,
\item every vertex that retires with $h_v>0$, and every retired vertex whose value $h_v$ changes to another positive value, is in a group that is active during all of $[0,t)$ after the update.
\end{enumerate}
\end{lemma}

\subsection{The Algorithm}\label{sec:lmp-algorithm}

At the time of each event of the growth, including the last one, we perform the following steps.
\begin{enumerate}[label=(\arabic*)]
\item Process all edges that become tight and all exhausted balances at this time, and update the histories. For each history with positive probability, define labels
\[
  p_v=\begin{cases}2h_v&\text{if }v\ne r\text{ is retired},\\0&\text{otherwise}.\end{cases}
\]
\item Apply \Cref{lem:test} to these labels, one history after the other, where $p^-$ is the vector of labels at the end of the previous event time of the history from which the current one arose, its \emph{ancestor}, and $p^-=0$ at the first event. The test for $p^-$ was negative.
\item If a test finds a tour, buy it, update \emph{all} histories by \Cref{lem:history}, and repeat step~(2) at the same time, with new labels but the same vectors $p^-$.
\item If all tests are negative, stop if there is only one block. Otherwise continue the growth until the next event.
\end{enumerate}
Live representatives have label zero, so labels do not change between events. The probability distribution is stored explicitly, and no random choice is made.

\begin{lemma}\label{lem:valid}
Every tour that the algorithm buys satisfies~\eqref{eq:purchase} and the activity condition.
\end{lemma}
\begin{proof}
Let $E_j$ be the vertex set of the tour, found for a history with labels $p$. By \Cref{lem:test}, $r\in E_j$ or some vertex $v\in E_j$ has $p_v>0$ and $p_v\ne p_v^-$. In the first case the group of the root is always active. In the second case, $v$ retired at the current time, or its value $h_v$ changed at the current time. If this
happened in an ordinary event, then $v$ represented an active group until the current time. If it happened after a purchase, then the activity condition follows from \Cref{lem:history}(iii), and it is preserved by later purchases at the same time.

Let $m(u)$ be the number of vertices $v\in E_j\setminus\{r\}$ with $h_v>u$. At time $u$, these vertices represent different active groups. If $r\in E_j$, the group of the root is another one, and the purchase decreases the number of active groups by at least $m(u)$, so $D_j\ge\int_0^tm(u)\,du=\sum_{v\in E_j\setminus\{r\}}h_v$. If $r\notin E_j$, the number decreases by at least $\max\{m(u)-1,0\}$,
so $D_j\ge\sum_{v\in E_j}h_v-\max_{v\in E_j}h_v$. Since $p_r=0$ and $p_v=2h_v$ for all other vertices $v\in E_j$, both cases give $D_j\ge W_p(E_j)/2$. Now~\eqref{eq:cheap} gives $D_j>0$ and $\ell(B_j)<2\gamma W_p(E_j)\le4\gamma D_j$.
\end{proof}

\subsection{Two Bounds on a Comparison Tour}\label{sec:comparison}

Fix a tour $O$. Let $D_O$ be the sum of $D_j$ over all purchases for which the merged current block meets $O$, and let $X=w(O)-U$ with the final value of $U$. We prove the second inequality in~\eqref{eq:target-lmp}.

\paragraph{The bound from the loads.}
The initial budgets of the vertices of $O$ and the bonuses $\bar\gamma D_j$ counted in $\bar\gamma D_O$ are either frozen or paid by blocks that meet $O$, because blocks only grow. By~\eqref{eq:crossing}, these payments sum to at most $\ell(O)/2$. Hence
\begin{equation}\label{eq:actual}
  X+\bar\gamma D_O\le\frac{\ell(O)}2 .
\end{equation}

\paragraph{The bound from the last test.}
By \Cref{lem:history}(i) and~(ii), no expected account increases in a purchase, and the expected accounts of all vertices decrease in total by $\gamma D_j$ plus the amount frozen by the purchase. If the merged current block does not meet $O$, then the accounts of the vertices of $O$ do not change. In the other events, the expected accounts decrease only by the frozen amounts. So the expected total account of the vertices of $O$ decreases by at most $U+\gamma D_O$ during the algorithm. At the end, all vertices other than $r$ are retired, so $x_v=h_v=p_v/2$, and every history has passed the test. By~\eqref{eq:certify},
\begin{equation}\label{eq:account}
  X-\gamma D_O\le\E\,x(O)\le\frac{\ell(O)}{2\lambda_0}.
\end{equation}

\paragraph{Combination.}
We multiply~\eqref{eq:actual} by $\gamma$ and~\eqref{eq:account} by $\bar\gamma$ and add. The terms with $D_O$ cancel, and $\gamma+\bar\gamma=1$, so
\begin{equation}\label{eq:combine}
  w(O)-U=X\le\Bigl(\gamma+\frac{\bar\gamma}{\lambda_0}\Bigr)\frac{\ell(O)}2=\frac A2\,\ell(O).
\end{equation}

\subsection{The Output}\label{sec:output}

We now construct $H$ and prove the first inequality in~\eqref{eq:target-lmp}.

\paragraph{A tree.}
We connect each set $E_j$ by artificial edges of length zero, skipping edges that close a cycle. Then we scan the recorded tight edges in their order and again skip edges that close a cycle. The result is a spanning tree. After scanning the edges recorded up to time $u$, the components are exactly the \emph{final groups} at time $u$, that is, the retrospective groups with respect to all purchases. So all these groups are connected in the tree, and they form a laminar family.

\paragraph{Pruning.}
As long as there is a group that was inactive during a time interval of positive length and whose remaining part is nonempty and connected to the rest by a single edge, we remove this part together with the edge. Let $R$ be the set of remaining vertices, which contains $r$. A group that meets some $E_j$ contains $E_j$, so every $E_j$ is either contained in $R$ or completely
removed. For $Z\subseteq V$ let $D(Z)=\sum_{j:E_j\subseteq Z}D_j$.

\begin{lemma}\label{lem:pruned}
Let $a_R(u)$ be the number of final groups that are active at time $u$ and meet $R$. Then
\[
  \int(a_R(u)-1)\,du\le w(R)-U-\gamma D(R).
\]
\end{lemma}
\begin{proof}
Let $a(u)$ be the number of all final groups that are active at time $u$. The blocks other than the base block pay $w(V)+\bar\gamma D(V)-U$ in total, and each purchase decreases the integral of the number of active groups by $D_j$. Hence
\[
  \int(a(u)-1)\,du=w(V)+\bar\gamma D(V)-U-D(V)=w(V)-U-\gamma D(V).
\]
By laminarity, the removed set is the disjoint union of the maximal groups that were used for the removal. Consider one of them, $Z$, and a time $u_0$ at which it was inactive. At this time $Z$ was a single actual block with balance zero. All purchases with $E_j\cap Z\ne\emptyset$ were made before time $u_0$, since a later one would have made the group active at time $u_0$ by the activity condition. Before time
$u_0$, no block and no final group contained vertices from both $Z$ and $V\setminus Z$. So the initial budgets in $Z$ and all bonuses of purchases inside $Z$ were paid inside $Z$, and the active groups contained in $Z$ contribute
\[
  w(Z)+\bar\gamma D(Z)-D(Z)=w(Z)-\gamma D(Z)
\]
to the integral of $a(u)$ before time $u_0$. These groups do not meet $R$. Subtracting the contributions of all maximal removed groups proves the claim.
\end{proof}

\paragraph{The length of the tour.}
At a time $u$, contract the parts of the final groups in $R$. The remaining tree edges form a tree on the resulting nodes, and every inactive node has degree at least two. As in the proof of \Cref{lem:repair}, the degrees of the active nodes sum to at most $2(a_R(u)-1)$. Consider a recorded edge that is in the remaining tree. Before it was recorded, its endpoints were in different
final groups; otherwise they would have been connected when the edge was scanned, and it would have been skipped. So its load at each time is counted in the degree of an active node. Since the edge became tight, the total length of the remaining recorded edges is at most $2\int(a_R(u)-1)\,du$.

We double these edges and add the tour $B_j$ once for every $j$ with $E_j\subseteq R$, in place of the artificial edges. The resulting multigraph is connected, has even degrees, and visits all vertices of $R$. By \Cref{lem:valid}, every purchased tour satisfies~\eqref{eq:purchase}. With \Cref{lem:pruned}, an Euler tour $H$ has length at most
\[
  4\bigl(w(R)-U-\gamma D(R)\bigr)+4\gamma D(R)\le4(w(H)-U).
\]
This is the first inequality in~\eqref{eq:target-lmp}.

\subsection{The Factor}\label{sec:factor}

\begin{proof}[Proof of \Cref{thm:main-pctsp}, assuming \Cref{lem:test,lem:history}]
We have shown~\eqref{eq:target-lmp}, so the algorithm is an LMP $2A$-approximation with
\[
  2A=2\gamma+\frac{2(1-\gamma)}{\lambda_0}\ \longrightarrow\ 2\gamma+\frac1\gamma-1\qquad\text{as }\lambda_0\to2\gamma .
\]
The limit is minimized by $\gamma=1/\sqrt2$, where it equals $2\sqrt2-1$. Rational constants $\gamma$ and $\lambda_0<2\gamma$ that are sufficiently close to $1/\sqrt2$ and $\sqrt2$ give the factor $2\sqrt2-1+\varepsilon$. \Cref{sec:implementation} shows that the algorithm runs in polynomial time.
\end{proof}

\section{Finding a Cheap Tour}\label{sec:sparse}

In this appendix we prove \Cref{lem:test}. Suppose that~\eqref{eq:certify} is violated. We first show that there is a cycle that satisfies~\eqref{eq:cheap} and has a restricted structure (\Cref{sec:interval,sec:deletion}). Then we find such a cycle by dynamic programming (\Cref{sec:ball-search,sec:test-proof}).

A simple cycle $P$ is \emph{$c$-sparse} if for every vertex $z\in V$ and every $R>0$
\begin{equation}\label{eq:sparse}
  \sum_{\substack{e\in P\\ e\text{ has an endpoint in }B(z,R)}}\min\{\ell(e),R\}\le cR,
\end{equation}
where a cycle on two vertices uses its edge twice. This is a variant of the sparse tours of Bartal, Gottlieb, and Krauthgamer~\cite{BGK2016}, who bound the length of a tour inside every ball by a multiple of the radius. The condition concerns the cycle only. A ball can still contain arbitrarily many vertices that are far apart.

\subsection{An Interval of a Minimal Counterexample}\label{sec:interval}

Choose rational constants $\delta,\mu,\nu>0$ with $\lambda_0+2\delta<2\gamma(1-\mu-\nu)$, for example $\delta=\mu=\nu=(2\gamma-\lambda_0)/16$. Suppose that~\eqref{eq:certify} is violated, and consider a violating tour
\[
  v_0=r,\ v_1,\ldots,v_m,\ v_{m+1}=r
\]
with the smallest number $m$ of vertices other than $r$. By shortcutting, $v_1,\ldots,v_m$ are different and have positive labels $w_i=p_{v_i}$. For $i<j$ let $G_{ij}$ be the length of the part of the tour from $v_i$ to $v_j$ and let $A_{ij}=\sum_{i<h<j}w_h$. Then
\begin{equation}\label{eq:minimal}
  G_{ij}\le d(v_i,v_j)+\lambda_0A_{ij}.
\end{equation}
For $j=i+1$ this is an equality. Otherwise, replacing the part between $v_i$ and $v_j$ by a direct edge gives a tour with fewer vertices, which satisfies~\eqref{eq:certify}, while the original tour violates it, and the difference is~\eqref{eq:minimal}.

If the tour returns close to an earlier vertex after collecting large labels, then we can close this part at small cost. We also have to be able to lose the largest label if $r$ is not in this part. We therefore look for an interval $[i,j]\ne[0,m+1]$ with
\begin{equation}\label{eq:fold}
  A_{ij}>0,\qquad d(v_i,v_j)\le\delta A_{ij},\qquad\max_{i<h<j}w_h\le\mu A_{ij}.
\end{equation}
If such an interval exists, let $[a,c]$ be one with $c-a$ minimum. Otherwise let $[a,c]=[0,m+1]$. In both cases no proper subinterval of $[a,c]$ satisfies~\eqref{eq:fold}. Let $S=A_{ac}$.

\begin{lemma}\label{lem:payable}
Delete vertices of total label at most $\nu S$ from $v_{a+1},\ldots,v_{c-1}$. Let $E$ be the set of the remaining vertices among them, together with $r$ if $[a,c]=[0,m+1]$, and let $B$ be the cycle that visits $E$ in the order of the tour. Then $|E|\ge2$ and $\ell(B)<2\gamma W_p(E)$.
\end{lemma}
\begin{proof}
By shortcutting, \eqref{eq:minimal}, and~\eqref{eq:fold}, we have $\ell(B)\le G_{ac}+d(v_a,v_c)\le(\lambda_0+2\delta)S<2\gamma(1-\mu-\nu)S$, where $d(v_a,v_c)=0$ if $[a,c]=[0,m+1]$. If $r\in E$, then $W_p(E)\ge(1-\nu)S$. Otherwise the largest label in $E$ is at most $\mu S$, so $W_p(E)\ge(1-\nu-\mu)S$. In both cases $W_p(E)>0$, which implies $|E|\ge2$.
\end{proof}

\subsection{Making the Cycle Sparse}\label{sec:deletion}

If the tour enters a small ball again after a long detour, then this detour contains a large label, since otherwise~\eqref{eq:fold} would hold for a smaller interval. We use the deletion in \Cref{lem:payable} to limit how often this can happen, for all balls at the same time.

\begin{lemma}\label{lem:sparse}
There is a constant $c$, depending only on $\lambda_0,\delta,\mu,\nu$, such that the deletion in \Cref{lem:payable} can be chosen in such a way that $B$ is $c$-sparse.
\end{lemma}
\begin{proof}
Let $L=2+1/\mu$ and $K=\ceil{2L/\nu}$. Each index $i$ with $a<i<c$ \emph{marks} every other index $j$ with $a<j<c$ for which the labels between $i$ and $j$, both included, sum to at most $Lw_i$. The indices marked by $i$ on one side of $i$ have total label at most $Lw_i$. So the sum over all marks of the label of the marked index is at most $2LS$. We delete all vertices whose indices are marked more than $K$
times. Their labels sum to at most $2LS/K\le\nu S$. The marks are determined once and include those given by deleted indices. This deletion does not depend on any ball.

Now consider a ball $B(z,R)$. List the remaining indices strictly between $a$ and $c$ whose vertices are in the ball, in increasing order. We divide this list into sublists recursively. An empty list or a list with one element is \emph{finished}. For another list, let $i$ and $j$ be its first and last index. If $A_{ij}\le2R/\delta$, then the list is finished, and by~\eqref{eq:minimal}
$G_{ij}\le(2+2\lambda_0/\delta)R$. Otherwise $d(v_i,v_j)\le2R<\delta A_{ij}$. Since $[i,j]$ is a proper subinterval of $[a,c]$, it does not satisfy~\eqref{eq:fold}, so some label strictly between $i$ and $j$ exceeds $\mu A_{ij}$. Let $u$ be an index of maximum label in $[i,j]$, where also deleted indices and the endpoints are considered. Then
\[
  \sum_{h=i}^jw_h\le2w_u+A_{ij}\le Lw_u,
\]
so $u$ marks every other index of the list. We finish $u$ separately if it belongs to the list, and we continue with the elements before $u$ and the elements after $u$.

In every step of the recursion, each remaining element receives a mark from a new index $u$. Since every remaining index has at most $K$ marks, the recursion has depth at most $K$, and there are at most $2^{K+2}$ finished sublists. The edges of $B$ with an endpoint in a finished sublist are contained in the part of $B$ from its first to its last vertex and the two adjacent edges. Together
they contribute at most $(2+2\lambda_0/\delta)R+2R$ to~\eqref{eq:sparse}, by shortcutting. The two edges at $r$, if $r\in E$, contribute at most $2R$. So $B$ is $c$-sparse for $c=\ceil{2+2^{K+2}(4+2\lambda_0/\delta)}$.
\end{proof}

\subsection{Searching for a Sparse Cycle}\label{sec:ball-search}

\begin{lemma}\label{lem:ball}
Let $c$ be a constant. Given a set of allowed vertices, rational rewards on them, and two different allowed vertices $x$ and $y$, we can find in polynomial time a simple $x$--$y$ path on allowed vertices whose reward minus length is at least that of every simple $x$--$y$ path $P'$ on allowed vertices for which the cycle $P'+yx$ is
$c$-sparse. If no such path $P'$ exists, the algorithm may report failure, but every path that it returns is a simple $x$--$y$ path on allowed vertices.
\end{lemma}

We use a dynamic program that partitions the vertices recursively by balls. The difficulty is that a small part can be close to the boundaries of many larger balls. If a state had to store all of them, then the number of states would depend on the ratio of the distances. We show that for a sparse cycle there is a partition in which few edges leave each part and only a constant number of previous
boundaries are close to the part. For the table, we need a rule for forgetting a boundary that is safe for all paths, also for those that are not sparse.

\begin{proof}
Fix a path $P'$ as in the statement for the analysis. Let $P=P'+yx$ be the sparse cycle and $U$ its vertex set. Let $\mathcal D$ be the set of powers of two between the smallest positive distance and the diameter, both rounded up to a power of two. It has polynomial size.

\paragraph{Choosing a radius.}
Let $z\in U$ and $\Delta\in\mathcal D$, and let $\varrho$ range over $[\Delta/8,\Delta/4]$. Let $\Theta$ be a finite set of numbers in $(0,\Delta]$ and let $c_3=2048c$. We claim that, except for a set of radii of total length at most $(\frac1{64}+\frac{36}{2048})\Delta$, the radius $\varrho$ has the following properties.
\begin{enumerate}[label=(\roman*)]
\item The boundary of $B(z,\varrho)$ is crossed by at most $64c$ edges of $P$.
\item For every $s\in\Theta$, the vertices $v\in U$ with $|d(z,v)-\varrho|\le s$ can be covered by at most $c_3$ balls of radius $s$ around vertices of $U$.
\end{enumerate}
For~(i), we integrate the number of crossing edges over $\varrho$. A crossing edge has an endpoint in $B(z,\Delta)$ and contributes at most $\min\{\ell(e),\Delta\}$. By~\eqref{eq:sparse} the integral is at most $c\Delta$, so the number exceeds $64c$ on a set of length at most $\Delta/64$.

For~(ii), orient $P$ and extend $d(z,\cdot)$ linearly along its edges. From each edge that starts in $B(z,3\Delta)$ take the initial segment of length at most $\Delta$, or the whole edge if it is shorter, and let $\varpi$ be the measure on the real line that is the image of these segments under the extended function. By~\eqref{eq:sparse} with radius $3\Delta$, its total mass is at most $3c\Delta$. Suppose
that~(ii) fails for $\varrho$ and $s$. Choose greedily a maximal set of vertices of $U$ with $|d(z,v)-\varrho|\le s$ and pairwise distances greater than $s$. The balls of radius $s$ around them cover all these vertices, so there are more than $c_3$ of them. Follow $P$ from each chosen vertex for length $s$. These arcs are disjoint, since the distance of two chosen vertices along $P$ is larger than $s$. All edges on these
arcs start at distance at most $\Delta/4+2s\le3\Delta$ from $z$, so the arcs are counted in $\varpi$. The extended function changes at rate at most one, so
\[
  \varpi([\varrho-2s,\varrho+2s])>c_3s .
\]
Among all these bad intervals choose a maximal disjoint family greedily, starting with the largest values of $s$. This is possible since $\Theta$ is finite. Enlarging the chosen intervals by a factor of three covers the centers of all bad intervals. The chosen intervals have total length at most $4\cdot3c\Delta/c_3$, so the bad radii have total length at most $36c\Delta/c_3=\frac{36}{2048}\Delta$, for all $s\in\Theta$ together.

\paragraph{The partition.}
We partition $U$ recursively. Let $X\subseteq U$ be a current part with at least two vertices, let $\Delta$ be its diameter rounded up to a power of two, called its \emph{scale}, and let $z\in X$ be arbitrary. We split $X$ into $X\cap B(z,\varrho)$ and $X\setminus B(z,\varrho)$ with $\varrho\in[\Delta/8,\Delta/4]$. Both parts are nonempty, since $\diam(X)>\Delta/2$. The first part has diameter at most $\Delta/2$. A part with one vertex has scale zero, and this vertex is its center.

Along a branch of the recursion, scales do not increase. Consider the consecutive parts of the same scale $\Delta$ in a branch. Each of them, except for the last one, is followed by its outer part. So their centers have pairwise distances greater than $\Delta/8$ and lie in a ball of radius $\Delta$ around the first center. The arcs of $P$ of length $\Delta/8$ starting at these centers are
disjoint, and their edges start in the ball of radius $2\Delta$. By~\eqref{eq:sparse}, there are at most $P_0=16c$ such centers.

\paragraph{Few relevant boundaries.}
Let $M=2P_0+2$. Choose a power $\theta$ of $1/2$ that is so small that
\[
  4c_3\theta H<\frac1{32},\qquad\text{where }H=1+P_0\bigl(1+\ceil{\log_2((M+1)/\theta)}\bigr).
\]
This is possible since $\theta\log(1/\theta)\to0$ as $\theta\to0$. We say that a vertex $v$ is within $s$ of the boundary $(z,\varrho)$ if $|d(z,v)-\varrho|\le s$. We require in addition that no vertex of the current part $X$ of scale $\Delta$ is within $\theta\Delta$ of both the new boundary and a previous boundary of the branch.

We show by induction that this is possible. Call a previous boundary \emph{relevant} for $X$ if some vertex of $X$ is within $M\Delta$ of it. We claim that at most one relevant boundary was created at a scale of at least $(M+1)\Delta/\theta$. Suppose there are two, and consider the later one, created at scale $\Delta'\ge(M+1)\Delta/\theta$. Some vertex of $X$ is within $M\Delta$ of it, and since $X$ has diameter at most $\Delta$, the same vertex
is within $(M+1)\Delta\le\theta\Delta'$ of the earlier one. This contradicts our requirement for the later boundary. All other relevant boundaries were created at one of at most $1+\ceil{\log_2((M+1)/\theta)}$ scales, and at most $P_0$ at each scale. So there are at most $H$ relevant boundaries. A previous boundary that is not relevant cannot violate the requirement, since $\theta<M$. For each relevant boundary, (ii),
applied when it was created with $s=\theta\Delta$, covers the vertices of $X$ within $\theta\Delta$ of it by at most $c_3$ balls of radius $\theta\Delta$. For the center $u$ of such a ball we exclude the radii with $|\varrho-d(z,u)|\le2\theta\Delta$. This excludes a set of length at most $4c_3\theta H\Delta<\Delta/32$. Together with the radii excluded by~(i) and~(ii), where $\Theta=\{\theta\Delta'':\Delta''\in\mathcal D,\Delta''\le\Delta\}$, less than
$\Delta/8$ is excluded. So a suitable radius exists, and we may also avoid the finitely many distances in $V$.

\paragraph{Few fragments.}
Consider the edges of $P$ that leave a part $X$ of scale $\Delta>0$. At most $c$ of them have length at least $\Delta$, by~\eqref{eq:sparse} for the ball $B(z,\Delta)\supseteq X$. An edge of length less than $\Delta$ was cut by a boundary, and its endpoint in $X$ is within $\Delta$ of this boundary, so the boundary is relevant. By~(i), there are at most $64cH$ such edges. Hence $P'$ has at most $c_4=1+c+64cH$ fragments in $X$. A part with one
vertex has one fragment.

\paragraph{The table.}
A state consists of a center, a scale in $\mathcal D\cup\{0\}$, the number of consecutive parts with this scale on the branch, a list of at most $H$ conditions of the form ``inside $B(z',\varrho')$'' or ``outside $B(z',\varrho')$'', the number of selected vertices, and a list of at most $c_4$ ordered pairs of endpoints of fragments. Its value is the maximum reward of the selected vertices minus the length of the fragments. At the root, there are no conditions.

At a split, both parts inherit all conditions and the new one. We first check that the center of each part satisfies all its conditions. Then we forget every condition for which the center $z''$ of the part satisfies $|d(z',z'')-\varrho'|>M\Delta''$, where $\Delta''$ is the scale of the part. For a part of scale zero we forget all conditions after checking them. We require for \emph{all} transitions in the table that scales do not increase, that a positive
scale occurs at most $P_0$ times consecutively, and that the center of a part has distance at most the scale of the previous part from the previous center. These requirements hold in the partition above, and there every condition that is not forgotten belongs to a relevant boundary.

\paragraph{Correctness of forgetting.}
Consider an arbitrary solution represented in the table. A part of scale zero contains only its center, which satisfies all conditions by the check. A selected vertex below a part of scale $\Delta''>0$ has distance at most
\[
  P_0\sum_{i\ge0}2^{-i}\Delta''=2P_0\Delta''<M\Delta''
\]
from the center of this part. So if a condition is forgotten at this part, then all vertices that are selected below it satisfy the condition. This holds for every solution of the state, so combining solutions of states is safe. Hence every selected vertex lies on the correct side of all previous boundaries. In particular, no vertex is selected twice.

\paragraph{Computation.}
For each center $z'$, it suffices to consider finitely many radii: the values $d(z',v)$ and $d(z',v)\pm M\Delta''$ for all vertices $v$ and scales $\Delta''$, the endpoints of the interval of radii, and one value between any two consecutive ones of these. Replacing a radius by the representative of its interval does not change the outcome of any test. We need not check properties~(i) and~(ii), which are used only to prove that a suitable partition exists.
We fill the table by increasing number of selected vertices. A state with one vertex selects its center, which must be allowed, and has one fragment consisting of it. At a split, we combine two states with at least one selected vertex each, join their fragments as in \Cref{sec:table}, and subtract the lengths of the joining edges. Since the selected vertices are different, the resulting walks are simple paths. The partition of $U$ constructed above is represented in the
table, so the best solution with the single fragment $(x,y)$ is as required. All indices of a state, except for vertices, radii, scales, and numbers of vertices, are bounded by constants.
\end{proof}

\subsection{Proof of the Test Lemma}\label{sec:test-proof}

\begin{proof}[Proof of \Cref{lem:test}]
To treat cycles with and without $r$ in the same way, we give $r$ the label $\widehat p_r=1+\max_vp_v$ and set $\widehat p_v=p_v$ for all other vertices. Then $W_p(E)=\widehat p(E)-\max_{v\in E}\widehat p_v$ in both cases.

We guess the largest label $h$ among the values $\widehat p_v>0$ and allow only vertices with $0<\widehat p_v\le h$. We guess a vertex $x$ of the cycle that is either $r$ or a vertex with $p_x\ne p_x^-$, and its predecessor $y$ on the cycle. We apply \Cref{lem:ball} with rewards $2\gamma\widehat p_v$ and the constant $c$ of \Cref{lem:sparse}, and close the resulting path by the edge $yx$ to a cycle $B$ with vertex
set $E$. We accept if
\[
  2\gamma\,\widehat p(E)-\ell(B)>2\gamma h .
\]
Since the largest label in $E$ is at most $h$, an accepted cycle satisfies~\eqref{eq:cheap}, also if it is not sparse.

Suppose that no cycle is accepted. We show that no $c$-sparse cycle, in which all vertices other than $r$ have positive labels, satisfies~\eqref{eq:cheap}. If such a cycle contains $r$ or a vertex with $p_v\ne p_v^-$, it would have been found for the correct guess of its largest label. Otherwise, all its labels are the same for $p^-$, so it satisfies~\eqref{eq:cheap} for $p^-$, which contradicts the negative answer for
$p^-$ by induction; for $p^-=0$ there is no cycle with positive labels. By \Cref{lem:payable,lem:sparse}, \eqref{eq:certify} holds.
\end{proof}

\section{Updating the Histories}\label{sec:reassign}

In this appendix we prove \Cref{lem:history} and discuss the implementation. The update and its proof are those of Gholami et al.~\cite{GHJMY2026}; we include them because we use them for purchased tours instead of trees. Only the way in which we keep the number of histories small is different (\Cref{sec:implementation}).

\subsection{Proof of the Update Lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.08cm,y=.5cm,font=\small]
\draw[->] (0,0)--(9.25,0) node[right] {time};
\foreach \x/\y/\z/\t in {0/4/3.6/1,1.8/3/6.1/2,3.1/2/5.3/3,5.1/1/8/4}{
 \draw[line width=4pt,black!22] (\x,\y)--(\z,\y);
 \node[left] at (-.05,\y) {$v_{\t}$};}
\draw[line width=1.6pt] (0,4)--(1.8,4);
\draw[line width=1.6pt] (1.8,3)--(5.1,3);
\draw[line width=1.6pt] (5.1,1)--(8,1);
\draw[dashed] (8,0)--(8,4.4);
\node[below] at (0,0) {$0$};
\node[below] at (8,0) {$t$};
\end{tikzpicture}
\caption{The intervals $[a_v,b_v)$ of the old representatives in the groups that are merged. They cover $[0,t)$ and have total length $t+D_j$. The black parts belong to the provisional history, which always uses the available representative with the largest $b_v$.}
\label{fig:intervals}
\end{figure}

\begin{proof}[Proof of \Cref{lem:history}]
Fix a history before the purchase. For $u<t$ let $S(u)$ be the union of the groups at time $u$ that meet $E_j$. By the activity condition, $S(u)$ is an active group after the purchase, and $S(u)$ grows with $u$. For every vertex $v$ that represents one of the merged groups at some time, let $[a_v,b_v)$ be the interval of times at which it does so. Before time $a_v$, it represents a group outside $S(u)$, and this part
of its history will not change. We include live representatives that are merged only at time $t$, with $a_v=b_v=t$. At time $u$, the number of these intervals that contain $u$ is the number of active groups that are merged, of which one remains. So the intervals cover $[0,t)$ and have total length $t+D_j$; see \Cref{fig:intervals}.

\smallskip\noindent\emph{The provisional history.}
At each time $u$, we use the representative with the largest value $b_v$ among those with $a_v\le u$, with ties broken by a fixed order. Since the intervals cover $[0,t)$, it satisfies $u<b_v$. The representative changes only at a time $a_v$, when a new vertex $v$ enters. A new vertex that is not chosen immediately retires. So the times at which a vertex is a representative still form an interval that starts at time $0$.

\smallskip\noindent\emph{Purchases that contain the base block.}
If the merged current block contains $r$, we follow the provisional history but give priority to $r$ from the time $a_r$ on, and $b_r=t$. No other vertex represents the merged group for a longer time than before. The total time of the vertices other than $r$ decreases by $D_j$. If $m$ is the total balance of the merged blocks, the accounts decrease by
\[
  D_j+m=\gamma D_j+(m+\bar\gamma D_j),
\]
and the amount $m+\bar\gamma D_j$ is frozen. This proves~(i) and~(ii) in this case.

\smallskip\noindent\emph{Other purchases.}
Let $m_v$ be the balance of the current block of $v$ if $v$ is live, and $m_v=0$ otherwise. Let
\[
  c_v=b_v-a_v+m_v\qquad\text{and}\qquad t'=t+\sum_vm_v+\bar\gamma D_j .
\]
We think of the new balance as an extension of the time axis from $t$ to $t'$. For every $v$, consider the history that follows the provisional history until time $a_v$ and then uses $v$ until time $t'$. This is a valid history, since $v$ belongs to $S(u)$ for all $u\ge a_v$. In this history $v$ is live at time $t$ and has the whole balance. We look for a convex combination of these histories in which every $v$ represents the merged
group for an expected length of at most $c_v$, where the length is measured on the extended time axis. Note that
\begin{equation}\label{eq:capacity}
  \sum_vc_v=t+D_j+\sum_vm_v=t'+\gamma D_j .
\end{equation}

We process the vertices in the order of decreasing $a_v$. Let $q$ be the probability that is not yet assigned, initially $q=1$, and let $z_v$ be the expected length for which $v$ is used in the histories chosen so far. When we process $v$, we assign to its history the probability
\[
  \min\Bigl\{q,\ \frac{c_v-z_v}{t'-a_v}\Bigr\}.
\]
The denominator is positive since $\bar\gamma D_j>0$. The numerator is nonnegative, since $v$ has been used only in provisional parts so far, which use $v$ only within $[a_v,b_v)$. After $v$ has been processed, the histories of the following vertices use their provisional parts only until times that are at most $a_v$, so $v$ is not used anymore. Therefore every $v$ is used for an expected length of at most $c_v$.

It remains to show that the probabilities sum to one. Otherwise, every $v$ is used for an expected length of exactly $c_v$. But each history has length $t'$, so the total expected length is less than $t'$, which contradicts~\eqref{eq:capacity}. So the expected account of every vertex does not increase, and by~\eqref{eq:capacity} the accounts decrease by $\gamma D_j$ in total. This proves~(i) and~(ii).

For~(iii), a vertex whose interval changes represented an active group until time $a_v$ and belongs to the active group $S(u)$ after that time.
\end{proof}

\subsection{Implementation}\label{sec:implementation}

\paragraph{Keeping few histories.}
\Cref{lem:history} may increase the number of histories in each step. After every event we reduce their number as follows. Consider all new histories that arise from the current ones, and let $x^i$ be the vector of accounts of the $i$-th one. Let $\bar x$ be the vector of expected accounts before the event, and let $Z$ be the current block in which the event takes place. We compute a basic solution of
\[
  \sum_i\varrho_i=1,\qquad\varrho\ge0,\qquad\sum_i\varrho_ix_v^i\le\bar x_v\ (v\in Z),\qquad\sum_i\varrho_ix_v^i=\bar x_v\ (v\notin Z).
\]
The values $\varrho_i$ are the new probabilities. The distribution that results from the update is a feasible solution. The sum of all accounts is the same for all new histories, since it is the integral of the number of active groups other than that of the root plus the sum of the current balances. So the expected sum of all accounts is the same for all feasible solutions. Hence the properties~(i) and~(ii) of
\Cref{lem:history} hold for the expectation over all histories, although not necessarily for each old history separately. This suffices, since \Cref{sec:comparison} only uses expectations over all histories. Property~(iii) holds for each new history. A basic solution has at most $n+1$ positive values. We process simultaneous events one after the other, so each history has at most $n$ successors in each step.
For every history we store the labels $p^-$ of its ancestor.

\paragraph{Running time.}
There are at most $n-1$ mergers and at most $n-1$ purchases. Between two such events, every block exhausts its balance at most once. So there are polynomially many events, tests, and updates. All times and balances are obtained from the input by additions, divisions by two, and multiplications with fixed rational numbers, and the savings $D_j$ are combinations of time differences with integer coefficients of absolute value at most $n$. So the encoding lengths of all accounts are polynomial, independently of the
probabilities. By Cramer's rule, the common denominator of the probabilities is multiplied in each step by a number of polynomial encoding length. Hence the total running time is polynomial.

\end{document}